\documentclass[a4paper,11pt]{article}
\newcommand{\AuthorName}{Márton Hraboczki} 
\newcommand{\PaperDate}{January 1, 2027}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[a4paper,textwidth=151mm,textheight=231mm,centering]{geometry}
\usepackage{enumitem,fancyhdr,xcolor,booktabs,array,tabularx}
\usepackage{tikz}
\usepackage{titlesec}
\usepackage{etoolbox}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\definecolor{ink}{gray}{.34}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\thepage}}
\setlist{itemsep=2.5pt,topsep=5pt,parsep=0pt,leftmargin=2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\newtheoremstyle{main}{.78\baselineskip}{.55\baselineskip}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\normalfont\bfseries #3}}
\newtheoremstyle{defn}{.78\baselineskip}{.55\baselineskip}{}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\normalfont\bfseries #3}}
\theoremstyle{main}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{defn}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{openq}[thm]{Open Question}
\newtheorem{ex}[thm]{Example}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\RCA}{\mathsf{RCA}_0}
\newcommand{\ACA}{\mathsf{ACA}_0}
\newcommand{\WKL}{\mathsf{WKL}_0}
\newcommand{\PA}{\mathsf{PA}}
\newcommand{\RT}{\mathsf{RT}^2_2}
\newcommand{\ISI}{\mathsf{I}\Sigma^0_2}
\newcommand{\Base}{\mathsf{B}}
\newcommand{\ST}{\Pi^0_2\text{-}\mathsf{TI}^{\star}}
\newcommand{\TI}{\mathsf{TI}}
\newcommand{\WO}{\mathsf{WO}}
\newcommand{\DL}[1]{\mathsf{Dil}(D_{#1})}
\newcommand{\Dil}{\mathsf{Dil}}
\newcommand{\LO}{\mathsf{LO}}

\newcommand{\res}{\mathbin{\upharpoonright}}

\newcommand{\cA}{\mathcal A}

\newcommand{\cM}{\mathcal M}
\newcommand{\cS}{\mathcal S}

\newcommand{\minus}{\smallsetminus}

\newcommand{\sect}[1]{\medskip\par\noindent\textbf{#1}\enspace}

\newcommand{\Emb}{\mathsf{Emb}_{\Delta^0_2}}

\newcommand{\J}{\mathcal J}
\newcommand{\Lists}{\mathsf{List}}
\newcommand{\NC}{\mathsf{NC}}
\newcommand{\COH}{\mathsf{COH}}
\newcommand{\DNR}{\mathsf{DNR}}
\newcommand{\SRT}{\mathsf{SRT}^2_2}
\newcommand{\Jump}{\mathsf J}
\newcommand{\RCJ}{\RCA+\exists 0'}

\newcommand{\mscinfo}[2]{\par\medskip\begingroup\small\noindent\emph{MSC 2020.} #1.\par\noindent\emph{Keywords.} #2.\par\endgroup\medskip}
\newcommand{\IS}{\mathsf{I}\Sigma_2}
\newcommand{\IST}{\ISI}
\newcommand{\fo}{\mathrm{Th}_{\mathrm{fo}}}

\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\shortname}{The structure of dilator principles}
\hypersetup{pdftitle={The structure of dilator principles between slow induction and arithmetical comprehension},pdfauthor={\AuthorName},bookmarksnumbered=true,bookmarksopen=false}
\definecolor{accent}{RGB}{19,75,93}
\definecolor{pale}{RGB}{237,244,246}
\newcommand{\alomega}{\mathrel{\models_{\mathrm{all}\,\omega}}}
\newcommand{\conemodel}{\mathrel{\models_{\mathrm{cone}}}}
\newcommand{\heading}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\unithead}[1]{\par\addvspace{1.8em}\noindent{\small\sffamily\bfseries#1}\par\nopagebreak\vspace{-.45em}\nobreak}
\DeclareRobustCommand{\partnum}[1]{#1.\hspace{.6em}}
\newcommand{\paperpartinline}[2][]{\par\phantomsection
  \ifblank{#1}{\addcontentsline{toc}{part}{#2}\unithead{#2}}%
  {\addcontentsline{toc}{part}{\partnum{#1}#2}\unithead{#1\quad #2}}}
\newcommand{\paperpart}[1]{\clearpage\paperpartinline{#1}}
\newcommand{\compactmap}{%
 \begingroup\hypersetup{linkcolor=black}\fontsize{10.5}{13.2}\selectfont\setcounter{tocdepth}{1}
 \par\medskip
 \begin{center}\normalsize\scshape Contents\end{center}
 \tableofsections
 \endgroup\clearpage}
\makeatletter
\renewcommand{\numberline}[1]{\hb@xt@\@tempdima{\hb@xt@1.45em{\hss\if\relax\detokenize{#1}\relax\else #1.\fi}\hfil}}
\newcommand{\tableofsections}{\@starttoc{toc}}
\renewcommand*\l@part[2]{\par\addpenalty{-300}\vskip 9pt\noindent{\bfseries #1}\par\nopagebreak\vskip 2pt}
\renewcommand*\l@section[2]{\par\begingroup\parindent=0pt\leftskip=1.2em\parfillskip=0pt\leavevmode\@tempdima=22.5pt #1\nobreak\hfill\nobreak\hb@xt@1.55em{\hss #2}\par\endgroup}
\makeatother
\newcommand{\aistatement}{\par\addvspace{12pt}\begingroup
\noindent\textbf{AI disclosure}\par\nobreak\vspace{3pt}\noindent
The proofs and the manuscript were developed using GPT-6.3. Claude was used for
critical review and local corrections.\par\endgroup\vspace{5pt}}
\definecolor{linkink}{HTML}{174965}
\hypersetup{colorlinks=true,allcolors=linkink}
\fancypagestyle{paper}{\fancyhf{}%
  \fancyhead[C]{\scriptsize\shortname}\fancyfoot[C]{\thepage}}
\titleformat{\section}{\fontsize{14.8}{18}\selectfont\bfseries\raggedright}{\thesection.}{.5em}{}
\titleformat{\subsection}{\fontsize{13}{16}\selectfont\bfseries\raggedright}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{31pt plus 4pt minus 3pt}{12pt plus 2pt}
\titlespacing*{\subsection}{0pt}{24pt plus 3pt minus 2pt}{8pt}
\definecolor{accent}{HTML}{174965}
\renewcommand{\abstractname}{Abstract}
\renewenvironment{abstract}
  {\par\begingroup\normalfont\normalsize
   \noindent\textbf{\abstractname}\par\nobreak\vspace{4pt}\noindent\ignorespaces}
  {\par\endgroup}
\author{\AuthorName}
\date{\PaperDate}
\makeatletter
\renewcommand{\maketitle}{\par\thispagestyle{plain}%
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}\vskip 10pt
  {\large\AuthorName\par}\vskip 4pt
  {\normalsize\PaperDate\par}\endgroup\vskip 14pt}
\makeatother

\AtBeginEnvironment{thebibliography}{\raggedright}
\begin{document}
\title{The structure of dilator principles between\\ slow induction and arithmetical comprehension}
\maketitle
\begin{abstract}
For a linear order $L$, let $P_L$ assert that Freund's predilator
$D_L$ preserves well-orders. We study how the strength of $P_L$
depends on the computable presentation of $L$. For copies of
$\Z\cdot\omega$, implication in all $\omega$-models is characterized
by uniformly computable families of monotone maps relative to $0'$
that separate cuts. The implication problem is $\Sigma^0_5$-complete
and universal for $\Sigma^0_5$ quasiorders. Every countable prescription of truth values
for these copies that is finitely realizable in $\omega$-models
is simultaneously realizable. We classify the possible
families of truth assignments and show that the real parameters
forcing a fixed implication form either the whole space or a
$\boldsymbol{\Sigma}^0_5$-complete set. At rank three, implication
is universal for $\Pi^1_1$ quasiorders. We also construct rank-two
presentations whose first-order consequences encode arbitrary
$\Sigma_4$ sentences. For ill-founded computable orders provably
presented in $\RCA$, the proof-theoretic ordinal of $\RCA+P_L$
drops from $\varepsilon_0$ to $\omega^{\omega^\omega}$ at Hausdorff
rank $\omega^\omega$.
\end{abstract}
\aistatement
\mscinfo{Primary 03B30, 03F15. Secondary 03D28, 03D32, 03E15, 06A05}{reverse mathematics, dilators, cut enumerations, jump inversion, Hausdorff rank}
\compactmap

\section{One order type, different theories}\label{X:intro}
Take an $\omega$-sequence of copies of the integers. In the usual
presentation a pair names a block and a position in it. A cut
can be specified by naming the block where it stops and, if necessary,
an integer in that block. In a computable copy with the block
boundaries hidden, each cut is still computable from $0'$. There may
be no single $0'$-computable table containing them all.

This failure of uniformity has a direct consequence for Freund's
dilator principle. For the usual copy one obtains arithmetical
comprehension. For another copy one obtains exactly the first-order
consequences of $\IS$, even after adding weak K\"onig's lemma.
Both theories have proof-theoretic ordinal $\varepsilon_0$.
The explanation involves two different ways of using a descending
sequence. It can disclose a cut that a proposed table has missed.
Conversely, a missed cut lets us construct a descent while controlling
the jump of the resulting set.

The starting point is the rational case of Freund's Question~3.15
\cite{F}. The companion paper \cite{I} identifies the least principle in
the family with slow transfinite induction. Here we ask what additional
information the presentation of a scattered order contributes.

\heading{Three comparisons}
Theorem~\ref{X:compareth} compares two presentations in all
$\omega$-models. Section~\ref{X:universal} fixes the presentations
and varies a real required to belong to the model.
Section~\ref{X:fo} varies the programs while keeping the standard
comparisons fixed. Here it is formal provability that changes.

\subsection{Conventions and a guide to the results}\label{X:conventions}

Consider an infinite linear order $L$ with domain $\N$. For another
linear order $A$, form the set of words
\[
  D_L(A)=\{(u(0),\ldots,u(n-1)):u\colon L\res n\hookrightarrow A\}.
\]
Order the words lexicographically, proper prefixes first. These
coordinates undo the sorting permutation in Freund's
\cite[Definition 3.1]{F}. Let $\WO(A)$ mean that there is no coded
infinite strictly descending sequence in $A$, and write
\[
  P_L=\DL L=\forall A\in\LO\
                    (\WO(A)\longrightarrow\WO(D_L(A))).
\]
Throughout the paper $\LO$ denotes the class of coded linear orders.
All statements about codes in a model refer to that model's numbers
and sets.

Put $\Base=\RCA+\ISI$, allowing set parameters, and abbreviate
closure under the Turing jump by $\ACA$ inside formulas.
Write $\ST$ for slow transfinite induction, the assertion
$\WO(2^A)\to\TI_{\Pi^0_2}(A)$ for every linear order $A$.
The binary power orders finite subsets by their greatest difference,
with the set containing that point larger. We write $\RT$ for
Ramsey's theorem for pairs and two colours, $\SRT$ for its stable
restriction and $\COH$ for cohesiveness.

We distinguish three readings of implication. The sign $\vdash$
refers to proofs in the indicated theory. We write $\alomega$ when
all $\omega$-models of the indicated background are tested.
The notation $\conemodel$ requires the implication only in models
containing some fixed real and corresponds to Freund's
$\models_\omega$ \cite[Definition 1.2]{F}. An order can be
specified by a program in a sentence. Programs with the same
standard comparisons need not be provably equivalent.

Write $h(L)$ for the least ordinal $\xi$ such that $L$ embeds in the
finite-support power $\Z^{(\xi)}$, comparing at the highest differing
coordinate. Put $h(L)=\infty$ when $L$ is nonscattered. These ranks
are external. An embedding witnessing the rank need not belong to
any model under consideration. Let $|T|$ be the supremum of the types
of the primitive recursive orders provably well-ordered in $T$
\cite[Definition 3.2]{BCDF}.

\begin{table}[htbp]\centering
\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Order or rank & Conclusion & Reference\\
\midrule
$L=\Q$ & $P_L$ is equivalent to $\ST$ over $\RCA$. & \cite[Thm.~1.2]{I}\\
$h(L)\le1$ & $P_L$ entails $\ACA$ in every $\omega$-model. & Thm.~\ref{R:th:sharp}\\
$h(L)=2$ & All $\Sigma^0_5$ quasiorders occur. With $\COH$, $P_L$ gives $\ACA$ in $\omega$-models. & \ref{X:quasi2}, \ref{R:th:sharp}\\
$h(L)=3$ & All $\Pi^1_1$ quasiorders occur even with $\WKL+\RT$. & Thm.~\ref{R:th:univ}\\
$L\cong\Z\cdot\omega$ & The first-order part can be $\mathrm{Th}(\IS)$. & Thm.~\ref{N:th:fo}\\
Fixed rank two & The parameter set is full or $\boldsymbol{\Sigma}^0_5$-complete. & Thm.~\ref{X:fiveone}\\
Fixed rank three & A single sequence realizes analytic families. & Thm.~\ref{X:fullanalytic}\\
\midrule
$h(L)<\omega^\omega$ & $|\RCA+P_L|=\varepsilon_0$. & Thm.~\ref{O:th:main}\\
$h(L)\ge\omega^\omega$ & $|\RCA+P_L|=\omega^{\omega^\omega}$. & Thm.~\ref{O:th:main}\\
\bottomrule
\end{tabularx}
\caption{The last two rows assume an ill-founded computable order
provably presented in $\RCA$. They concern an ordinal, while the
upper rows concern implications or first-order consequences.}
\label{X:chart}
\end{table}

\subsection{Limit embeddings}
Write $\Emb(L,A)$ if there is an array $e_s(i)$ of numbers which is
eventually constant in $s$ for every $i$, and whose limits give an
embedding of $L$ into $A$. The array is a set. No graph of the limit
is required in the original model.

\begin{prop}[Limit characterization, {\cite[Theorems 1.2 and 3.1]{I}}]\label{J:th:general}
Over $\RCA$ each $P_L$ implies $\ST$, and $\ST$ is equivalent to
$P_{\Q}$. For every order $L$ on the numbers,
\[
 P_L\quad\longleftrightarrow\quad
 \ISI\ \land\ \forall A\in\LO\ (\Emb(L,A)\to\neg\WO(A)).
\]
In particular $\Emb(L,K)$ implies $P_L\to P_K$.
\end{prop}
For the last implication compose the two arrays. At each argument,
the inner value settles first, and the outer approximation then
settles at that value.

\paperpartinline[I]{Cuts and jump inversion}
\section{A test for arithmetical comprehension}\label{X:criteria}
\begin{defn}[Listing the cuts]\label{X:list}

A \emph{cut} will mean an initial segment $I$ of $L$, including the
empty and the full segment. Write
\[
  \Lists(L)\ \equiv\
    \exists T\subseteq\N^2\ \forall I\
      (I\text{ is a cut of }L\longrightarrow\exists r\ I=T_r),
  \qquad \NC(L)\ \equiv\ \neg\Lists(L),
\]
where $T_r=\{x:(r,x)\in T\}$. In particular the other rows are
unrestricted. One can make all rows cuts by processing the points in
numerical order and keeping each proposed bit unless the earlier
answers force the other choice. This recursive procedure preserves
every correct row. A cut $I$ is \emph{descending} if $L\minus I$ is
nonempty and has no least point. Listing these cuts suffices, since
we can adjoin the full segment and all rows $\{x:x<_L a\}$.

\end{defn}

\begin{ex}[The middle cut]
In $\omega+\omega^*$ the left summand is the only descending
cut. A proper initial segment inside $\omega$ leaves a least
omitted natural number. Once a point of the reverse part has
been included, any nonempty remainder has a least point as well.
For a computable copy the middle cut exists externally. Whether
a given model sees it will be important.
\end{ex}

\begin{thm}[Provability criterion]\label{J:th:criterion}
Fix a computable presentation $L$ provably total and linearly ordered
in $\RCA$. The two assertions on each line are equivalent.
\begin{align*}
 \RCA+P_L\vdash\ACA
 &\quad\Longleftrightarrow\quad
 \RCJ\vdash\Lists(L),\\
 \RCA+P_L+\COH\vdash\ACA
 &\quad\Longleftrightarrow\quad
 \WKL+\exists 0'\vdash\Lists(L).
\end{align*}
Here $\exists 0'$ means existence of the ordinary halting set.
The equivalences persist if provability is replaced throughout
by validity in $\omega$-models. Adjoining $\WKL$ on the left
preserves all $\Pi^1_1$ consequences, with or without $\COH$. In the second line $\COH$ on the left
may also be replaced by $\RT$, with the same conservation of
$\Pi^1_1$ consequences over the version with $\COH$
(Corollary~\ref{J:cor:rt}).
\end{thm}

For example, the right side of the first line fails if the
$0'$-computable cuts cannot be put into a single $0'$-computable
table. Even when each cut is individually computable from $0'$,
the requirement of one table has mathematical content. The
$\omega$-model version for this case is given in
Corollary~\ref{J:cor:small}.

The proof identifies the models behind the two lines. For a
two-sorted model $\cM=(M,\cS)$ define
\[
 \Jump(\cS)=\{B\subseteq M:\text{ for some }Z\in\cS,\
                  B\le_T Z'\}.
\]
Jumps and computations here are interpreted on $M$. A reduction
uses an index in $M$, must be total there, and uses $M$-finite
computation records. The set $Z'$ is specified externally by
halting in $(M,Z)$. If $\cM\models\Base=\RCA+\ISI$, this is
precisely its family of $\Delta^0_2$-definable sets, allowing
parameters. We give the relevant coding details in
Section~\ref{J:sec:target}.

\begin{defn}[Descent requirement]\label{X:des}
Let $\J=\Jump(\cS)$ for a model $(M,\cS)$ of $\Base$. For an
order $L$ on $M$ in $\J$, write $\mathsf{Des}_{\cS,\J}(L)$ if
every order $A\in\cS$ admitting an embedding $L\to A$ in $\J$
has a descent in $\cS$.
\end{defn}

If $L\in\cS$, this is precisely $P_L$ by
Proposition~\ref{J:th:general} and Lemma~\ref{J:lem:models} below.
The definition also makes sense for an order present only in $\J$.
This extra generality will allow the same theorem to handle all
priority orders of a single predilator.

\begin{thm}[Simultaneous realization]\label{J:th:real}
Let $(M,\J)$ be a countable model of $\RCA$ containing $X'$.
Fix a nonempty finite or countable family $\mathcal L$ of orders
on $M$ belonging to $\J$. The following are equivalent.
\begin{enumerate}
\item $(M,\J)\models\NC(L)$ for every $L\in\mathcal L$.
\item There exists a second-order part $\cS$ such that
$(M,\cS)\models\Base$,
\[
 X\in\cS,\qquad X'\notin\cS,\qquad
 \Jump(\cS)=\J,\qquad
 \mathsf{Des}_{\cS,\J}(L)\text{ for every }L\in\mathcal L .
\]
\end{enumerate}
In (ii) one may additionally require $\WKL$. Alternatively one
may require the absence of a diagonally nonrecursive function
relative to $X$. In either case $(M,\cS)$ satisfies cohesiveness
exactly when $(M,\J)$ satisfies weak K\"onig's lemma.
\end{thm}

When all the orders are computable in $X$, they belong to the lower
model, so (ii) asserts simultaneous realization of the corresponding
$P_L$. In the general case the family and the collection of embedding
tasks are enumerated externally. No internal sequence listing the
members of $\J$ is needed. Theorem~\ref{J:th:ram} adds Ramsey's
theorem when the upper model satisfies weak K\"onig's lemma.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
 model/.style={draw=accent,rounded corners=2pt,inner sep=6pt,fill=pale,minimum width=3.0cm,align=center}]
\node[model] (up) at (0,1.05) {$(M,\mathcal J)$\\$X'\in\mathcal J$};
\node[model] (dn) at (0,-1.05) {$(M,\mathcal S)$\\$X\in\mathcal S,\ X'\notin\mathcal S$};
\draw[->,line width=.7pt,accent] (dn.west) .. controls (-3.15,-1) and (-3.15,1) ..
 node[midway,left,black,font=\footnotesize,align=right]{take all sets\\below jumps} (up.west);
\draw[->,line width=.7pt,accent] (up.east) .. controls (3.15,1) and (3.15,-1) ..
 node[midway,right,black,font=\footnotesize,align=left]{code sets and\\solve descents} (dn.east);
\end{tikzpicture}
\caption{The two models have exactly the same numbers. A cut omitted
by each proposed table in $\mathcal J$ allows the construction
of the required descents in $\mathcal S$.}\label{X:jumpfig}
\end{figure}

\sect{Related results}
The assertion that every scattered linear order has countably
many initial segments is equivalent to arithmetical transfinite
recursion over $\ACA$ by Frittaion and Marcone
\cite[Theorem 4.8]{FM}. Their result concerns all orders
simultaneously. Here the cut assertion is tested for the given
order in a second model on the same numbers. The use of a
jumped model for cohesiveness is due to the characterization
in Belanger \cite[Theorem 3]{Bel}, following Jockusch--Stephan
and Friedman--Simpson--Smith. Our construction uses familiar
jump inversion and low basis arguments, as in \cite[Section 2
and Appendix A]{Bel}. The point specific to dilators is the
equivalence between the failure of a cut enumeration and the
possibility of solving every limit-embedding instance while
keeping the prescribed jump model.

The distinction between computing each set in a family and computing
one sequence containing the family also occurs in Jockusch's study of
uniform enumeration of recursive sets \cite{Jock} and in Marker's
work on codes for Scott sets \cite[Section 7]{Mark}. Here the family
being listed depends on the very model in which a table is sought.
Passing to a larger ideal can introduce new cuts as well as new
tables. Neither direction of persistence follows from inclusion of
the ideals alone.

\section{The initial segment selected by a descent}\label{J:sec:target}

\begin{lem}[Changing the second-order part]\label{J:lem:models}
If $(M,\cS)\models\Base$, then $(M,\Jump(\cS))\models\RCA$
and $\Jump(\cS)$ is the family of $\Delta^0_2$ sets over $(M,\cS)$.
Conversely, if $(M,\J)\models\RCA$ and $Z'\in\J$, the ideal of
sets computable in $Z$ on $M$ satisfies $\Base$. The latter
conclusion holds also for the union of an increasing sequence
of such ideals.
\end{lem}
\begin{proof}
A bounded computation using $Z'$ can be described by a finite
list of positive halting witnesses and a universal check on
the negative answers. For any fixed bound, the required finite
jump bits can be coded by $\Sigma^0_1$ induction with $Z$,
by maximizing the number of positive answers witnessed.
Thus convergence relative to $Z'$ has a $\Sigma^0_2(Z)$
description, and both outcomes of a total binary computation
give complementary descriptions. Conversely a pair of
complementary $\Sigma^0_2(Z)$ formulas can be searched in
parallel using $Z'$ to decide the universal tests. We join
any finitely many old parameters into $Z$.

For clarity, bounded tests in sets with complementary
$\Sigma^0_2$ definitions are again $\Delta^0_2$ under $\ISI$.
For the positive description collect the witnesses for the
finitely many chosen answers by $\Sigma^0_2$ bounding, and
code the finite choices using bounded comprehension for
$\Sigma^0_2$ formulas. The latter follows by induction on the
size of the finite domain, or by maximizing the size of a
verified sublist. Use the other output for the complementary
description. It follows that $\Sigma^0_1$ induction in the new
predicates is available and that recursive comprehension in them
stays within this family.

In the opposite direction $Z$ is computable in $Z'$ by the
one-query halting test. In $(M,\J)$, a $\Sigma^0_2(Z)$
predicate becomes $\Sigma^0_1(Z')$ by the same universal test.
This gives induction with $Z$. Substitution of sets computable
in $Z$ preserves the complexity, using both descriptions of
their membership tests and bounding finite computations.
Every induction or comprehension instance in the union has
only finitely many parameters, all available at one stage.
\end{proof}

\subsection{How a putative list discloses a jump}
The descent must provide information in the lower model even though
the table is available only in the upper one. We approximate the
table and one jump in the same column. A third entry approximates
the finite order of the labels. This will give a single proof for
both ordinary orders and orders existing only in the jump model.

\begin{lem}[A missing row]\label{J:lem:necessary}
Suppose $(M,\cS)\models\Base$, put $\J=\Jump(\cS)$, and let
$L\in\J$ satisfy $\mathsf{Des}_{\cS,\J}(L)$. For every binary
table $T\in\J$ and every $Y\in\cS$ there is a descending cut
$I\in\J$ of $L$ such that
\[
           (\exists r\ I=T_r)\quad\Longrightarrow\quad Y'\in\cS.
\]
In particular, if $(M,\J)\models\Lists(L)$ then
$(M,\cS)\models\ACA$. The hypothesis applies to every order
$L\in\cS$ for which $(M,\cS)\models P_L$.
\end{lem}
\begin{proof}
Fix $Y$ and $T$. By Lemma~\ref{J:lem:models} and the limit
lemma \cite[Section 2]{I}, there is an array $b_s(i)$ in $\cS$
converging to the following triple in column $i$.

\[
       b(i)=\big(g_i,\ Y'(i),\ (T(r,i))_{r\le i}\big).
\]
Here $g_i$ is the position of $i$ when inserted into the
previous finite order $L\res i$, counted from zero. Require
every stage guess of $g_i$ to be at most $i$. There are
simultaneously convergent approximations for each finite
part by $\Sigma^0_2$ bounding.

Write $K_i$ for the last change stage of the triple, with
zero an allowed change stage. Use the tree of nonempty
strings $\sigma$ of change stages such that
$b_u(i)=b_{\sigma(i)}(i)$ whenever
$i<|\sigma|$ and $\sigma(i)<u<|\sigma|$. True nodes
$t_i=(K_0,\ldots,K_i)$ are in $\J$ as a sequence.
The codes of nodes of bounded length are bounded. The same
holds for nodes with first error at or before any given
$h$. An error at $i$ is a guess below $K_i$, so length is
at most $K_i$. Bound the first $h+1$ change stages, then
bound all change stages up to the resulting length bound,
using $\Sigma^0_2$ bounding twice.

\sect{Local finite orders}
Each string of length $k$ supplies a finite order on the
labels $0,\ldots,k-1$ by successively inserting label $i$
at the position in $b_{\sigma(i)}(i)$. A node has label
$k-1$. Order comparable nodes by their labels in the longer
node's finite order. For incomparable nodes let $d$ be the
length of their common prefix. Locate each last label in a
gap of the shared order on $d$ labels, using its own local
finite order. Different gaps decide the comparison. Within
the same gap compare the two different change stages at
position $d$ numerically. Denote the resulting order by $B$.
All comparisons are in $\cS$. For transitivity restrict to
a finite prefix-closed tree, allowing the empty root. In
each gap of the ancestor labels, the child subtrees restricted
to that gap are concatenated by the child index. Inside each
child the new label subdivides its own gap, leaving the others
in place. Induction on the remaining height verifies the
comparison rule. This argument uses precisely the coherence
of the local orders along each branch.

The true nodes embed $L$ into $B$ in $\J$. The descent requirement now gives a descent
$(x_n)$ in $B$ in $\cS$. For a node $x$ with true prefix
of length $d$, maximal with this property, let $p(x)$ be the
largest of the ancestor labels $i<d$ at or below its last
label in the local order, or a formal bottom if there is none.
For true nodes this is their own label. Directly from the
gap comparison,
\[
                 t_i\le_B x\quad\longleftrightarrow\quad
                                      i\le_L p(x),
\]
where the right-hand side is false at bottom. Indeed after
an error at $d$ a true continuation in the same gap always
goes to the larger child. A true continuation below $x$
must be in a strictly earlier gap. Also a node below a false
$x$ with the same projection is a true ancestor or errs
no later than $d$. A true node is least in its fibre. The
code bounds thus show that $p(x_n)$ is nonincreasing and
drops strictly again after every index. In particular it
never reaches bottom. In $\J$ this sequence eventually avoids
every numerically bounded set of labels. Take the least
visited label in that finite set in $L$-order, if any, then
a drop below it. The finite set of visited labels is coded
by $\Sigma^0_1$ induction in $\J$.

\sect{Recovering the cut}
Use the initial segment
\[
                 I=\{i:\forall n\ t_i\le_B x_n\}.
\]
It belongs to $\J$. First compute $t_i$ there, then use the
jump of the join of the old coded data $B,(x_n)$ to decide
the search for a smaller $x_n$ with that node as a number
parameter. This avoids an additional jump of the limit
order. We have $p(x_n)\notin I$ for every $n$ by the later
drop. If $i\notin I$ then some $p(x_n)$ is strictly below $i$.
As each such projection is itself outside $I$, the upper side is
nonempty and has no least member.

Suppose $I=T_r$. Fix $N$ such that $p(x_n)\ge r$ in numerical
order for all $n\ge N$. The two numbers $r,N$ may be used in a
lower-model computation. No index for $T$ will be required.

To compute $Y'(h)$ in $\cS$, search for $n\ge N$ with
$|x_n|>h$ such that each $r\le i\le h$ at or below the
last label in the local order of $x_n$ has row bit $r$
equal to one in $b_{x_n(i)}(i)$. This search terminates.
Indeed $p(x_n)>h$ numerically implies that the longest true
prefix includes position $h$, so eventually the nodes are
correct through $h$. Moreover the
projections lie below every label outside $I$ of numerical
code at most $h$. For the latter assertion take the least
of those finitely many labels and use the defining test for
$I$. Conversely a successful $n$ cannot have $p(x_n)\le h$
numerically. That label would be tested, and its bit would
be a correct zero. Thus $p(x_n)>h$ and the triple at position
$h$ is correct. Reading its middle bit proves the assertion.
\end{proof}

\begin{rem}[When the order is already in the lower model]
For $L\in\cS$ use its true insertion positions at every stage.
Writing $j_n$ for the last label of $x_n$, the same cut is
$L\minus\{i:\exists n\ j_n<_L i\}$. In fact $p(x_n)\le_L j_n$,
so a smaller label forces a smaller projection. Conversely,
if a projection is below $i$, all later projections stay below $i$.
Once the true prefixes include numerical position $i$, any last
label at or above $i$ would put $i$ among the candidates for the
projection. The local-order proof avoids having to perform this
comparison in a model that lacks $L$.
\end{rem}

\section{Solving one instance with prescribed jump bounds}
\label{J:sec:one}

We now work in a fixed countable $(M,\J)\models\RCA$. Let
$Z'\in\J$ and $X\le_T Z$. Our main omission requirement is
\[
             C=X'\not\le_T Z .
\]
An alternative requirement is that there is no $Z$-computable
function $f$ with $\Phi_n^X(n)\ne f(n)$ whenever the computation
on the left halts. We call such an $f$ a $\DNR^X$ function.
It suffices to preserve either requirement. The second implies
the first since $X'$ computes a $\DNR^X$ function.

\begin{lem}[Descent with a controlled jump]\label{J:lem:solve}

Suppose $A$ is computable in $Z$, and both the order $L$ and an
embedding $e:L\to A$ are computable in $Z'$. Assume
$(M,\J)\models\NC(L)$.

There is an infinite descent $G$ in $A$ with $(Z\oplus G)'\in\J$.
Either omission requirement holding of $Z$ may be required to hold
of $Z\oplus G$. More precisely, one table computable in $Z'$
suffices. For any descending cut $I\in\J$ missed by that table
we can take
\[
                        (Z\oplus G)'\le_T Z'\oplus I .
\]
\end{lem}
\begin{proof}

This includes the case of a $Z$-computable limit approximation
to $e$, since we may search with $Z'$ for a stage after which a
given entry does not change. Only the enumeration of possible
endpoints must be performed with the weaker oracle $Z$.

For each index $d$ let $W_d^Z$ be the corresponding computably
enumerable set relative to $Z$, restricted to $A$. Use the table
whose $d$-th row is
\[
       B_d=\{i:\exists a\in W_d^Z\ (e(i)\le_A a)\}.
\]
It is total in $Z'$ since we can first compute $e(i)$ and
then ask one halting question with that number as a parameter.
Adjoin all nondescending cuts as described in Definition~\ref{X:list}.
Choose a cut $I$ in $\J$ missing from the table and let
$J=L\minus I$. Use finite strictly descending stems in $A$ with
last point in
\[
                    \{a:\exists j\in J\ (e(j)\le_A a)\}.
\]
This need only be a predicate. A legal stem carries such a
witness $j$. Start with any $e(j)$ for $j\in J$ and extend
whenever needed using a smaller member of $J$. We use finite
oracle computations whose questions about the sequence have
all been settled by the given stem.

\begin{ex}[What a row records]
Suppose the endpoints of some search lie cofinally below a point
$a$ of $A$ and never reach $a$. Then its row is precisely
$\{i:e(i)<_A a\}$. If this row is properly contained in the missed
cut, a single element of the difference bounds the endpoints.
The proof below uses that element even when no such $a$ exists.
\end{ex}

\sect{Two certificates}
For a fixed stem $\sigma$ and a fixed computation, enumerate the
last points of \emph{all} descending extensions of $\sigma$
on which the computation converges. Allow the unchanged stem.
The extensions here have no membership restriction. The resulting
set $W$ is c.e.\ in $Z$. A convergent legal extension with its
witness certifies convergence. If there is none, the corresponding
row $B_d$ lies inside $I$. It differs from $I$, so there is
$i\in I$ with no endpoint in $W$ at or above $e(i)$.
Such an $i$ certifies divergence on every legal continuation.
The negative test is decidable by $Z'$ after computing $e(i)$.
Search for these two certificates in parallel using $Z'\oplus I$.
This procedure decides each desired jump bit.

\sect{Omitting $X'$}
For a functional with oracle $Z\oplus G$, search over all inputs
for either a legal finite computation disagreeing with $C$ or
a divergence certificate. Both searches are effective in
$Z'\oplus I$. Suppose neither succeeds. On each input a legal
convergent extension is then possible, and all such answers
are correct. Consider the endpoints of arbitrary descending
extensions giving a zero on some $n$ with $n\in C$.
This set is c.e.\ in $Z$, since $C$ is c.e.\ in $Z$.
None of these endpoints is legal. The same row argument finds
one $i\in I$ below whose image all such endpoints lie.
Now $n\notin C$ holds exactly when an extension ending at
or above $e(i)$ gives a zero on $n$. This enumerates the
complement of $C$ in $Z$, using the two finite constants
$\sigma,e(i)$. Together with its enumeration this computes
$C$ in $Z$, a contradiction. Restricting attention to erroneous
\emph{zero} answers is what keeps the table computable in $Z'$.

\sect{Omitting diagonal functions}
For this option the forbidden answers are the pairs $(n,a)$ with
$\Phi_n^X(n)=a$. Again they are c.e.\ in $Z$. If no legal
extension gives a forbidden answer and there is no divergence
certificate on any input, the endpoints of all extensions with
a forbidden answer admit the same bound $e(i)$. Searching for
the first answer at or above $e(i)$ separately on each input
computes a $\DNR^X$ function in $Z$, again impossible.

\sect{Running the construction}
At step $m$ decide jump bit $m$, settle the omission requirement
for functional $m$ if requested, and lengthen the stem. Choose
the first certificate in a fixed dovetailing at each search.
All prior decisions persist. To make explicit the internal
recursion, use records of the searches with the finite witnesses
of legality. Tests on completed records are recursive in
$Z'\oplus I$. Existence of a run of length $m$ ending with a
witnessed legal stem is $\Sigma^0_1$ in these parameters.
The arguments above give the successor step for every such
stem, so $\Sigma^0_1$ induction gives runs of all lengths in $M$.
The union and the sequence of jump decisions are computed by this
same oracle. Each halting computation in the union uses information
settled by some stem, which verifies that the decisions give the
actual jump.
\end{proof}

\begin{lem}[Coding and binary trees]\label{J:lem:coding}
With $Z',X$ as above the following steps are possible.
\begin{enumerate}
\item For $D\in\J$ choose $G$ with
$(Z\oplus G)'\equiv_T Z'\oplus D$, preserving either omission
requirement that holds of $Z$.
\item For any infinite $Z$-computable binary tree choose a path
$G$ with $(Z\oplus G)'\le_T Z'$. If $C=X'\not\le_T Z$,
one can also keep $C\not\le_T Z\oplus G$.
\end{enumerate}
\end{lem}
\begin{proof}
For (i) use arbitrary finite binary extensions. First decide
jump bit $m$ by asking $Z'$ whether a convergent extension
exists and taking the first one if it does. For the omission
step search for an extension giving a wrong answer to $C$
or a forbidden diagonal answer, as appropriate, or for an input
with no convergent extension. If neither is possible, first
convergences compute $C$ or a diagonal function in $Z$.
All these choices are deterministic in $Z'$ with the current
stem. Now append the bit $D(m)$. The jump decisions give the
upper bound. With $G$ and $Z'$ one reconstructs the deterministic
steps and reads the appended bits in order. Both are available
from $(Z\oplus G)'$, proving the reverse reduction.

For (ii) keep an infinite $Z$-computable subtree. To decide
a jump bit, test infinitude of the subtree on which the
computation has not converged by the length of the node, using
only queries settled by that node. This is a $Z'$ test because
each level is finite. If it is infinite, restrict to it.
Otherwise all sufficiently long nodes give convergence. At
each step also restrict to an extendible node of increasing
length, found by $Z'$, keeping its prefixes.

For the omission step search for an input whose corresponding
nonconvergence subtree is infinite, or for an extendible node
giving a wrong answer to $C$. Restrict accordingly. If neither
exists, for each input some finite level has convergence on all
its nodes. At that level every node giving an incorrect output
has bounded extensions. Finitely many such bounds can be collected
using $\Sigma^0_1$ bounding, with the single correct output
as a number parameter. Thus a later level has convergence with
the same output on every node. Searching for the first such
level computes $C$ in $Z$. This argument uses no path in the
original model.

The recursions have the same internal justification as in
Lemma~\ref{J:lem:solve}. For the binary tree argument the current
index can always be taken to describe the original tree with
finitely many explicitly bounded tests and cone restrictions.
Infinitude of the current tree is decidable in $Z'$, so it can
be included in the test on each completed record.
\end{proof}

\section{Realization and transfer}\label{J:sec:transfer}

\begin{proof}[Proof of Theorem~\ref{J:th:real}]
Necessity follows from Lemma~\ref{J:lem:necessary}. For sufficiency,
start with $Z_0=X$. At all stages maintain $Z_s'\in\J$ and
$X'\not\le_T Z_s$. In the version omitting diagonal functions
maintain instead the absence of a $Z_s$-computable $\DNR^X$
function. This holds initially by applying a putative function
to its own index. At a stage replace $Z_s$ by $Z_{s+1}=Z_s\oplus G$
using one of the following steps.
\begin{enumerate}

\item For $L\in\mathcal L$, an order $A$ computable in an earlier
oracle and an embedding $e:L\to A$ in $\J$, first code $L\oplus e$
into a stage jump by Lemma~\ref{J:lem:coding}(i). With the enlarged
top now denoted by $Z$, the data satisfy $A\le_T Z$ and
$L\oplus e\le_T Z'$. Apply Lemma~\ref{J:lem:solve} to add a descent.
The two successive extensions may be regarded as a single step.

\item For a prescribed $D\in\J$ apply Lemma~\ref{J:lem:coding}(i).
\item In the version with $\WKL$ solve an earlier binary tree
instance by Lemma~\ref{J:lem:coding}(ii).
\end{enumerate}
The scheduling is external and countable. Include every index
in $M$ for the orders at each previous stage, each of the countably
many eligible upper-model embeddings, and every
member of $\J$ in the second step. No internal enumeration of
$\J$ is asserted. Let
\[
                  \cS=\bigcup_{s\in\mathbb N}
                         \{B\subseteq M:B\le_T Z_s\}.
\]

The union satisfies $\Base$ by Lemma~\ref{J:lem:models}.
Every order in it is computable at some finite stage. The first
task therefore gives $\mathsf{Des}_{\cS,\J}(L)$ simultaneously for
all $L\in\mathcal L$. In the coding task every member of $\J$
is placed below a stage jump. The
inclusions $\Jump(\cS)\subseteq\J$ and $\J\subseteq\Jump(\cS)$
follow respectively from the jump bounds and the coding steps.
The omissions persist by the definition of the union. Finally,
$\COH$ asserts that every sequence of sets has an unbounded
set almost contained in or almost disjoint from each member,
where exceptions are bounded. By \cite[Theorem 3]{Bel}, over
$\RCA$ with $\Sigma^0_2$ bounding this is equivalent to the
path principle for $\Delta^0_2$ binary trees with $\Delta^0_2$
paths. Lemma~\ref{J:lem:models} identifies it with $\WKL$ in
$(M,\J)$.
\end{proof}

\begin{thm}[Transfer with parameters]\label{J:th:transfer}
Let $\theta(X)$ be arithmetical, and let $L$ be a fixed
presentation as in Theorem~\ref{J:th:criterion}. Either use
$B=\RCA$, $H$ empty, or use $B=\WKL$, $H=\COH$. With empty
summands suppressed, we have
\begin{align*}
 \RCA+P_L+H+\neg\ACA &\ \vdash\ \forall X\,\theta(X)\\
 &\Longleftrightarrow\
 B\ \vdash\ \forall X\,\big((\exists X'\ \land\ \NC(L))
                            \longrightarrow\theta(X)\big).
\end{align*}
Here $\exists X'$ is the assertion that the jump of $X$ exists
as a set, and $\neg\ACA$ abbreviates failure of closure under
the Turing jump. One may add $\WKL$ on the left. The statement
also holds for $\omega$-model consequence in place of
provability on both sides.
\end{thm}
\begin{proof}
Take a countable countermodel on the left with witness $X$.
Its jumped model satisfies the right-hand hypotheses by
Lemmas~\ref{J:lem:models} and~\ref{J:lem:necessary} and the quoted
characterization of $\COH$. The same $X$ witnesses failure
of $\theta$. In the other direction start with a countable
countermodel on the right. Theorem~\ref{J:th:real} produces a
countermodel on the left with this same $X$, even with $\WKL$.
The arithmetic statement about $X$ is absolute on the fixed
numbers. Countable countermodels suffice by first-order
completeness in the two-sorted language. For $\omega$-models
one can first take a countable elementary substructure, since
all standard numbers are named by numerals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{J:th:criterion}]
Take $\theta$ to be a contradiction. A model with some $X'$
has $0'$, and a model with $0'$ has the jump of the empty set.
This proves the two equivalences. For the conservation claims,
a countermodel of a $\Pi^1_1$ sentence in which $\ACA$ holds
already satisfies $\WKL$. Otherwise apply
Theorem~\ref{J:th:transfer}, joining the finitely many witnesses
to the failure into $X$.
\end{proof}

The proof also gives the relativized test. For a presentation
computed from $X$ under an arithmetic hypothesis $\psi(X)$
ensuring totality and linearity, the conclusion $P_{L(X)}\to\ACA$
for all such $X$ is equivalent at the level of provability to
$\Lists(L(X))$ for all such $X$ with $X'$ available, with the
same choice of backgrounds. One uses $X$ in the construction
and includes $\psi(X)$ among the arithmetic conditions.
These are equivalences of consequences of theories. The jump
construction changes the second-order part.

\begin{cor}[A dichotomy for combinatorial consequences]\label{J:cor:dnrj}
If $\RCA+P_L+H$ does not prove $\ACA$, it has a countable model
failing both $\WKL$ and $\SRT$, where $H$ is as in
Theorem~\ref{J:th:transfer}. The same holds with $\omega$-models
if nonimplication is witnessed by an $\omega$-model.
\end{cor}
\begin{proof}
Use the diagonal-function option in Theorem~\ref{J:th:real}
with $X=\varnothing$, applied to a countermodel of the
list assertion in Theorem~\ref{J:th:criterion}. The tree of
binary strings avoiding the diagonal outputs seen by their
length is infinite and has no path in the resulting model.

For the other assertion, in the jumped model construct a binary
colouring $b$ using $0'$. At step $e$, if $\Phi_e(e)$ codes a
set of $3e+2$ distinct numbers, assign opposite colours to two
as yet unassigned members. At most $3e$ numbers were assigned
earlier. Assign $e$ colour zero if it remains unassigned.
This is a finite recursion in $0'$ for each bit. A computable
limiting approximation $b_s(x)$ exists in the lower model by
Lemma~\ref{J:lem:models} and \cite[Section 2]{I}.
Set $c(x,y)=b_y(x)$ for $x<y$. An infinite homogeneous set for
this stable colouring would be monochromatic for $b$.
Mapping $e$ to the code of its first $3e+2$ elements gives
the excluded diagonal function.
\end{proof}

\begin{cor}[A single jump]\label{J:cor:small}
Let $L$ be $X$-computable. The following are equivalent.
\begin{enumerate}
\item No $X'$-computable table covers all $X'$-computable cuts of $L$.
\item There is an $\omega$-model of $\RCA+P_L+\WKL$ containing
$X$ all of whose members $Y$ satisfy $(X\oplus Y)'\le_T X'$.
\end{enumerate}
If every cut is individually computable in $X'$, existence of an
$X'$-computable table covering all cuts is equivalent to validity
of $P_L\to\ACA$ in all $\omega$-models of $\RCA$ containing $X$.
\end{cor}
\begin{proof}
For the equivalence use the ideal below $X'$ as $\J$.
A model in (ii) has exactly this jump ideal and omits $X'$.
For the last assertion any such table belongs to the jump
ideal of every model containing $X$. Apply
Lemma~\ref{J:lem:necessary}. In the absence of the table use (ii).
\end{proof}

\begin{cor}[Cohesiveness and individual cuts]\label{J:cor:coh}
If every cut of an $X$-computable $L$ is computable in $X'$, then
$P_L+\COH$ implies arithmetical comprehension in $\omega$-models
containing $X$. In particular this holds if $L$ has external
Hausdorff rank at most two.
\end{cor}
\begin{proof}
Under $\COH$ the jump model satisfies $\WKL$. It contains a
total binary extension of the universal partial binary function
relative to $X'$, by the tree of finite approximations agreeing
with all answers seen so far. Its rows include every
$X'$-computable cut. Apply Lemma~\ref{J:lem:necessary}.

For the last claim use rank in the sense of an embedding into
the finite-support power $\Z^{(2)}$, ordered at the highest
differing coordinate. Write $a\sim b$ if their closed interval
is finite. The quotient has finite intervals, since the
finite range of highest coordinates between two points bounds
the number of classes there. A cut with a greatest point on
the left or a least point on the right is computable from
that point. The two trivial cuts are computable. Any remaining
cut separates two consecutive classes, with representatives
$a<b$ on opposite sides, since the quotient is locally finite.
For $a\le x\le b$ exactly one of $a\sim x$ and $x\sim b$ holds.
The relation $\sim$ is c.e.\ in $X'$, by searching for a
numerical bound on the interval. Run the tests in parallel.
The two representatives may depend on the cut.
\end{proof}

\begin{lem}[The rational diagonal argument]\label{X:diagonal}
Over $\RCA$, if an order $L$ contains a coded copy of $\Q$, then
$\NC(L)$ holds.
\end{lem}
\begin{proof}
Let $g:\Q\to L$ be the embedding. Given a table $T$, construct
nested open rational intervals whose successive closures lie
in the preceding interval. At step $n$ first make the images of
the interval lie strictly on one side of point $n$ of $L$. Two
disjoint closed subintervals suffice, since at most one pair of
endpoint images can bracket $n$. Then choose an interior rational
$q$. Move strictly to its left if $g(q)\in T_n$ and strictly to
its right otherwise. Declare a point included if the successive
intervals eventually lie above it in image order. Its own step
settles its membership, so this is a coded cut. The second move
makes it differ from row $n$. All choices require only finite
search and comparisons.
\end{proof}

\section{External lists and finite-support powers}\label{J:sec:power}

This section concerns genuine well-orders and \emph{all} cuts in
the ambient set theory. The distinction from a list internal to a
jump model will be important. For a countable order $\beta$ let
$\Z^{(\beta)}$ consist of integer-valued functions of finite
support on $\beta$, compared at the greatest differing coordinate.
This is the convention in \cite[Remark 3.14]{F}.

We first prove a finite-support observation in the weak base.
It will be applied to cuts already present as sets. No
definition of the cut from a sequence is required.

\begin{lem}[Thresholds for cuts]\label{O:lem:threshold}
In $\RCA$, let $\beta$ be a well-order and let
$f:L\hookrightarrow\Z^{(\beta)}$ be a coded embedding.
Then a single table lists all initial segments of $L$.
\end{lem}
\begin{proof}
Take a nontrivial initial segment $I$. For $a\in I$ and
$b\notin I$ let $d(a,b)$ be the highest differing coordinate
of $f(a)$ and $f(b)$. Some pair attains a least such coordinate
$\xi$. Otherwise, starting with any pair, the search using
$I$ for a pair with smaller coordinate gives a coded descent
in $\beta$. Fix a minimizing pair. On $[a,b]$ all higher
coordinates equal the same finite restriction $v$, and
the values at $\xi$ lie in a bounded integer interval.
Let $k$ be the greatest value at $\xi$ attained there on
the $I$ side, available by $\Sigma^0_1$ induction. No point
on the other side in $[a,b]$ has this value, by minimality.
Consequently for any $x\in L$,
\[
 x\in I\quad\longleftrightarrow\quad
 f(x)\res(\xi,\infty)<v\ \ \lor\
 \big(f(x)\res(\xi,\infty)=v\ \land\ f(x)(\xi)\le k\big).
\]
Inside the interval this was just proved. Outside, use the
comparisons with $a,b$ and the strict gap between the two
sides at coordinate $\xi$. Enumerating all coordinates,
finite restrictions and integers, and adding the two trivial
rows, gives the table. Invalid data can give arbitrary rows.
\end{proof}

\begin{ex}[A threshold in an integer square]
In $\Z^{(2)}$ the cut defined by $x(1)\le -2$ has no last
point and its complement has no first point. Every pair across
the cut differs at coordinate $1$. The cut inside the next
block ending at $(5,-1)$ instead has a crossing at coordinate
$0$ with the higher restriction $x(1)=-1$.
\end{ex}

\begin{thm}[Effective presentation of a rank bound]\label{J:th:power}
For a $D$-computable linear order $L$ the following are equivalent.
\begin{enumerate}
\item Some $D$-computable binary table contains all cuts of $L$.
\item For some $D$-computable well-order $\beta$ there is a
$D$-computable embedding $L\hookrightarrow\Z^{(\beta)}$.
\end{enumerate}
The constructions are uniform in the indicated data. In (ii) no
fixed bound on the type of $\beta$ is imposed.
\end{thm}
\begin{proof}
\emph{From a table to an embedding.}
Make every row a cut by the procedure of Definition~\ref{X:list}. Construct a tree
of convex intervals, starting with the entire order at the root.
At depth $n$ divide the current interval $R$ by row $n$. Treat its
two sides separately. On either side $S$, expose the elements in
order of increasing numerical code, tracking their convex hull
within $S$. The first element is a singleton layer. Whenever a
new element $r$ extends the hull, let $a$ be its old endpoint on
that side. The added layer consists of $r$ and the open interval
between $r$ and $a$. Make that open interval a child of $R$,
named by the side and $r$, even when empty. Elements which do
not extend the hull are already in an earlier layer.

Membership of a proposed child is a finite test through code $r$.
Thus the tree is $D$-computable. An infinite path would give a
sequence of nested open intervals with endpoints $l_n<u_n$,
both on the same side of row $n$. The union of the segments
$\{x:x\le_L l_n\}$ would contain every $l_n$ and omit every $u_n$.
For each $n$ this disagrees with row $n$ at one of its two
endpoints, a contradiction. Hence the Kleene--Brouwer order of
this tree is a well-order. Here extensions precede proper prefixes.
Indeed from a descent on a tree one extracts a path by successively
stabilizing the entries, which are nonincreasing natural numbers
on the respective tails.

Replace each node of that well-order by three consecutive
coordinates, obtaining $\beta$. At a node write, in decreasing
order of significance, the side, the layer, and the position in
the layer. Code the left and right sides by $0,1$. Give the first
layer value zero, a new left layer value $-r-1$, and a new right
layer value $r+1$. In a left layer put the endpoint before its
open interval and reverse these positions in a right layer,
using the two values $0,1$. In a singleton use zero. Recurse
into the child only for points in the open interval. All other
coordinates are zero.

For a point $x$ its layer is the first hull containing it,
found by looking through code $x$. At every recursive step
the new endpoint $r$ has code less than $x$ and is excluded
from subsequent intervals. This gives a finite computation
even without using the well-foundedness proof for termination.
The coordinates of a node outweigh all its descendants. For
two distinct points the first node at which they choose different
positions therefore compares their images correctly.

\emph{From an embedding to a table.}
Apply Lemma~\ref{O:lem:threshold} in the ambient universe.
Every actual cut is available there. Its witnessing parameters
may depend on that cut, but the table enumerating the threshold
tests is computed uniformly from the orders and the embedding.
This is the asserted $D$-computable table.

\end{proof}

\begin{cor}\label{J:cor:external}
For an $X$-computable $L$ of external rank at most two,
$P_L$ implies $\ACA$ on all $\omega$-models containing $X$ if
and only if $L$ has an $X'$-computable embedding into
$\Z^{(\beta)}$ for some $X'$-computable well-order $\beta$.
\end{cor}
\begin{proof}
Combine Corollary~\ref{J:cor:small}, the finite-distance calculation
in Corollary~\ref{J:cor:coh}, and Theorem~\ref{J:th:power}.
\end{proof}

Even in this corollary the target need not have rank two.
Here is a quantitative obstruction to choosing that target.

\begin{ex}\label{J:ex:stretch}
There is a computable order with a computable table of all
cuts, of external rank two, admitting no $0'$-computable
embedding into $\Z^{(2)}$.
\end{ex}
\begin{proof}
For each $n$ use a segment with named endpoints $a_n,b_n$.
Between them take an $\omega$-sum of slots indexed by $m$.
Test the $0'$-decidable event that $\Phi_n^{0'}(n)$ first
halts at step $m$ with output $u$. Use a machine convention
with output bounded by a fixed computable function $h(m)$ of
the step count. In slot $m$ put $h(m)+2$ nonempty reverse
blocks. Each starts as a singleton. At stage $s$ repeat the
bounded test with the stage approximation to $0'$. On a
positive answer add a new least point to each of the first
$u+2$ blocks. On other answers leave them fixed. Dovetail
all slots, with each initialized and treated at every
sufficiently late stage. Code points by order of creation.
The order is computable.

Only one slot per segment can have infinite blocks, each of
type $\omega^*$. Other slots are finite. Their trailing sum
has type $\omega$. Take the $\omega$-sum of the segments.
It is locally finite after quotienting by finite distance,
and contains an $\omega$-sum of copies of $\omega$, giving
rank two. The descending cuts occur only just before an
infinite reverse block, so listing all block boundaries and
all principal cuts, with the trivial cuts, suffices.

In a proposed $0'$-computable embedding let $f(n)$ be the
difference of the highest integer coordinates of $b_n$ and
$a_n$. Choose an index $n$ for $f$. Then the $n$-th segment
contains $f(n)+2$ distinct infinite reverse blocks. Points
chosen one from each are pairwise at infinite distance, whereas
the image interval has only $f(n)+1$ highest-coordinate values.
Points sharing such a value have finite distance. This is
impossible.
\end{proof}

\section{Ramsey's theorem in a prescribed jump model}
\label{J:sec:ramsey}

We strengthen the realization theorem even on nonstandard numbers.
The extra hypothesis on the upper model is exactly the one for
cohesiveness. We must solve two-colour partitions from that
model while keeping both the jump bound and the omission of $X'$.

We use the first jump method of Cholak, Jockusch and Slaman
\cite[Section 4.2]{CJS}. Two features of the argument below
are useful here. A single low code supplies all successive
partitions of the reservoir, including those at nonstandard
steps. Also, diagonalization against computation of $X'$ and
decisions of jump bits are treated as tasks of the same kind.
This prevents the two kinds of requirements from being met
on different sides. Related constructions with effectively coded
models and first-jump control appear in Ikari and Yokoyama
\cite[Theorems 2.20--2.21 and 3.1--3.2]{IY}. Here the chosen
upper model remains exactly the prescribed collection of jumps
and their computable reductions, with a specific jump omitted
from the lower model.

\begin{lem}[A low sequence of totalizations]\label{J:lem:tower}
Work in $(M,\J)\models\RCA$ with $Z'\in\J$ and
$C=X'\not\le_T Z$, where $X\le_T Z$. There is a sequence
$B=(B_n)_{n\in M}$ in $\J$ such that
\[
  (Z\oplus B)'\le_T Z',\qquad C\not\le_T Z\oplus B.
\]
Writing $V_n=Z\oplus B_{<n}$, the $n$-th column is a total
binary extension of the universal partial binary function
relative to $V_n$.
\end{lem}
\begin{proof}
Use a pairing increasing in the column number for fixed
position. Require agreement with each binary output of the
corresponding program in oracle $V_n$. These are effectively
closed constraints relative to $Z$. On a string of length $s$
run the indicated simulations for $s$ steps, suspending any
which request an unavailable earlier-column bit. Require
agreement at each visible cell where a binary answer is found.
Earlier rejections persist. At any length fill the available
columns in increasing order of their indices. The tests for
a column depend only on previously filled cells and $Z$, so
a finite string passing all tests exists by bounded recursion.
This proves infinitude of the tree, including for nonstandard
lengths. Conversely every halting computation on the full
sequence is checked at a sufficiently long level. Apply
Lemma~\ref{J:lem:coding}(ii) with omission.
\end{proof}

We describe explicitly how this code will be used. Given an
index for an infinite binary tree computable in $V_n$, choose
a path using $B_n$. At a node $\rho$ form the index of the
partial binary instruction, relative to $V_n$, which looks
for one of the two successor subtrees to have a missing
level and then outputs the other direction. Read the
corresponding bit of $B_n$. Starting with the empty string
and repeating this computation gives a path. Extendibility
of each chosen prefix follows by $\Pi^0_1$ induction, since
a missing level is witnessed by a finite search. In particular
the bit of the path at any specified position is obtained
by a bounded number of queries to $B_n$ with indices formed
from the tree index and earlier answers. The path algorithm
never has to execute the indexed search. It is total even
for a meaningless tree index, though its path property then
makes no assertion.

\begin{lem}[A two-colour partition]\label{J:lem:cjs}
Suppose $(M,\J)\models\WKL$, with $X\le_T Z$,
$Z'\in\J$ and $C=X'\not\le_T Z$. For any partition
$A_0\sqcup A_1=M$ with $A_i\le_T Z'$ there is an unbounded
set $G$ in one part such that
\[
                  (Z\oplus G)'\in\J,\qquad
                  C\not\le_T Z\oplus G .
\]
\end{lem}
\begin{proof}
Take $B$ as in Lemma~\ref{J:lem:tower}. If an unbounded subset
of either part is computable in $Z\oplus B$, use it. Henceforth
assume otherwise. Every unbounded reservoir computable in
$Z\oplus B$ meets both parts unboundedly, by deleting a bounded
initial segment if necessary.

Choose in $\J$ a total binary extension $E$ of the universal
partial binary function relative to $Z'$, using $\WKL$ on
the tree of finite approximations. It permits uniform choice
of a true one from two $\Pi^0_1(Z')$ assertions of which at
least one holds. The partial instruction waits for a refutation
and chooses the other assertion. This is the choice used in
\cite[Lemma 4.2]{CJS}.

The order of choices matters. The sequence $B$ gives paths for
trees computed from earlier columns. The set $E$ settles a different
question, namely which cell is unbounded. It need not be computable
from $Z\oplus B$. Thus $E$ may select a cell, but it must never be
used as an oracle in the definition of the reservoir that is passed
to a later step.

Keep finite sets $F_i\subseteq A_i$ and an unbounded common
reservoir $R$ above them. Initially the sets are empty and
$R=M$. At step $n$ the reservoir is given by a finite list
of previously chosen path cells using columns $B_j$ with
$j<n$, intersected with a tail. Thus it is computable in
$V_n$, and uniformly in $Z\oplus B$. Only points of the
reservoir can be added to the finite sets. A finite computation
on $Z\oplus(F_i\cup D)$, $D\subseteq R$ finite, is made
permanent when used by removing all points through its use
and through the new finite sets from the reservoir.

\sect{Two kinds of tasks}
For each side we have all jump questions and one omission
task for each functional. A finite set $D\subseteq R$
\emph{triggers} a jump question if the computation in
$Z\oplus(F_i\cup D)$ halts. It triggers the omission task
for $\Phi$ if on some input $a\in C$ this oracle gives
$\Phi(a)=0$. Both triggering conditions are c.e.\ in $Z$
on the supplied finite data, since $C$ is c.e.\ in $Z$.
At step $n$ treat the $n$-th pair of tasks, one on each
side, using a pairing of the full tagged task lists.

Consider the effectively closed class, relative to $V_n$,
of binary partitions of $M$ into cells $S_0,S_1$ for which
neither side $i$ has a triggering finite subset of
$R\cap S_i$. Infinitude of the defining tree is decidable
by $(Z\oplus B)'$ and hence by $Z'$, uniformly in the
finite record. If the tree has bounded height, the actual
partition $A_0,A_1$ must exhibit a trigger. Find it using
$Z'$, add its finite set on that side and truncate the
reservoir. This gives either a positive jump decision or
an incorrect answer to $C$.

If the tree is infinite, use $B_n$ to obtain a partition
in the class. Select an unbounded cell $R^*=R\cap S_i$
by $E$. Indeed, unboundedness of either cell has a
$\Pi^0_1(Z')$ test, since existence of a member past any
given bound is decidable by $(Z\oplus B)'$. At least one
is unbounded. Restrict the common reservoir to $R^*$.
For a jump question this guarantees divergence on that
side. For an omission task there is no false zero from
any finite extension on that side. Some $a\notin C$
must admit no zero answer at all from such an extension.
Otherwise the complement of $C$ is c.e.\ in $Z\oplus R^*$
by search for a finite zero answer, so $C\le_T Z\oplus B$.
Thus every continuation fails to compute $C$ on that side.
If desired the witnessing $a$ is found by $Z'$ using the
jump bound on $Z\oplus B$. In all cases record the side,
the settled task and, for a jump question, its answer.

For example, after a restriction at step $n$ the new reservoir is
an old finite intersection, one more path cell determined by
$B_n$, and a tail. Its description contains the chosen bit $i$,
not a program calling $E$ to recompute it. The next tree therefore
has a $V_{n+1}$-index. This distinction also applies to a
nonstandard finite list of such choices, for which there need
not be any external iteration of length $n$.

\sect{Length and induction}
After each step add a point of the current reservoir in each
of $A_0,A_1$ to the corresponding $F_i$, going above the
step number, and truncate past both points. These searches
terminate by the initial case distinction. The entire
construction uses $Z',B,E$. Here is the verification that
it runs through all numbers in $M$. A reservoir description
is a finite list of triples consisting of a column, a tree
index and a chosen side, with a final numerical cutoff.
Its membership test uses the bounded path algorithm preceding
the lemma, independently of whether the indices specify
infinite trees. The description obtained at a new step only
appends one triple or changes the cutoff. Thus, for any
syntactically valid description, unboundedness is uniformly
$\Pi^0_1$ in $(Z\oplus B)'$. One never needs an induction
predicate asserting correctness of a sequence of indices
for low sets.

For every completed finite run, $\Pi^0_1$ induction along
that record proves unboundedness of all its reservoirs.
The successor argument is the partition choice just proved,
and the remaining changes remove only a bounded part.
Membership of the finite sets in their prescribed parts and
the syntactic column bounds are recursive checks. With this
invariant, each completed run can be continued by the searches
above. Existence of a coded completed run of length $n$ is
$\Sigma^0_1$ in the given parameters, so $\Sigma^0_1$ induction
yields totality. All intermediate questions about finite
subsets and their uses are interpreted on $M$.

Take the unions $G_i$. Each is unbounded, and every decision
on its side holds of the union. A finite computation in the
union is settled once the cutoff exceeds its use. At least
one side has all its tasks settled, for a missed task on
each side would give a missed pair. On such a side the jump
is computable in the record by searching for each question,
and all reductions of $C$ have been defeated. This proves
the lemma.
\end{proof}

\begin{thm}[Ramsey realization]\label{J:th:ram}
In Theorem~\ref{J:th:real}, if $(M,\J)\models\WKL$ and (i)
holds, one can require both $\WKL$ and $\RT$ in (ii).
Conversely, $\RT$ in the lower model implies $\WKL$ in its
jump model. In the standard case, if every $D\in\J$ satisfies
$(D\oplus X')'\le_T X''$, all the members of $\cS$ are
low$_2$ over $X$.
\end{thm}
\begin{proof}
Whenever an element $A$ of $\J$ is coded into a stage jump
by Lemma~\ref{J:lem:coding}(i), follow this by the step of
Lemma~\ref{J:lem:cjs} for $A$ and its complement with the
enlarged oracle. Every binary partition coded in $\J$ now
has an unbounded homogeneous set in $\cS$. The preceding
proof of Theorem~\ref{J:th:real} also gives $\COH$ in $\cS$.
Given a colouring of pairs, apply $\COH$ to the rows and
restrict to the increasing enumeration of the cohesive set.
The resulting colouring is stable. Its limiting partition
is in $\J$, so an unbounded set homogeneous for the limit
is available in $\cS$. Thin it by successively meeting the
finitely many earlier eventual colours. The required finite
stabilization bounds follow from $\Sigma^0_2$ bounding in
$\cS$. This gives $\RT$.

Conversely, for a sequence of sets colour $a<b$ by comparing
lexicographically the membership vectors of $a,b$ for the
first $a$ sets, putting equality with the increasing colour.
Along a homogeneous set every fixed initial part of these
vectors is eventually monotone and hence stabilizes, being
bounded in a finite order. This yields $\COH$ and thus $\WKL$
in the jump model. The last assertion follows by taking
$D=(X\oplus Y)'$ for $Y\in\cS$.
\end{proof}

\begin{cor}[Conservation with Ramsey's theorem]\label{J:cor:rt}
For each $L$ as in Theorem~\ref{J:th:criterion},
$\WKL+\RT+P_L$ is $\Pi^1_1$-conservative over
$\RCA+\COH+P_L$. This holds also with $\neg\ACA$
added to both theories. In particular
\[
        \WKL+\RT+P_L\vdash\ACA
            \quad\Longleftrightarrow\quad
        \WKL+\exists 0'\vdash\Lists(L).
\]
The corresponding claims hold for $\omega$-model consequence.
\end{cor}
\begin{proof}
In the proof of Theorem~\ref{J:th:transfer} use
Theorem~\ref{J:th:ram} to realize the countermodel in the
case $B=\WKL$. Models satisfying $\ACA$ already satisfy
both combinatorial principles.
\end{proof}

\subsection{The standard-number form}\label{X:standard}
An $\omega$-model of $\RCA$ is identified with a Turing ideal,
a nonempty collection of sets closed under Turing reduction and
finite joins. A Scott set is a Turing ideal satisfying $\WKL$.
Write $O=0'$ and $K=O'$. Say that $L$ is \emph{listed in $\J$}
when a table in $\J$ contains all the cuts of $L$ that belong
to $\J$ as rows.

\begin{prop}[Cut test]\label{R:prop:test}
Let $\J$ be a countable Turing ideal containing $O$, and let
$\mathcal L$ be a countable family of computable orders.
\begin{enumerate}
\item If an $\omega$-model with second-order part $\cS$ fails
$\ACA$ but satisfies $P_L$, then $L$ is not listed in $\Jump(\cS)$.
\item If no member of $\mathcal L$ is listed in $\J$, there is
an $\omega$-model of $\WKL$ omitting $O$ whose second-order
part $\cS$ satisfies $\Jump(\cS)=\J$ and every $P_L$ for
$L\in\mathcal L$. We can also require $\ST$.
If $\J$ is a Scott set, we can require $\RT$.
\item For $L$ of rank at most two, $P_L$ implies $\ACA$ in all
$\omega$-models if and only if all cuts have a single
$O$-computable list.
\end{enumerate}
\end{prop}

\begin{proof}
Use Lemma~\ref{J:lem:necessary} for (i).
For (ii) add $\Q$ to the family, invoking Lemma~\ref{X:diagonal}.
Theorems~\ref{J:th:real} and~\ref{J:th:ram} with $X=\varnothing$
give the model. For (iii) use Corollary~\ref{J:cor:small} and
the individual reductions in Corollary~\ref{J:cor:coh}.
\end{proof}

\paperpartinline[II]{Changing the presentation}
\section{Finite ranks and the first independent families}\label{X:finite}
The test for comprehension separates two effects. At rank two,
one obstruction is the absence of a single program for listing
individually simple cuts. At rank three, a jump model can also
contain some cuts and omit others. We will exploit the second
effect once more when the order is fixed and only a parameter
is allowed to vary.

Let $\omega^*$ be the reverse of $\omega$. Use the convention
that $\alpha\cdot\gamma$ is a sum of copies of $\alpha$ indexed
by $\gamma$. Our two order types are
\[
      T_2=\Z\cdot\omega,\qquad
      T_3=\big(\omega\cdot(\omega+\omega^*)\big)\cdot\omega .
\]
They have ranks two and three respectively. Indeed, quotienting
by finite distance removes one integer coordinate. The quotient
of $T_2$ is $\omega$. That of $T_3$ is
$(\omega+\omega^*)\cdot\omega$, which has rank two because
its finite-distance quotient has type $\omega$. Conversely,
a locally finite class embeds in $\Z$, so each of these
quotient calculations also gives the upper bound.

\begin{thm}[Independence]\label{R:th:ind}
For each $r\in\{2,3\}$ there is a uniformly computable sequence
$(K_i^r)_{i\in\N}$ of presentations of $T_r$ with the following
property. For \emph{each} $B\subseteq\N$ there is a countable
$\omega$-model $\cM$ of $\WKL+\ST$ omitting $0'$ such that
\[
                 \cM\models P_{K_i^r}\quad\Longleftrightarrow\quad i\in B .
\]
For $r=3$ we may require $\RT$ as well. In both cases all
members of the model may be taken low$_2$.
There are computable standard copies of the very same types
for which $P_L$ is equivalent to $\ACA$ over $\RCA$.
\end{thm}

Thus an arbitrary choice of true and false principles, even a
noncomputable one, can be made in a single model. The number
of coordinates is countable. There is no requirement that $B$
itself belong to the model. In particular these principles are
strictly between $\ST$ and $\ACA$ over $\RCA$. For rank three
the same strict comparisons hold over $\WKL+\RT$.

\begin{thm}[Sharpness]\label{R:th:sharp}
For a computable $L$ of rank at most one, every $\omega$-model
of $\RCA+P_L$ satisfies $\ACA$. For rank at most two this
conclusion holds with $\COH$ added. In particular ranks two
and three in Theorem~\ref{R:th:ind} are optimal for the respective
backgrounds.
\end{thm}

We prove stronger simultaneous statements. Let $(W_e)$ be the
usual effective enumeration of c.e.\ subsets of $\N$. An ideal
of the c.e.\ sets contains the empty set, is downward closed
under inclusion among c.e.\ sets, and is closed under finite
unions. It may be the whole collection.

\begin{thm}[Patterns of implications]\label{R:th:patterns}
For each $r=2,3$ there is a computable sequence of presentations
$L^r_e$ of $T_r$ with the following properties. Put $P^r_e=P_{L^r_e}$.
\begin{enumerate}
\item In every $\omega$-model of $\RCA$ failing $\ACA$ the
false principles form an ideal, in the sense that their indices
are exactly $\{e:W_e\in\mathcal I\}$ for some ideal $\mathcal I$.
Every ideal occurs in a model with the additional properties of
Theorem~\ref{R:th:ind} for that rank.
\item In the corresponding $\omega$-models, the direction of implication is
given by inclusion. In detail,
\[
         P^r_e\ \alomega\ P^r_f
          \quad\Longleftrightarrow\quad W_e\subseteq W_f .
\]
The equivalence is valid both over $\RCA$ and over the indicated
stronger background, including $\ST$.
\item Over $\RCA$ itself, the arithmetic assertion $W_e\subseteq W_f$
implies $P^r_e\to P^r_f$. Uniformly for a union index $u(e,f)$,
\[
                 P^r_{u(e,f)}\quad\longleftrightarrow\quad
                               P^r_e\lor P^r_f .
\]
In each rank, every countable partial order embeds into the
implication order modulo provable equivalence over $\RCA$,
and also over the stronger background.
\end{enumerate}
\end{thm}

The condition on the arithmetic assertion in (iii) is intentional.
Truth of a c.e.\ inclusion does not in general give a proof of
that inclusion in a recursively axiomatized theory.
The next two results describe the change in index complexity.

\begin{thm}[The boundary at rank two]\label{R:th:index}
On indices promised to present a computable copy of $T_2$, the
property that $P_L$ implies $\ACA$ in all $\omega$-models of
$\RCA$ is $\Sigma^0_5$-complete. The upper bound is by a
$\Sigma^0_5$ predicate correct on this domain. Every reduction
for the lower bound produces only copies of $T_2$.
\end{thm}

\begin{thm}[Universality at rank three]\label{R:th:univ}
On the promised domain of computable copies of $T_3$, the test
for implication to $\ACA$ in $\omega$-models is
$\Pi^1_1$-complete. The binary implication relation on this
domain is universal for lightface $\Pi^1_1$ quasiorders on
$\N$ under computable reductions. Both assertions hold over
$\RCA$ and over $\WKL+\RT+\ST$, with the same reductions.
\end{thm}

In Section~\ref{R:sec:analytic} we also realize every lightface
analytic class of binary sequences exactly as the truth assignments
to a uniformly computable sequence of principles, subject to one
additional positive principle and failure of $\ACA$. This uses the
same rank-three blocks, with a different rule for selecting them.

\begin{proof}[Proof of Theorem~\ref{R:th:sharp}]
For rank at most one each nontrivial cut has an endpoint, by
finiteness of intervals. The endpoint rows and two trivial rows
are computably listed. For rank two apply
Corollary~\ref{J:cor:coh}. The proof of Theorem~\ref{J:th:ram}
also shows that $\RT$ implies $\COH$.
\end{proof}
\subsection{One construction for the order sums}\label{R:sec:cut}

At rank two use an initial $\omega^*$ and a standard block
$B_*=\omega+\omega^*$. At rank three use no initial summand
and the standard block
$B_*=\omega\cdot(\omega+\omega^*)$.
All their coordinates are explicit. For each rank we will give
a computable family of blocks $B_b$ with a computable label
$\lambda(b)\in\N$. At rank two each block has type
\[
             \omega+\omega^*
               \quad\text{or}\quad \omega+\Z+\omega^* .
\]
At rank three all have the standard type for that rank.

For $W=W_e$ use successive stages $s\in\N$. At each stage
include one standard block followed, in numerical order, by
the blocks $B_b$ with $b\le s$ and $\lambda(b)\in W_{e,s}$.
Prefix the indicated initial summand at rank two. This defines
$L^r_e$. Thus each selected block is used infinitely often.
At rank two the initial reverse segment followed by the first
forward one gives $\Z$, as do the successive joins of a reverse
and a forward part. Each extra middle $\Z$ contributes one more
class. The result is $T_2$. At rank three the result is $T_3$.
Codes specify the stage, the block within it and the local
point. Transfer a computable domain to $\N$ by increasing
enumeration of its numerical codes. Standard blocks guarantee
infinitude independently of the other blocks.

\begin{lem}[Sums]\label{R:lem:sums}
Suppose the block comparisons are provably total linear orders
in $\RCA$. The assertions about inclusions and binary unions in
Theorem~\ref{R:th:patterns}(iii) hold for this construction.
The empty index with a provably empty enumeration gives a
principle equivalent to $\ACA$.
\end{lem}
\begin{proof}
A witnessed inclusion of c.e.\ sets permits an embedding by
matching each successive block with a later identical block in
the other order. Search for the next match. Each particular
witness to enumeration gives arbitrarily late occurrences,
and $\Sigma^0_1$ induction gives finite runs. Match the initial
summands directly. Proposition~\ref{J:th:general} proves the
implication by composition. The same characterization explains
the disjunction in the union formula.

Suppose $P^r_{u(e,f)}$ holds and both other principles fail.
We have $\ISI$, so the failures supply coded well-orders $A_e,A_f$
and limit embeddings into them. For each block of the union
choose the side on which its label has appeared, using the
finite enumeration record for the union. For a standard block
or the initial summand use the first side. Match the block
to an occurrence in that side and use the restriction of its
limit embedding into a fresh copy of the \emph{whole} corresponding
well-order. The sum of these copies in slot order is well-ordered.
In a putative descent the slot indices eventually stabilize,
leaving a descent in one chosen well-order. The blockwise arrays
combine into a limit embedding of the union, a contradiction.
The two converse implications follow from inclusion.

The standard copies have uniformly listed cuts already in
$\RCA+\exists 0'$. For a nonempty upper side take the first
summand it meets. Within a standard block, a descending cut
can only be the cut before the reverse part, with its entire
$\omega$-fibres in rank three. Indeed, a bounded nonempty set
of reverse indices met has a greatest numerical index, and
the first fibre met then supplies a least point. An unbounded
set contains a point in every sufficiently deep tail and hence
the whole reverse part is on the right. The initial reverse
summand at rank two is equally explicit. Apply
Theorem~\ref{J:th:criterion}. Conversely all constructed orders have
a computable descent inside a standard summand, with correctness
provable in $\RCA$. Thus $\ACA$ proves their principles by
\cite[Proposition 3.4]{F}.
\end{proof}

A cut of an $\omega$-sum with nonempty complement is determined
by the first summand met by its complement and the cut there.
Consequently in a Turing ideal containing the block data, a
single table for the sum restricts to tables for all selected
blocks. Conversely uniform tables on the selected blocks give
one on the sum, by adding the earlier blocks on the left.
A stage at which a label is selected suffices to find a copy.
All these operations allow repetitions and unused rows.

\begin{ex}[Two selected labels]
Suppose the first two blocks have labels $0$ and $1$. A stage at
which only $0$ has appeared contains the standard block and the first
block. At every sufficiently late stage after $1$ appears, both are
included in that order. This repetition lets an embedding wait for
a matching occurrence without deciding that an unused label will
never appear.
\end{ex}

\section{Computable blocks controlled by partial decisions}
\label{R:sec:pivot}

The following elementary device will be used twice. It allows
a partial procedure in $O$ to choose sides of a cut in a
computable order. In the case in which it never makes another
decision, two additional lists with explicit parameters will
suffice.

\begin{lem}[Nested intervals]\label{R:lem:piv}
Suppose an $O$-computable procedure issues, at most once for
each block $b$ and point $p$, an instruction $(b,p,\varepsilon)$
with $\varepsilon\in\{0,1\}$. At its stage $s$ it may consult
the ordinary finite histories of the blocks through stage $s-1$.
Assume its stage simulation is given by bounded operations
with oracle queries, as in the two applications below.
There are uniformly computable orders $B_b$ and a sequence
of permanent points in each, called pivots, with the following
properties.
\begin{enumerate}
\item The first permanent pivot exists. A permanent pivot has
a next one exactly when it receives an instruction. In the
infinite case the block has type $\omega+\omega^*$ and its
unique descending cut contains each permanent pivot precisely
when its bit is one.
\item In the finite case the type is $\omega+\Z+\omega^*$.
There is one $O$-computable family of rows, uniform in $b$,
covering the descending cuts of all such blocks. These rows
are total also on the other blocks.
\item Given any total binary function $v(b,p)$ agreeing with
the instructions on permanent pivots of infinite sequences,
one can list all cuts of all blocks uniformly in $O\oplus v$.
The construction is local in $b$ and works equally for a
specified subfamily.
\end{enumerate}
\end{lem}
\begin{proof}
Use a standard increasing enumeration $O_t$ of $O$. At ordinary
stage $t\ge1$ process the blocks $b\le t$. Simulate the procedure
through stage $t$ with oracle $O_t$. Whenever a simulated stage
$s$ queries an ordinary history, use the actual saved history
through $s-1$, unchanged. Thus every such call uses only earlier
ordinary stages. For an instruction use its first issue and
record the oracle questions and answers only through that
issue. A record is refuted when a negative answer becomes
positive. An unrefuted record surviving forever gives a true
instruction, since all its answers agree with $O$ and its
history inputs are fixed. Conversely any true instruction is
seen with a permanently correct record at all sufficiently
late stages, by finiteness of the computation to its first issue.
In the applications an instruction once issued is never withdrawn,
even if the purpose for which it was issued subsequently changes.

\sect{The finite orders}
In each block name points by successive local integers.
Keep a stack of pivots. A new block starts with a single
pivot and the open intervals on its two sides, unbounded at
the outside ends. Each link from a pivot to the next has the
record which caused its creation. At a stage remove the first
refuted link, if any, and the stack above it. Keep the parent
of that link and \emph{all} existing points in the order.
When we speak of a removal it is only from the stack.

Perform the following operation on the current last pivot $p$.
It has two open intervals, one on each side. In each choose
two fresh points with the new closed interval strictly inside
the old one and containing no previous point. This is just
insertion into a gap of a finite order. For definiteness use
the first gap within the indicated interval. Retain the new
open interiors as the two intervals at $p$. If the simulation
has an instruction for $p$, put a new pivot between the new
right endpoints for bit one, between the new left endpoints
for bit zero. Here the right endpoints mean the pair on the
right of $p$, and likewise on the left. The two parts of the
chosen open interval on the two sides of the new pivot become
its own intervals. Append the link with the recorded computation.
If there is no instruction, keep $p$ last.
Every visit adds at least four points. Existing comparisons
are permanent.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.04cm,y=1cm,every node/.style={font=\small}]
\draw[black!60] (0,0)--(10,0);
\draw[black!60] (0,-1.34)--(10,-1.34);
\foreach \x in {1,4,6,9} {
\draw[line width=.6pt] (\x,.10)--(\x,-.10);
\draw[line width=.6pt] (\x,-1.24)--(\x,-1.44);}
\foreach \x in {1.6,3.4,6.6,8.4}
 \draw[accent, line width=1.1pt] (\x,-1.18)--(\x,-1.50);
\draw[accent,line width=1.3pt] (1,0)--(4,0) (6,0)--(9,0);
\draw[accent,line width=1.3pt] (1.6,-1.34)--(3.4,-1.34) (6.6,-1.34)--(8.4,-1.34);
\foreach \y in {0,-1.34} {
\fill (5,\y) circle (.064); \node[above] at (5,\y+.06) {$p$};}
\node[above, text=accent] at (2.5,.1) {left interval};
\node[above, text=accent] at (7.5,.1) {right interval};
\fill[accent] (7.5,-1.34) circle (.072);
\node[below, text=accent] at (7.5,-1.54) {new pivot};
\node[below] at (2.5,-1.54) {retained gap};
\draw[dashed,black!55] (1,-.15)--(1.6,-1.12) (4,-.15)--(3.4,-1.12)
 (6,-.15)--(6.6,-1.12) (9,-.15)--(8.4,-1.12);
\end{tikzpicture}
\caption{One visit with instruction $1$. Both intervals shrink.
The right interval is subdivided at the child. If this link is
cancelled, the inserted points remain, and the next visit to $p$
uses fresh empty gaps.}\label{X:pivot}
\end{figure}

\sect{The true sequence}
A pivot is permanent precisely when all links up to its creation
survive. This is decidable in $O$ on the finite history, as
refutation of any of them is c.e. The permanent pivots form a
chain of successive children. Once a pivot is permanent, each
temporary child is removed at a finite stage. The observations
on instruction records now give the successor assertion in (i).

Suppose the chain is infinite. At a visit to a permanent pivot,
all further visits to that pivot shrink both intervals, and
the eventual permanent child is inside the side chosen by the
true instruction. From the creation of that child onwards
all new points in the block lie inside that chosen interval.
For any old point $x$, take a visit to a permanent pivot
strictly after its insertion. The two new pairs exclude $x$
from both open intervals. Relative to the ultimately chosen
one, $x$ is either below it, with only finitely many predecessors,
or above it, with only finitely many successors. Each permanent
step adds points on both outside sides of the chosen open
interval, so both resulting parts are infinite.
This proves the type and the pivot membership rule.

If $p$ is the last permanent pivot, it is visited infinitely
often. After its creation each side of $p$ has a sequence of
strictly nested pairs of endpoints. Each old point on that side
eventually lies outside the new pair, and all later insertions
on that side lie inside it. Thus each side has type
$\omega+\omega^*$. The whole type is
\[
       (\omega+\omega^*)+1+(\omega+\omega^*)
                    =\omega+\Z+\omega^* .
\]
There are exactly two descending cuts, corresponding to the
two sequences of nested pairs. This description also accounts
for points left behind by repeatedly refuted computations.

\sect{Reading the cuts}
For (ii) use two rows for each possible pivot $p$. If $p$
is not permanent output a default. Otherwise on input $x$ wait
for a visit to $p$ after the creation of $x$, or find a
permanent link out of $p$. The second event can be recognized
by $O$ on the record. One event occurs, so the rows are total.
In the second case they may give defaults. In the first case
test if $x$ is below the newly chosen pair on the specified
side. When $p$ is last permanent these two rows give exactly
the two cuts.

For (iii) add one row. Find, using $O$, a visit to \emph{any}
permanent pivot $p$ after the creation of $x$. Such visits
occur arbitrarily late in both cases. Test if $x$ lies below
the new pair on the side specified by $v(b,p)$. In the
infinite case the eventual interval on that side is nested
inside this one, even if the current record is later refuted.
This is the desired bit. In the finite case this row need
not be correct. Add the nondescending cuts as usual.
\end{proof}

The two intervals at an unresolved pivot serve a specific
purpose. A single unresolved point between a forward and a
reverse part would leave an extra singleton class. Here the
extra class is a copy of $\Z$, so it disappears from the
description of the external type of the whole sum.

\section{Independence at rank two}\label{R:sec:two}

We arrange for each coordinate to have its own oracle for
listing its blocks. Every individual cut will still be computable
in $O$.

\begin{lem}[One block with several labels]\label{X:guard}
For each $b$ let $S_b$ be a nonempty finite set, $d_b$ a
program index and $G_b$ a $\Pi^0_3$ condition, all given
uniformly and effectively. There are uniformly computable
blocks $B_b$ as in Lemma~\ref{R:lem:piv} and sets $U_i$ uniformly
c.e.\ in $O$ with the following properties. Put
$U=\bigoplus_i U_i$ and for a set $F$ let $U_F$ agree with $U$
on columns in $F$ and be zero elsewhere.
\begin{enumerate}
\item $(O\oplus U)'\le_T O'$.
\item With $O\oplus U_i$ one can uniformly list the cuts of
all blocks $b$ with $i\in S_b$, uniformly also in $i$.
\item If $G_b$ holds and
$\Phi_{d_b}^{O\oplus U_{\N\minus S_b}}(b,n,x)$ is total
binary in $(n,x)$, its rows miss a cut of $B_b$.
\item If $G_b$ fails, the permanent chain in $B_b$ is finite.
For any computable subfamily with only finitely many $b$
satisfying $G_b$, the cuts of its blocks can be listed uniformly
in $O$.
\end{enumerate}
The blocks can be taken provably total and linear in $\RCA$.
\end{lem}
\begin{proof}
Write $G_b$ as $\forall n\exists m\,R^O(b,n,m)$ with $R^O$
decidable in $O$. Apply Lemma~\ref{R:lem:piv} with the following
$O$-oracle procedure. At pivot $p$ of block $b$ reserve the
address $\langle b,p\rangle$ in \emph{each} column $i\in S_b$.
On issuing bit one enumerate all those addresses at once. Bit
zero requires no enumeration. A block never queries its own
label columns in the computation to be preserved.

\sect{Requirements}
For each $b,n$ try to secure agreement of a computation
\[
           \Phi_{d_b}^{O\oplus U_{\N\minus S_b}}(b,n,p)
\]
with its final oracle, while assigning the opposite bit to a
permanent pivot $p$ of block $b$. Interpret any nonzero answer
as one. A secured computation restrains its negative queries
on the mutable columns. It never uses the actual contents of
columns in $S_b$. For each $d$ also try to preserve a convergence
of $\Phi_d^{O\oplus U}(d)$ by the same kind of restraint.
Order all requirements by a computable priority of type $\omega$
with finitely many predecessors per requirement, increasing
in $n$ within a block. All start unsatisfied. Releasing a
restraint returns its requirement to the unsatisfied state.
An old bit assignment is never changed.

\sect{Stages}
At stage $s$ visit requirements with priority number at most
$s$ in priority order, using the current finite columns including
any earlier actions of this stage. Satisfied requirements do
nothing. For a jump requirement simulate $s$ steps and secure
any convergence, recording its negative queries.

For a block requirement process only the least currently
unsatisfied row $n$ of that block. Proceed only after seeing
witnesses to $R^O(b,j,m)$ for all $j\le n$, by bounded
search at stage $s$ with bounds increasing to infinity. Read the ordinary stack through
stage $s-1$, if initialized, and find the last permanent pivot
there by checking the finite records in $O$. If it already
has an instruction, wait for the ordinary construction to
display its permanent child. Otherwise call this pivot $p$
and run the displayed computation for $s$ steps with the
current columns. On convergence propose the opposite bit.
If this would enumerate an address restrained by a higher
priority requirement, issue bit zero as a placeholder, keep
the row unsatisfied and impose no restraint. Otherwise issue
the proposed bit. Make its enumeration if necessary, releasing
all lower priority restraints it violates. Secure the
computation for the row and its negative queries. The change
of the columns in $S_b$ cannot affect this computation.

In simulations with a provisional oracle use the longest
prefix passing the record tests and never issue twice
for the same pivot. The stage instructions are bounded finite
operations. Computing ordinary histories through stage $t$
requires only simulations of the procedure through $t$ on the
already stored ordinary histories through $t-1$. In particular,
an inquiry about a pivot never requires the outcome of the
ordinary stage currently being constructed.

\sect{Verification}
By induction on priority each requirement acts only finitely
often, counting placeholder instructions as actions. After
the higher priorities have stopped acting, their restraints
concern finitely many addresses. Each placeholder uses a
different private address. After a successful action the
computation can no longer be injured. If a jump requirement
never has a final secured computation, a true convergence would
be seen at every sufficiently large stage, since its use is
finite. Conversely every permanent secured computation is
correct. The satisfied flags for the jump requirements thus
converge to the jump bits. The flags have an $O$-computable
stage approximation because all ordinary histories are computable.
This proves (i) by taking the limit in $O'$.

For (ii) use $v(b,p)=U_i(\langle b,p\rangle)$ in
Lemma~\ref{R:lem:piv}(iii), since the columns in $S_b$
all give the instructed bit at this address. For (iii) suppose
$G_b$ holds and the displayed program is total binary on $b$.
Each fixed row then passes the finite witness test at all
sufficiently late stages. Every row eventually has a permanently
secured computation. To see this, fix $n$ after the earlier
rows have been secured and higher priority actions have ended.
If row $n$ is unsatisfied, each already instructed permanent
pivot eventually has a permanent child by
Lemma~\ref{R:lem:piv}. At any fixed new pivot awaiting its
instruction the total computation eventually converges with
the correct finite oracle segment. Therefore the requirement
cannot wait forever there. It can use only finitely many
placeholders. This proves the assertion by induction on $n$.
There are infinitely many permanent pivots. On the pivot
where its final computation was secured, each row disagrees
with the unique descending cut. This proves (iii).

For (iv), if the test fails at $n$ then no row $j\ge n$
ever issues an instruction. The smaller rows act finitely
often, giving only a finite permanent chain. Use the rows
of Lemma~\ref{R:lem:piv}(ii) on all blocks. For the finitely
many exceptional blocks with an infinite chain, the one
further descending cut is individually computable in $O$ by
finding a later permanent pivot for each input. A finite list
of such program indices can be included as constants. The
comparisons require only the finite ordinary stage simulations
of Lemma~\ref{R:lem:piv}, with explicit time bounds on all
oracle searches, so the base verifies linearity.
\end{proof}
\begin{cor}[Independent lists]\label{R:lem:indlists}

There are uniformly computable blocks $B_{\langle i,e\rangle}$
as in Lemma~\ref{R:lem:piv}, and sets $U_i$ uniformly c.e.\ in $O$,
such that, writing $U=\bigoplus_i U_i$ and $U_{-i}$ for $U$
with column $i$ set to zero,
\begin{enumerate}
\item $(O\oplus U)'\le_T O'$,
\item all cuts of the blocks labelled $i$ have a uniform list
in $O\oplus U_i$, uniformly in $i$,
\item no table in $O\oplus U_{-i}$ uniformly lists the cuts
of the blocks labelled $i$.
\end{enumerate}
In (iii) a proposed table has arguments $(b,n,x)$ for the
block, the row and the point. Totality on the selected blocks
alone is required.

\end{cor}
\begin{proof}
Set $S_{\langle i,e\rangle}=\{i\}$, $d_{\langle i,e\rangle}=e$,
and use the always true condition in Lemma~\ref{X:guard}.
A proposed uniform list of index $e$ for label $i$ fails on
block $\langle i,e\rangle$.
\end{proof}

\begin{prop}\label{R:prop:patterns2}
Every ideal in Theorem~\ref{R:th:patterns} is realized at rank two
by a model of $\WKL+\ST$ omitting $O$ and consisting of low$_2$ sets.
\end{prop}
\begin{proof}
Use the blocks of Corollary~\ref{R:lem:indlists} in the construction
of Section~\ref{R:sec:cut}. For a c.e.\ set $F$ let $U_F$ be
the join with columns outside $F$ set to zero. For the given
ideal $\mathcal I$ put
\[
       \J=\{D:\exists F\in\mathcal I\
                       D\le_T O\oplus U_F\}.
\]
This is a Turing ideal because finite unions belong to
$\mathcal I$ and each $F$ is decidable in $O$. If $W_e$ belongs
to $\mathcal I$, the order $L^2_e$ is listed in $\J$ by
Corollary~\ref{R:lem:indlists}(ii), including every repetition of a
selected block. Conversely suppose $W_e\notin\mathcal I$
and a proposed list is computable in $O\oplus U_F$.
Choose $i\in W_e\minus F$. All cuts of each selected block
belong to $\J$, since each is individually computable in $O$.
Extending a block cut to the entire sum and restricting the
proposed table back to a computably located occurrence would
give a uniform list of the blocks of label $i$ in
$O\oplus U_{-i}$. This contradicts
Corollary~\ref{R:lem:indlists}(iii).

Apply Proposition~\ref{R:prop:test}(ii) to the orders whose indices
are positive, meaning $W_e\notin\mathcal I$. Its part (i) rules
out all negative principles, since the model omits $O$.
Finally every member $D$ of $\J$ has $D'\le_T O'$ by
Corollary~\ref{R:lem:indlists}(i), so the lower model consists of
low$_2$ sets.
\end{proof}

\subsection{Closed families of assignments at rank two}
A closed set of binary sequences can be described by a collection
of forbidden finite strings. In the next result a string is
forbidden by a $\Sigma^0_5$ predicate on its code. We use the
ordinary, lightface arithmetical hierarchy. For sequences $b,c$
write $b\vee c$ for coordinatewise maximum.

\begin{thm}[Closed families]\label{X:closed}
Let $\mathcal C\subseteq 2^\N$ be closed, contain $0^\infty$
and be closed under binary maxima. Suppose
\[
  \mathcal C=\{b:\text{no prefix of } b
                       \text{ satisfies } W\}
\]
for a $\Sigma^0_5$ predicate $W$. Uniformly from such a predicate
we obtain computable presentations $M_i$ of $T_2$ with the
following properties.
\begin{enumerate}
\item The truth assignments to $(P_{M_i})$ in $\omega$-models
of $\RCA$ failing $\ACA$ are exactly $\mathcal C$.
\item Each is realized in a countable $\omega$-model of
$\WKL+\ST$ omitting $O$ and consisting of low$_2$ sets.
\end{enumerate}
Allowing $\ACA$ adds just the possible assignment $1^\infty$.
\end{thm}

\begin{proof}
Write $W(\tau)$ as $\exists v\,D(\tau,v)$ with $D$ of class
$\Pi^0_4$. For each $s$ consider nonzero strings $p$ of length
$s+1$. Say that $p$ passes at $s$ if
\[
       \forall \tau\preceq_{\rm pref} p\ \forall v\le s\
                                             \neg D(\tau,v).
\]
Here $\preceq_{\rm pref}$ includes equality. This is a
$\Sigma^0_4$ test. Each nonzero initial segment of a member of
$\mathcal C$ passes. Conversely, if a cylinder given by a finite
set of bit conditions is disjoint from $\mathcal C$, no string
of sufficiently large length satisfying these conditions passes.
Indeed cover the cylinder by forbidden prefix cylinders and take
a finite subcover by compactness. The finitely many lengths
and witnesses $v$ give a bound.

\heading{A unique witness}
There is a uniform $\Pi^0_3$ test $G(s,p,w)$ with precisely one
successful $w$ if $p$ passes, and none otherwise. To see this,
write the passing test as $\exists u\,R(s,p,u)$ with $R$ of
class $\Pi^0_3$. Use the least possible $u$. For each $h<u$
write $\neg R(s,p,h)$ as $\exists k\,S(s,p,h,k)$ with $S$ of
class $\Pi^0_2$ and include the least such $k$ in the record.
The record tests are $R$ at $u$, $S$ at each recorded $k$,
and failures of $S$ at smaller values. A finite coded conjunction
of these tests is uniformly $\Pi^0_3$. Use canonical tuple codes.
Uniqueness is needed because finitely many passing strings must
give only finitely many successful blocks.

\heading{The orders}
Use Lemma~\ref{X:guard} on blocks indexed by
$b=(s,p,d,w)$ with $|p|=s+1$, $p$ nonzero and $d\le s$. Use
\[
           S_b=\{i\le s:p(i)=1\},\qquad d_b=d,\qquad
           G_b=G(s,p,w).
\]
Enumerate all such indices, with no test of $G_b$ in the
enumeration. In the padded rank-two sum use the index $b$
itself as label. Let $M_i$ select exactly those $b$ with
$i\in S_b$. For a finite set $F$ let $M_F$ select blocks whose
label sets meet $F$. Thus $P_{M_F}$ is equivalent in every
$\omega$-model to the disjunction of $P_{M_j}$ for $j\in F$
when $F\ne\varnothing$, by Lemma~\ref{R:lem:sums}. For empty
$F$ it is equivalent to $\ACA$.

\heading{No other assignments}
Suppose every member of $\mathcal C$ with bit $i$ equal to one
has some bit in $F$ equal to one. The cylinder specifying the
opposite is disjoint from $\mathcal C$. By the bound above,
the blocks with $i\in S_b$ and $S_b\cap F=\varnothing$ have
only finitely many successes $G_b$. There are finitely many
$s,p,d$ to consider and at most one successful $w$ per triple.
By Lemma~\ref{X:guard}(iv) the corresponding sum has a table in
$O$, so its principle implies $\ACA$ by
Proposition~\ref{R:prop:test}(iii). Split the labels for $i$
according to whether they meet $F$. The sum lemma now gives,
in any $\omega$-model failing $\ACA$,
\[
                 P_{M_i}\ \Longrightarrow\
                                 \bigvee_{j\in F}P_{M_j}.
\]
These implications suffice. If an assignment lies outside
$\mathcal C$, take an initial segment $q$ which no member
extends. It has at least one bit equal to one. Let $F$ consist of its zero
positions. If for every one position $i$ some member had a one
there and zeros on $F$, their finite maximum would extend $q$.
Thus one of the implications just proved is violated.

\heading{Realizing an assignment}
Fix $c\in\mathcal C$ and let $Z=\{i:c(i)=0\}$. Use the ideal
\[
      \J=\{D:\exists F\subseteq Z\text{ finite }\
                                     D\le_T O\oplus U_F\}.
\]
If $i\in Z$ there is a table for $M_i$ by Lemma~\ref{X:guard}(ii).
If $c(i)=1$, suppose a table for $M_i$ is computed in $O\oplus U_F$.
There is one index $d$ which, given a selected $b$, restricts
the proposed table to a computably located occurrence of $B_b$.
Use a program masking every oracle column of $U$ outside the
fixed finite set $F$. Its index is chosen before $b$. For
$s\ge\max(\{i,d\}\cup F)$ take $p=c\res(s+1)$ and its successful
witness $w$. In the block $b=(s,p,d,w)$ the set $S_b$ contains
$i$ and misses $F$. Hence the masked computation from
$O\oplus U_{\N\minus S_b}$ is the same total table on this block.
It misses a cut by Lemma~\ref{X:guard}(iii). This cut is individually
computable in $O$, and extending it by the preceding summands
contradicts the proposed list. The argument includes tables
with extra rows.

Proposition~\ref{R:prop:test} realizes the unlisted orders
simultaneously and rules out the listed ones. The jump bound
in Lemma~\ref{X:guard}(i) gives the low$_2$ conclusion. Every
$M_i$ has a computable descent, which proves the final assertion.
\end{proof}

\begin{cor}[Universality at rank two]\label{X:quasi2}
Put $B_0=\RCA$ and use the parameter sets of Section~\ref{X:parameter} below, where $X\in\cA_{B_0}(L)$ means that $P_L$ entails $\ACA$ in all $\omega$-models of the base containing $X$. For every $\Sigma^0_5$ quasiorder $E$ on $\N$ there are uniformly
computable copies $M_i$ of $T_2$ such that
\[
 iEj\quad\longleftrightarrow\quad
      P_{M_i}\ \alomega\ P_{M_j}
 \quad\longleftrightarrow\quad
      \cA_{B_0}(M_j)\subseteq\cA_{B_0}(M_i).
\]
The middle relation can use any background from $\RCA$ to
$\WKL+\ST$. Every upward closed set for $E$ occurs as the set
of true coordinates in a model as in Theorem~\ref{X:closed}(ii).
Each individual principle can be separated from $\ACA$.
\end{cor}
\begin{proof}
Take the closed class of upward closed sets, forbidding every
finite string with a one at $i$ and a zero at $j$ for some
$iEj$ within its domain. The predicate is $\Sigma^0_5$. All
implications stipulated by $E$ follow, including in models
of $\ACA$. They entail the displayed inclusion. If $iEj$ fails,
use the upward closure of $\{i\}$ in the realization proof.
In its jump ideal $M_j$ has a table while $M_i$ does not.
Taking the oracle $Y=O\oplus U_{\{j\}}$ and any $X$ with
$X'\equiv_T Y$ witnesses failure of inclusion, by the
rank-two cut test of Proposition~\ref{C:prop:low} below. Such an $X$ is obtained by the finite
extension procedure of Lemma~\ref{X:invertparam} below.
The model itself witnesses failure of implication. The full
upward closed set gives the last assertion.
\end{proof}

\begin{ex}[Pairs away from comprehension]
Fix a $\Sigma^0_5$-complete set $A$. Take the diagonal on $\N$
and the pairs $(2n,2n+1)$ for $n\in A$. This is a quasiorder
because the nondiagonal arrows do not compose. The resulting
implication test on the pairs of copies indexed by $(2n,2n+1)$
is $\Sigma^0_5$-complete, although even the consequent can hold
without comprehension. This lower bound does not require the
consequent to be a standard presentation.
\end{ex}

\subsection{The complexity of the boundary}\label{R:sec:index}

\begin{proof}[Proof of Theorem~\ref{R:th:index}]
By Proposition~\ref{R:prop:test}(iii) we test for an
$O$-computable list. Recall that $a\sim b$ is $\Sigma^0_2$.
For $a<b$ the relation
\[
 a\not\sim b\quad\land\quad
      \forall x\in[a,b]\ (a\sim x\ \lor\ x\sim b)
\]
is $\Pi^0_3$ and says that the two classes are consecutive.
For a total binary $O$-table a row describes the corresponding
cut if it is one below $a$, zero above $b$, and on $[a,b]$
is one for $a\sim x$ and zero for $x\sim b$. Failure is
c.e.\ in $O$ by looking for a mismatch. Thus the existence of
a suitable row is $\Sigma^0_3$ on total tables. Taking all
adjacent pairs, requiring totality ($\Pi^0_3$) and existentially
quantifying the table index gives a $\Sigma^0_5$ definition.
The remaining principal and trivial rows can always be adjoined.

For hardness let $A$ be any $\Sigma^0_5$ set of numbers.
For each $z$ take the class consisting of the all-zero
sequence and, just when $z\notin A$, also the sequence with
its only one at position zero. Forbid a one at a positive
position, and forbid a one at position zero if $z\in A$.
Theorem~\ref{X:closed} applies uniformly. Its order at index
zero has principle implying $\ACA$ exactly when $z\in A$.
\end{proof}

\section{Implication between arbitrary rank-two copies}\label{X:compare}
The index test with target $\ACA$ does not itself compare two
arbitrary copies. In particular failure of $P_K$ in a given
model supplies a well-order with a limit embedding of $K$.
It does not supply a list of the cuts of $K$ by the arguments
of Part I. We preserve that well-order directly.

In this section we use $K$ for a target order and write $0''$
for the second jump. Let $\widehat K=1+K+1$ with new endpoints
$\bot,\top$. The same notation applies to any other order.
By monotone we mean nondecreasing.

\begin{defn}[Separating a cut]\label{X:sepdef}
A monotone $h:L\to\widehat K$ separates a cut $I$ of $L$ if
\[
           h(x)<h(y)\quad\text{whenever }x\in I,\ y\notin I.
\]
Let $\mathcal K$ be a nonempty finite family of targets.
Write $\mathsf{Sep}_D(L,\mathcal K)$ if there is a uniformly
$D$-computable sequence $(h_j)$ of monotone maps from $L$ into
orders $\widehat K$, $K\in\mathcal K$, with uniformly given
target indices, such that every cut of $L$ is separated by some
$h_j$. The choice of $j$ for a particular cut need not be
effective.
\end{defn}

\begin{ex}[Two ways of separating cuts]
An embedding separates every cut at once. A table listing all
cuts gives a different witness, using just the two new endpoints
as values. First correct the rows to cuts. On row $j$ map its
members to $\bot$ and its complement to $\top$. In general
a separating map is allowed to be constant on large intervals
on both sides of the cut.
\end{ex}

\begin{thm}[The implication test]\label{X:compareth}
Let $X$ be a real and $L$ an $X$-computable order all of
whose cuts are individually computable in $X'$. Let $\mathcal K$
be a nonempty finite family of $X$-computable orders each having
a descent arithmetical in $X$. The following are equivalent.
\begin{enumerate}
\item Every $\omega$-model of $\RCA$ containing $X$ satisfies
\[
                       P_L\ \longrightarrow\
                                 \bigvee_{K\in\mathcal K}P_K.
\]
\item The same holds for $\omega$-models of $\WKL+\ST$
containing $X$.
\item $\mathsf{Sep}_{X'}(L,\mathcal K)$ holds.
\end{enumerate}
If (iii) fails, a countable countermodel in (ii) can be required
to consist of sets low over $X$, meaning $(Z\oplus X)'\le_T X'$
for every member $Z$.
\end{thm}

For copies of $T_2$ both hypotheses are automatic. The assertion
about cuts is Corollary~\ref{J:cor:coh} and its proof. For the
assertion about descents, choose a point in the first copy of
$\Z$ externally and search for successively smaller points.
More generally every ill-founded $X$-computable order of rank
at most two has a descent arithmetical in $X$. Finite distance
is decidable with $X''$. Along an actual descent the classes
either stabilize or have no lower bound in the locally finite
quotient. In the first case descend inside one class and in
the second search for successively smaller classes.

\subsection{Using a separating family}
\begin{proof}[Proof of (iii)$\Rightarrow$(i)]
Suppose a model with second-order part $\cS$ contains $X$ and
satisfies $P_L$ and none of the $P_K$. It fails $\ACA$, by
the descent hypothesis and \cite[Proposition 3.4]{F}. Fix
$Y\in\cS$ with $Y'\notin\cS$. In $\J=\Jump(\cS)$ each
$K\in\mathcal K$ embeds into an order $A_K$ of $\cS$ having
no descent in $\cS$, by Proposition~\ref{J:th:general}. Extend
these embeddings to the new endpoints. After composition the
maps of (iii) give a sequence in $\J$ of monotone maps
\[
               g_j:L\longrightarrow\widehat A_{K(j)}
\]
still separating all cuts. Finiteness of the target family
allows the embeddings to be joined.

Use the construction of Lemma~\ref{J:lem:necessary} with the
table consisting of all rows
\[
                 \{i:g_j(i)<a\},\qquad a\in\widehat A_{K(j)}.
\]
Use the actual insertion positions of $L$. Enlarge the limiting
data in column $i$ to include $g_j(i)$ for $j\le i$. These are
still one array of limiting data in $\J$. This alteration is
made \emph{before} producing a descent. The proof of the lemma
uses only the correctness of the recorded entries at the true
change stages, so it applies to the enlarged array. Let $(x_n)$
be the resulting descent in the tree order, $p_n=p(x_n)$ its
true projections, and $\ell_n$ its last labels. We recall the
facts used here.
\begin{enumerate}
\item The cut $I$ misses all the rows, since $Y'\notin\cS$.
Each $p_n$ is outside $I$ and $p_n\le_L\ell_n$.
\item The true prefixes eventually include each given numerical
position. For every $i\notin I$, eventually $\ell_n<_L i$.
Indeed the projections eventually fall strictly below $i$.
Once position $i$ is in the true prefix, a last label at
or above $i$ would give projection at least $i$.
\end{enumerate}

Choose $j$ separating $I$, and write $g=g_j$ and $A=A_{K(j)}$.
The set $g[L\minus I]$ has no least value, since otherwise
the row at this value equals $I$. We will approximate the last
labels in $\widehat A$ without using the graph of $g$.

On node $x_n$ process the numerical labels in turn. Use the
recorded approximations to $g(i)$, with the finitely many
true values at $i<j$ hard-coded. Replace invalid guesses by
$\bot$. Clamp each guess to the closed interval permitted by
monotonicity with the earlier assignments, using the new
endpoints for missing bounds. The assigned values are monotone
in the actual order $L$, and all values along the true prefix
are exact by induction. Let $a_n$ be the value assigned to
$\ell_n$. This sequence belongs to $\cS$, since it uses the
nodes, their finite records, the lower orders and finitely many
constants. We have
\[
       a_n\ge g(p_n),\qquad
       \forall i\notin I\ \exists N\ \forall n\ge N\
                                             (a_n\le g(i)).
\]
For a given $n$ choose $i\notin I$ with $g(i)<g(p_n)$.
Some later $a_m$ is strictly smaller than $a_n$. Searching
successively for strict drops gives a descent in $\widehat A$
in $\cS$, impossible since the two new endpoints cannot create
a descent.
\end{proof}

\subsection{Preserving the failure of a target}
We give two lemmas for the contrapositive of (ii)$\Rightarrow$(iii).
The first builds an auxiliary order. The second keeps it free of
computable descents as the oracle grows.

\begin{lem}[An auxiliary order]\label{X:auxorder}
For each $X$-computable $K$ there are an $X$-computable order
$A_K$, an $X'$-computable embedding $K\to A_K$ and an
$X'$-computable monotone map $p_K:A_K\to 1+K$ with genuinely
well-ordered fibres, such that $A_K$ has no $X$-computable
descent.
\end{lem}
\begin{proof}
Use the tree in Lemma~\ref{J:lem:necessary} for $K$ with true
insertion positions, the bit of $X'$ and the table consisting
of the complements of all $X$-c.e.\ sets. At each stage use the actual insertion
positions. Approximate the other entries of column $i$ by
bounded simulations through stage $s$ with oracle $X$, using
only rows through $i$. Thus the entire array is $X$-computable.
Take the tree order as $A_K$. Its true nodes give the embedding and its projection
is $p_K$. Each point in a fibre has only finitely many smaller
points in that fibre by the first-error bound in the proof
of that lemma. This also applies to the bottom fibre.
An $X$-computable descent with last labels $\ell_n$ would yield
the cut
\[
                  K\minus\{i:\exists n\ \ell_n<_K i\}.
\]
It occurs in the table by its displayed definition. The last
search of Lemma~\ref{J:lem:necessary}, with a row index and
a tail bound as constants, would compute $X'$ in $X$. In this
application the descent is hypothetical, so no descent
principle is used to obtain it.
\end{proof}

\begin{lem}[One extension preserving all targets]\label{X:preservetarget}
Assume that $\mathsf{Sep}_{X'}(L,\mathcal K)$ fails and that
the cuts of $L$ are individually $X'$-computable. Use the
auxiliary orders of Lemma~\ref{X:auxorder}. Suppose
$X\le_T Z$, $Z'\le_T X'$, and no $A_K$ has a $Z$-computable
descent. If $B$ is a $Z$-computable order and $e:L\to B$ an
$X'$-computable embedding, there is a descent $G$ in $B$ with
$(Z\oplus G)'\le_T X'$ such that no $A_K$ has a
$(Z\oplus G)$-computable descent.
\end{lem}
\begin{proof}
Prepare one $X'$-computable sequence of maps for
Definition~\ref{X:sepdef}. First include the two-valued maps
for the endpoint rows $B_d$ of Lemma~\ref{J:lem:solve} for
$B,e,Z$, and for every principal and trivial cut. Correct
the rows if necessary. Use any one target for these maps.

For each $K\in\mathcal K$, finite nonempty descending stem
$\sigma$ in $B$ and program $d$, form a further map. For each
$i\in L$ let $V_i$ be the set of all $a\in A_K$ for which
there are a finite descending extension $\tau$ of $\sigma$
and a number $r$ with
\[
       \operatorname{last}(\tau)\ge_B e(i),
       \qquad \Phi_d^{Z\oplus\tau}(r)\downarrow=a.
\]
As usual the use must be settled on the stem. Let $b_i$ be
the least member of $V_i$ in $A_K$, using a new top for the
empty set. To see that this is legitimate, first evaluate
$e(i)$ with $X'$ and then hold the answer fixed as a number.
Now $V_i$ is c.e.\ in $Z$. If nonempty it has a least element,
since otherwise successive searches through its enumeration
give a $Z$-computable descent in $A_K$. Emptiness and whether
a smaller element than a given candidate occurs are decidable
by $Z'$. Thus $i\mapsto b_i$ is uniformly computable in $X'$.
It is nondecreasing since $V_i$ shrinks as $i$ increases.
Add the map
\[
            h_{K,\sigma,d}(i)=p_K(b_i),
            \qquad p_K(\top)=\top
\]
to the sequence.

Choose a cut $I$ not separated by any of the maps. It is
descending, belongs to the lower cone of $X'$, and misses the
endpoint rows. Put $J=L\minus I$. Use the legal stems of
Lemma~\ref{J:lem:solve}, those ending at or above $e(j)$ for
some $j\in J$. They are extendible by arbitrarily many terms.
To start, take the one-term stem $e(j)$ for any $j\in J$.
For the current legal stem and a fixed $K,d$ the set of possible
outputs in $A_K$ from legal extensions on any argument is exactly
\[
                         V=\bigcup_{j\in J}V_j .
\]
We claim that $V$ is empty or has a least member. Otherwise
each $b_i$ with $i\in I$ is a lower bound of $V$, since
$V\subseteq V_i$. For $j\in J$ with $V_j\ne\varnothing$ we
have $b_j\in V$. Hence $p_K(b_i)<p_K(b_j)$. Indeed equality
would put every member of $V$ at or below $b_j$ in one fibre,
a nonempty set with a least element, which would be least
in $V$. If $V_j$ is empty the strict inequality follows from
the top convention. This separates $I$, contrary to its choice.

\heading{Finding a finite decision}
We do not decide whether the union $V$ is empty with $X'$.
If it is empty, the first value of the proposed descent either
diverges or is invalid. If it has a least member $a$, take a
legal extension yielding $a$ on some argument $r$. No legal
continuation can give a valid value strictly below $a$ at
$r+1$. In either case there is a legal finite extension forcing
failure by an invalid value, two values violating descent, or
a divergence certificate. For the divergence alternative use
exactly the two-certificate argument of Lemma~\ref{J:lem:solve}
from the extended stem. The rows prepared for it involved
\emph{all} c.e.\ endpoint sets, with all stems as finite
parameters. All these witnesses can be searched for in
$Z'\oplus I\oplus e\le_T X'$. Thus a finite decision is found
without a jump of this join.

Interleave these searches for every $K,d$ with jump decisions
as in Lemma~\ref{J:lem:solve} and with strict length increases.
All later stems preserve the failures. The record is computable
in $X'$ and gives the asserted jump bound and the preservation
of every auxiliary order.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{X:compareth}, conclusion]
Assume that (iii) fails. Start with $Z=X$. Iterate
Lemma~\ref{X:preservetarget}, scheduling all earlier computable
orders with all $X'$-computable embeddings of $L$. This scheduling
is external. We explain why paths through infinite binary trees
can also be added, preserving the same requirements.

At a stage with top $Z$ take a nonempty effectively closed class
in Cantor space relative to $Z$. Use nested nonempty such
subclasses and increasing prefixes. Jump questions can be
settled in $Z'$ by testing nonemptiness of the subclass of
divergence. For a proposed descent in $A_K$ seek a nonempty
subclass forcing divergence at one argument or a nonempty
intersection with a cylinder forcing an invalid output or a
violated comparison. The search uses $Z'$. If it failed,
every path in the current class would give a descent by the
same program. By compactness, for each $r$ one can find a
finite level of its defining tree where every surviving string
certifies the first $r+1$ values of a descent. Use increasing
levels with increasing time bounds. The greatest value at
$r$ over that finite level is computable in $Z$. These maxima
decrease strictly, since each string at the next level extends
one at the preceding level. This contradicts the assumption
on $Z$. Thus the search succeeds. The resulting path $P$
has $(Z\oplus P)'\le_T X'$ and preserves the auxiliary orders.

Take the union of the lower cones of the successive oracles.
This is an $\omega$-model of $\WKL$ with jump ideal precisely
the lower cone of $X'$. Every embedding in that ideal with
target in the lower model has been handled for $L$.
Proposition~\ref{J:th:general} yields $P_L$, hence $\ST$.
For each target $K$, the embedding of Lemma~\ref{X:auxorder}
belongs to the jump ideal and $A_K$ has no descent in the
lower model. Thus $P_K$ fails there. This refutes (ii).
The implication (i)$\Rightarrow$(ii) is immediate.
\end{proof}

\begin{cor}[Finite propositional tests]\label{X:finiteclause}
Let $\mathcal L$ be a nonempty finite or countable family
of sources as in Theorem~\ref{X:compareth}. In the same
$\omega$-model semantics the collection $\{P_L:L\in\mathcal L\}$
entails $\bigvee_{K\in\mathcal K}P_K$ if and only if one
$L\in\mathcal L$ satisfies $\mathsf{Sep}_{X'}(L,\mathcal K)$.
\end{cor}
\begin{proof}
If none satisfies the test, keep the same finite family of
auxiliary orders and schedule the descent requirements for
every source in the preceding construction. The choice of
the missed cut is local to the source used at a given step.
The other implication follows by Theorem~\ref{X:compareth}.
\end{proof}

\begin{cor}[Index complexity for arbitrary pairs]\label{X:binary}
On indices promised to present computable copies of $T_2$,
implication in all $\omega$-models is $\Sigma^0_5$-complete.
The same is true of validity of finite propositional formulas
in such principles, for every background between $\RCA$ and
$\WKL+\ST$. The binary relation is universal for $\Sigma^0_5$
quasiorders under computable reductions.
\end{cor}
\begin{proof}
A proposed index for a sequence in Definition~\ref{X:sepdef}
has totality and monotonicity tests of complexity at most
$\Pi^0_2(O)$. Principal and trivial cuts can be handled by
an additional uniform sequence of two-valued maps. The other
cuts are represented by adjacent classes, as in the proof of
Theorem~\ref{R:th:index}. For a given adjacent pair the cut
is computable in $O$ uniformly on the promise. A violation of
separation by a specified map is witnessed by two points on
opposite sides with equal images. Thus existence of a
separating map in the sequence has a $\Sigma^0_2(O)$ test
on the promise. Express the inner test by absence of a witnessed violation,
with the $\Pi^0_3$ adjacency assertion as antecedent. Universally quantify over the pairs
and existentially quantify the program index. This gives
$\Sigma^0_5$. The argument allows a finite list of targets.

Put a finite formula in conjunctive normal form. Each clause
with both signs is covered by Corollary~\ref{X:finiteclause},
with a finite disjunction of the index tests. In fact no
nonempty all-positive clause is valid even with $\WKL+\ST$:
take a countable Scott set containing $0''$ and apply rational
realization as in Proposition~\ref{R:prop:test}. Every rank-two
copy has a $0''$-computable list by the finite-distance
description, using the endpoint rows and a totalization of
the partial $O$ computations for pairs. Thus all the proposed
principles fail in the same model. An all-negative clause
fails in the full model. The empty clause is false. These
operations are uniform finite Boolean conversions, followed
by finite conjunctions and disjunctions of $\Sigma^0_5$ tests.

Theorem~\ref{R:th:index} gives hardness with a fixed standard
target. Corollary~\ref{X:quasi2} gives universality as well as
hardness on examples separated individually from comprehension.
\end{proof}

\subsection{Countably many requirements and the converse for closed families}

\begin{thm}[Compactness for truth assignments]\label{X:compact}
Fix a sequence of computable copies of $T_2$. Any prescription
of truth and falsity for their principles which is finitely
realizable in $\omega$-models of $\RCA$ is realized in a
countable $\omega$-model of $\WKL+\ST$. The same statement
holds with failure of $\ACA$ required on both sides.
If at least one positive and one negative requirement are
imposed, the realizing model can consist entirely of low sets.
\end{thm}
\begin{proof}
A standard copy with principle equivalent to $\ACA$ may be
added to the negative requirements to impose failure of
comprehension. With no negative requirements use the
arithmetical sets. With no positive requirements use the
simultaneous failure model in the proof of
Corollary~\ref{X:binary}.

Otherwise start at the computable degree. Introduce the
negative targets one at a time, beginning with one of them
before the first extension. When introducing $K$, let $Z$ be
the current oracle. Use Lemma~\ref{X:auxorder} with $Z$ in
place of $X$. This gives an order computable at the current
stage with no descent computable there. Its embedding and
projection are computable in $Z'\equiv_T O$. Keep this
particular order on the list of orders to be preserved from
now on.

At every finite stage the protected family is finite.
For each positive source $L$, finite realizability rules
out separation of all its cuts by maps to this family of
targets, by Theorem~\ref{X:compareth}. Therefore the next
descent task can be performed by
Lemma~\ref{X:preservetarget}. That proof uses only that the
auxiliary orders are computable in the current oracle, the
projections are computable in its jump and have well-ordered
fibres, and there is no descent computable at the current
stage. It does not require the auxiliary orders to have been
constructed at stage zero. The same applies to the path
steps. Maintain lowness and schedule all tasks for all
positive sources, including orders appearing before a given
source is first scheduled. In the union every negative target
has its own preserved counterexample. Every positive source
satisfies its descent principle. This also supplies $\ST$.
\end{proof}

\begin{cor}[Exact spectra at rank two]\label{X:exact}
For a uniformly computable sequence of copies of $T_2$, its
truth assignments in $\omega$-models failing $\ACA$ form a
closed family containing $0^\infty$, closed under binary maxima,
and described by a $\Sigma^0_5$ set of forbidden finite strings.
Conversely all such families occur. If comprehension is allowed
the exact same description holds with the additional requirement
that the family contain $1^\infty$. These descriptions are
unchanged for any background between $\RCA$ and $\WKL+\ST$.
\end{cor}
\begin{proof}
Use a negative standard copy in the first version. By
Theorem~\ref{X:compact} the forbidden strings are precisely
the finite assignments with no model, and excluding their
cylinders recovers the family. For a finite prescription with
positive and negative requirements, failure is equivalent to
one positive principle entailing the disjunction of the
negative targets by Corollary~\ref{X:finiteclause}. This has
the uniform $\Sigma^0_5$ test of Corollary~\ref{X:binary}.
The cases with only one sign were handled there as well.
Such a finite obstruction to the maximum of two assignments
would already obstruct one of them, namely one making that
positive principle true. All zeros are possible, and with
comprehension allowed so are all ones. The converse in both
versions is Theorem~\ref{X:closed}.
\end{proof}

Thus if countably many sources force a countable disjunction
of targets, one source already forces a finite subdisjunction.

\paperpartinline[III]{Branches, parameters and truth assignments}
\section{A common construction at rank three}\label{R:sec:tree}

A binary totalization in the jump model defeats the rank-two
construction. We now arrange for a distinguished cut in each
block, with degree determined by a node of a tree. The same
blocks will be used to vary the order and to vary the parameter.
The extra requirement of low$_2$ solutions will use a different
choice of node degrees in Appendix~\ref{X:applow}.

For each nonempty finite string $\sigma$ we shall use a set
$A_\sigma$ uniformly computable in $K=0''$ and computing $O=0'$.
Set $A_{\varnothing}=O$. A prefix computes no more than its
extension, and two incompatible nodes together compute $K$.
We first describe the choice that also allows us to exclude nodes
by varying the parameter of a model.

For a set $D$ let $\rho(D)$ be the real in $(0,1)$ whose binary
expansion is the concatenation of the triples $01D(n)$.
It is never dyadic and is computably equivalent to $D$ as a
real. Say that a real is left-c.e.\ in $O$ if its strict lower
rational cut is c.e.\ in $O$, and use the dual convention on
the right.

Continue to write $O=0'$ and put $K=O'$. We need pairs of
columns with two properties. Both columns together compute
$K$ over $O$. Finitely many choices of one column per pair
are jointly random over $O$. The second property will let us
take paths through binary trees without making all subsequent
cuts available at once.

We use fair coin measure $\mu$ and Martin-L\"of randomness,
always relative to the indicated oracle. Write $U_j^B$ for
a universal test, uniform in $B$. These are uniformly
effectively open sets of measure at most $2^{-j}$, and a
real is random over $B$ if it misses some $U_j^B$. Such a
test is obtained by trimming each candidate component to
its measure budget as cylinders are enumerated, then using
components $j+e+1$ for candidate $e$ and taking their union.
An effectively open sequence of finite sum of measures
contains a random real only finitely often. Indeed the set
of points in at least $2^m$ members is effectively open and
has measure at most $2^{-m}$ times that sum. A fixed integer
shift supplies a test. No effective tail estimate is needed.

We use van Lambalgen's theorem in its relativized form.
A finite tuple, interleaved as one real, is random over $B$
if and only if each successive entry is random over $B$
joined with all earlier entries. This holds in any fixed
permutation. We also use a real $H=\Omega^O$ random over
$O$ with $O\oplus H\equiv_T K$. See \cite{DH} for these
facts and \cite[Theorem 3.8 and Lemma 3.12]{BKLS} for
the halting probability and the product argument.

\begin{lem}[Complementary columns]\label{C:lem:columns}
There are sets $A_\sigma$ for all finite strings of natural
numbers, and sets $S_\sigma$ for the nonempty strings, uniformly
computable in $K$, with the following properties.
\begin{enumerate}
\item $A_{\varnothing}=O$. A prefix gives a Turing reduction
to the set at any extension. Two incompatible nodes have sets
jointly computing $K$.
\item $A_\sigma\oplus S_\sigma\ge_T K$ for nonempty $\sigma$.
\item $A_\tau=O\oplus R_\tau$ at nonempty nodes, where
$R_\tau$ is a finite tuple of columns. A proper extension
retains these columns and adds at least one. If $F$ is a
finite family of nonempty nodes, none a prefix of $\tau$,
the columns of $R_\tau$ and the $S_\sigma$ for $\sigma\in F$
are jointly random over $O$. Use the empty tuple at the root.
\item For nonempty $\sigma$ the real $\rho(A_\sigma)$ with
binary digits $01A_\sigma(0)\,01A_\sigma(1)\cdots$ has
neither its strict lower nor its strict upper rational cut
c.e.\ in $O$.
\end{enumerate}
\end{lem}
\begin{proof}
Choose computable maps $f_i(n)=2^i(2n+1)$ for $i,n\ge0$.
They have pairwise disjoint ranges and $f_i(n)>n$. Put
\[
 D_{i,0}(n)=H(f_i(n)),\qquad
 D_{i,1}(n)=H(f_i(n))+H(n)\pmod 2 .
\]
Any finite selection using at most one side of each pair
is jointly random over $O$. Indeed any finite set of distinct
output bits consists of independent linear forms on the input
bits over the two-element field. The greatest leading index
$f_i(n)$ occurs only once and cannot cancel. The map thus
takes fair coin measure to product fair coin measure. Pulling
back a test proves the assertion. No such finite selection
together with $O$ can compute $K$, since an unused column is
computable in $K$ and random relative to this join.

Use one pair for each binary split in the full binary tree
and a separate pair for each nonempty string of natural
numbers. Encode a string by concatenating the binary words
$1^m0$ for its successive entries $m$. Let $R_\tau$ consist
of the columns chosen by the consecutive binary directions
at the corresponding splits, and the zero columns of the
separate pairs at all nonempty prefixes of $\tau$. The one
column of the separate pair at $\sigma$ is $S_\sigma$.
The equation for the two columns at one pair and the
finite selection property give (i)--(iii).

For (iv), suppose either rational cut were c.e.\ in $O$.
Then there would be a monotone $O$-computable rational
approximation to $\rho(A_\sigma)$ from the corresponding
side. Pick a column $D$ of $R_\sigma$. The first $e$ bits
of $D$ can be read from a known finite prefix of this
nondyadic real. With $A_\sigma$ one can find a stage $s_e$
after which this prefix is correct in the approximation,
by waiting for entry into its open dyadic interval.
When $e$ enters $K$ in the usual $O$-enumeration, enumerate
the cylinder given by the current guess for the first $e$
bits of $D$, using defaults if necessary. These cylinders
are uniformly c.e.\ in $O$ with sum of measures at most two.
Since $D$ is random over $O$, only finitely many $e$ can
enter after $s_e$. With these finitely many exceptions as
constants we get $K\le_T A_\sigma$, a contradiction.
\end{proof}

\begin{ex}[A split in the tree]
The strings $\langle0\rangle$ and $\langle1\rangle$ begin with
binary directions $0$ and $1$, respectively, under the displayed
coding. From the two columns at this first split one reads $H(n)$
by addition modulo two, and with $O$ one obtains $K$. Two nodes
on a single branch never demand both sides of any pair. This
distinction is used again when whole columns are fixed by a
parameter.
\end{ex}

\begin{lem}[Uniform jump bound]\label{C:lem:low}
Let $E_d$ be the tuple from a finite selection of at most
one side of each pair in Lemma~\ref{C:lem:columns}, with $d$
a code for the selection. Then $(O\oplus E_d)'\le_T K$
uniformly in $d$.
\end{lem}
\begin{proof}
Choose an unused zero column $D$ effectively from $d$. It
has an $O$-computable approximation $D_s$ uniform in $d$
with a stabilization bound for each prefix computable in
$K$. For example, simulate the fixed reduction of $H$ to
$K$ for $s$ steps with the stage $s$ oracle. A bound follows
by waiting for the finite true uses and running times, and
for the positive oracle answers in these uses to appear.

For each $(d,e)$ set $\ell=d+e+1$. Vary the input real in
place of $H$ in the column formulas, keeping the approximation
$D_s$ to the actual column fixed. Consider the event that
the $e$-th jump computation with $O\oplus E_d$ first halts
at a stage $s$ and the unused column agrees with $D_s$ on
its first $\ell$ bits. This is uniformly effectively open
over $O$. Its measure is at most $2^{-\ell}$ since the
halting stage depends only on the selected columns and
the unused column is independent of them under the product
distribution just proved. The sum over $d,e$ is finite.
Hence the actual $H$ is in only finitely many of the events.

Outside that finite set, any convergence must precede the
computed stabilization bound, since later convergence would
put $H$ in the event. The finitely many exceptions may be
recorded in a single program. Simulating to the bound with
$K$ gives the asserted uniform reduction.
\end{proof}

\subsection{From node degrees to computable blocks}
The next three results use only the uniform $K$ bound,
$O\le_T A_\sigma$, and the two nonenumerability properties of
$\rho(A_\sigma)$. They therefore apply also to the family in
Appendix~\ref{X:applow}.

\begin{lem}\label{R:lem:rational}
For every nonempty $\sigma$ there is, uniformly, an
$O$-computable order $D_\sigma$ of type $\omega+\omega^*$
whose unique descending cut $C_\sigma$ satisfies
$C_\sigma\oplus O\equiv_T A_\sigma$.
\end{lem}
\begin{proof}
Take an $O$-computable sequence of rationals $q_s$ converging
to $\rho(A_\sigma)$ by the uniform $O'$ computation and the
limit lemma. Explicitly, approximate the first $s$ bits of
$A_\sigma$ with simulations bounded by $s$ using the current
$O$-enumeration of $O'$, fill missing bits with zeros, and
use the indicated finite binary expansion. Each fixed prefix
eventually agrees. Order the stages by $q_s$, breaking ties
by stage. All the rationals are dyadic and differ from the
limit. There are infinitely many on each side. Otherwise a
tail from one side would enumerate the corresponding strict
rational cut, contrary to Lemma~\ref{C:lem:columns}(iv) or Lemma~\ref{R:lem:ptree}(iv).

Each term below the limit has finitely many predecessors,
and each above has finitely many successors. Hence the
indicated cut has the required order type and is computable
in $A_\sigma$. With the cut and $O$ one can bracket the limit
by pairs of sequence terms at arbitrarily small distance.
This recovers the digits, proving the reverse reduction.
\end{proof}

We give the precise form of order jump inversion used to
pass to computable presentations. Keeping both a projection
and a section lets us identify the degree of the new cut.

\begin{lem}[Tracking the blocks]\label{R:lem:invert}
Given a $Z'$-computable order $D$ on $\N$, uniformly construct a
$Z$-computable order $C$ of type $\omega\cdot(1+D)$ and a monotone
surjection $\pi:C\to 1+D$ with fibers of type $\omega$. The map
$\pi$ and a section taking each point to the first element in its
fiber are computable in $Z'$.
\end{lem}
\begin{proof}
This is a simple form of jump inversion for orders. Compare
Watnick's stronger presentation bound as stated in
\cite[Proposition 3.3]{KM}. We give the construction to track
the distinguished cut through the copies.

Take a $Z$-computable approximation at stage $s$ to the order on
the first $s$ labels, converging on each fixed initial segment.
To ensure a linear order at each stage, use the longest initial
segment on which the stage computations have converged and give
an order, then append the remaining labels in numerical order.
Start with a permanent least point. At each stage maintain one
active point for each current label. Retain the longest initial
segment of labels on which the old and new orders agree. Deactivate
all other old labels, keeping their points in the order forever.
Insert fresh active points for the missing labels one by one in
numerical order. In the gap between the required active neighbours
place each new point at the very right of the gap, immediately
before its active upper neighbour, or at the end if there is none.
Finally add one inactive point at the very right of each gap after
an active point, including the permanent least point among the
active points. Name new points in order of creation.

Every label has an eventual permanent representative, determined
by stabilization of its finite initial segment. The permanent
representatives are ordered as $1+D$. Once a point $x$ is inactive,
no new permanent representative can be inserted below $x$ and
above every permanent representative currently below $x$. To see this,
among the active points below $x$ consider those that will
remain active forever, including the least point. All other
currently active points below $x$ will be deactivated at finite
stages. A new point inserted strictly below $x$ must have an active
upper neighbour below $x$. If this neighbour is temporary, the
new point has a larger numerical label and is deactivated no later
than that neighbour. Thus any new permanent point below $x$ lies
below a permanent point already present at its insertion. Induction
on the successive insertions gives the asserted bound by the
permanent points present when $x$ became inactive. Hence there
is a greatest permanent point below $x$.

Map $x$ to the label of that point, and each permanent point to
its own label. For a permanent point $a$ and an inactive $x$ mapped
to its label, there are only finitely many points in $[a,x]$.
Indeed, once the finitely many transient active points between them
at the time $x$ became inactive have disappeared, all their
subsequently inserted dependents have disappeared from the active
list too. No further point can then be inserted between $a$ and $x$.
Conversely each stage after $a$ becomes permanent adds an inactive
point in the gap directly following $a$ which will be mapped to its
label. This proves the fiber assertion. Permanence of a point from
the time of its creation is a $\Pi^0_1(Z)$ test. Using $Z'$ find
the eventual representative of any label by search. For a temporary
point, wait for deactivation and use the same test on the finite
active list at that time to compute its projection.
\end{proof}

\begin{cor}\label{R:cor:labels}
For every nonempty $\sigma$ one can construct uniformly a
computable block $B_\sigma$ of type
$\omega\cdot(\omega+\omega^*)$ with exactly one descending
cut $I_\sigma$, satisfying
\[
                          I_\sigma\oplus O\equiv_T A_\sigma .
\]
\end{cor}
\begin{proof}
Apply Lemma~\ref{R:lem:invert} with $Z=\varnothing$ to
$D_\sigma$. The extra initial label is absorbed by the initial
$\omega$. Take the inverse image of the old left side together
with this new label. The projection gives one reduction and
the section the other, both with $O$ available. To see uniqueness,
a nonempty upper side meeting the initial ordinal summand has a
least point. In the reverse sequence of $\omega$-fibres, bounded
reverse indices give a first fibre met and hence a least point.
Unbounded reverse indices give the entire reverse sequence of
fibres.
\end{proof}

All the computable block presentations used in the paper have
total comparisons provably defining linear orders in $\RCA$.
For Lemma~\ref{R:lem:invert}, bounded simulation at stage $s$
followed by appending any remaining labels numerically always
gives a linear order on the specified finite set. Every stage
adds fresh points irrespective of the success of the simulations.
In Lemma~\ref{R:lem:piv}, order is defined by finitely many
insertions per stage, at least four per visit, independently
of any eventual convergence. The records can be kept by
primitive recursion, with stage-bounded machine simulations.
These facts suffice for the formal implications in
Lemma~\ref{R:lem:sums}. No claim that the base theory verifies
the full external classification of the blocks is needed.

\section{Scott sets along branches}\label{X:scotts}
A branch gives an increasing sequence of degrees. For the random
columns, the ideal they generate need not come equipped with paths
through its binary trees. We add paths while keeping a future
column out of reach at every stage.

We use the following form of the basis argument for randomness \cite[Theorem 8.7.2]{DH}.
The assumption on all finite initial tuples is essential to
the argument, since the closed class at each step may depend
on the preceding entries.

\begin{lem}[Preserving a sequence of random reals]\label{C:lem:rand}
Suppose every finite initial tuple of $D_0,D_1,\ldots$ is
jointly random over $Z$. Given a nonempty effectively closed
class $\mathcal P$ relative to $Z$ in Cantor space, there is
$P\in\mathcal P$ such that every finite initial tuple remains
jointly random over $Z\oplus P$.
\end{lem}
\begin{proof}
For a single $D$ random over $B$ and a nonempty
$\Pi^0_1(B)$ class $\mathcal Q$, consider
\[
           V_k=\{R:\forall P\in\mathcal Q\
                                       R\in U_k^{B\oplus P}\}.
\]
This is effectively open in $B$ uniformly in $k$. A finite
cover of the $P$ space by cylinders outside $\mathcal Q$
and rectangles of the open test certifies membership on a
neighborhood of $R$. Such certificates exist by compactness.
Its measure is at most $2^{-k}$ by fixing one $P\in\mathcal Q$.
Hence for some $k$ the class
$\mathcal Q\cap\{P:D\notin U_k^{B\oplus P}\}$
is nonempty and effectively closed relative to $B\oplus D$.

Starting from $\mathcal P$, apply this step at $i$ with
$B=Z\oplus\bigoplus_{j<i}D_j$ and $D=D_i$. The hypothesis
and van Lambalgen's theorem allow each application. Any
member of the intersection of the nested nonempty compact
classes works, by the other direction of the same theorem.
\end{proof}

\begin{cor}\label{C:cor:scott}
In the setting of Lemma~\ref{C:lem:rand} there is an increasing
sequence of degrees with representatives $Z_n$, $Z_0=Z$,
whose union of lower cones is a countable Scott set. It
contains all $D_i$, and $D_n\not\le_T Z_n$ for every $n$.
\end{cor}
\begin{proof}
Inductively all finite initial tuples of the remaining tail
from $D_n$ are random over $Z_n$. Take $P_n$ as in
Lemma~\ref{C:lem:rand} for this tail and the class of total
binary extensions of the universal partial binary function
relative to $Z_n$. This class is nonempty and effectively
closed in $Z_n$. Put $Z_{n+1}=Z_n\oplus P_n\oplus D_n$.
The tail invariant follows by van Lambalgen's theorem.
A real random over $Z_n$ cannot be computable in it. The
extension $P_n$ computes with $Z_n$ a path in any infinite
$Z_n$-computable binary tree. At each node use the partial
procedure that waits for one child subtree to be finite and
outputs the opposite direction. At an extendible node every
totalized answer is safe. This proves the Scott set assertion.
\end{proof}

\begin{prop}[The branch test]\label{X:branchtest}
Let $p\in\N^\N$ and let $Z\ge_T O$ be such that
$R_{p\res m}$ is jointly random over $Z$ for every $m>0$.
There is a countable Scott set $\J_p$ containing $Z$, with
$K\notin\J_p$, such that
\begin{equation}\label{R:eq:branch}
 A_\sigma\in\J_p\quad\longleftrightarrow\quad
                      \sigma\text{ is a prefix of }p .
\end{equation}
For each $B\in\J_p$ there is an $n$ such that
$A_{p\res m}\not\le_T B$ for all $m>n$.
\end{prop}
\begin{proof}
Let $D_n$ be the nonempty tuple of columns first added between
$p\res n$ and $p\res(n+1)$. Every finite initial sequence of
the $D_n$ is jointly random over $Z$, since up to computable
permutation it is a tuple in the hypothesis. Apply
Corollary~\ref{C:cor:scott}. Its Scott set contains all prefix
sets. If it contained $K$, some $Z_n$ would compute $K$ and
therefore $D_n$, a contradiction. An incompatible node would
give $K$ together with a sufficiently long prefix. Finally, if
$B\le_T Z_n$, then no $A_{p\res m}$ for $m>n$ is computable
in $B$, since each computes $D_n$.
\end{proof}

We will use two instances of this test. For $Z=O$ the hypothesis
holds on every branch. A second family satisfying the conclusions
at $Z=O$ has $B'\le_T K$ for every $B\in\J_p$
(Appendix~\ref{X:applow}). In that instance we use the blocks
of Corollary~\ref{R:cor:labels} for the second family throughout.
The following arguments apply to either family, with the low$_2$
conclusion obtained by choosing the second.

\begin{lem}[Which sums have lists?]\label{X:sumtest}
Form a sum as in Section~\ref{R:sec:cut} at rank three.
Let $V$ be the set of selected nonempty nodes, allowing repetitions
of the corresponding blocks in the sum. Call a node \emph{accessible}
in $\J$ if $A_\sigma\in\J$. For a Turing ideal $\J$ containing $O$,
the following hold.
\begin{enumerate}
\item If the sum is unlisted in $\J$, then $K\notin\J$ and the
accessible nodes in $V$ form an infinite chain.
\item In $\J_p$ the sum is unlisted exactly when $V$ contains
infinitely many distinct prefixes of $p$.
\end{enumerate}
\end{lem}
\begin{proof}
The distinguished cut of a block belongs to $\J$ exactly when
its node is accessible, by Corollary~\ref{R:cor:labels}.
If $K\in\J$ we have all of them uniformly. If there are only
finitely many accessible nodes in $V$, we have a table by taking
a finite join of their cuts and repeating the appropriate row at
every occurrence of a block. Standard blocks have explicit cuts,
and the principal and trivial rows are uniform. These observations
use the first block met by the upper side of a cut.
Two incompatible accessible nodes would compute $K$ together.
This proves (i) and the finite case of (ii).

If infinitely many prefixes are selected, take any proposed table
in $\J_p$. By the last assertion of Proposition~\ref{X:branchtest},
or its low version, some selected prefix has set not computable
from the table joined with $O$. Extend the corresponding cut by
all earlier summands. A row for this cut would recover the node
set on restriction to that block, with $O$, a contradiction.
\end{proof}

\section{Realizing ideals under Ramsey's theorem}\label{R:sec:three}

Use all nonempty finite strings $\sigma$ whose last entry is
positive, in a computable enumeration without repetition.
Give $B_\sigma$ label $m$ when the last entry of $\sigma$
is $m+1$. The digit zero on a branch will represent a step
at which no label is recorded. Apply the construction of
Section~\ref{R:sec:cut} to these blocks.

\begin{lem}\label{R:lem:itinerary}
For any ideal $\mathcal I$ of c.e.\ sets there is a sequence
$p\in\N^\N$ such that, for every c.e.\ set $W$,
\[
 W\in\mathcal I\quad\Longleftrightarrow\quad
      \{n:\exists m\in W\ (p(n)=m+1)\}\text{ is finite}.
\]
\end{lem}
\begin{proof}
If all sets belong to the ideal, take the constant zero
sequence. Otherwise use an external list $F_0,F_1,\ldots$
of all members of the ideal, allowing repetitions. Schedule
each c.e.\ set outside it infinitely often. At step $n$,
when $W$ is scheduled, choose
$m\in W\minus(F_0\cup\cdots\cup F_n)$ and set $p(n)=m+1$.
This choice is possible by downward closure and finite unions.
Each $F_i$ is avoided from step $i$ onward, and every scheduled
set is hit infinitely often.
\end{proof}

\begin{prop}\label{R:prop:patterns3}
Every ideal in Theorem~\ref{R:th:patterns} is realized at rank three
in an $\omega$-model of $\WKL+\RT+\ST$ omitting $O$ and
consisting of low$_2$ sets.
\end{prop}
\begin{proof}

Choose the low family of Appendix~\ref{X:applow}. Take $p$ as in
Lemma~\ref{R:lem:itinerary}. By Lemma~\ref{X:sumtest}(ii),
$L^3_e$ is unlisted in $\J_p$ exactly when $W_e\notin\mathcal I$.
Apply Proposition~\ref{R:prop:test}(ii) with the Ramsey option to
all unlisted orders simultaneously. The other principles fail by
part (i) of that proposition. The low$_2$ conclusion follows
from Theorem~\ref{J:th:ram}. The random family gives the same
truth assignments when lowness is dropped.
\end{proof}

\subsection{Consequences for the implication order}\label{R:sec:imp}

\begin{proof}[Proof of Theorems~\ref{R:th:ind} and~\ref{R:th:patterns}]
By Lemma~\ref{R:lem:sums}, equal c.e.\ sets give the same truth
value in an $\omega$-model. The false ones are downward closed,
closed under finite unions and, in the absence of $\ACA$,
include the empty set. Propositions~\ref{R:prop:patterns2}
and~\ref{R:prop:patterns3} give the converse. If $W_e$ is
not included in $W_f$, use the ideal of c.e.\ subsets of
$W_f$ to witness $P^r_e$ together with $\neg P^r_f$.
For the independent sequence take indices for the singletons.
Given $B$, use the ideal of c.e.\ sets disjoint from $B$.
This also gives strictness above slow induction and below
arithmetical comprehension, since one can require any
particular coordinate false or true while keeping $\ST$
and omitting $O$. The upper bound and the standard copies
were treated in Lemma~\ref{R:lem:sums}.

For the last assertion of Theorem~\ref{R:th:patterns}(iii)
we explain how to make the positive implications provable.
There is a computable partial order $(\N,\preceq)$ which
contains a copy of every countable partial order and whose
transitivity and reflexivity are provable in $\RCA$.
Here is a construction. Build an increasing sequence of
finite partial orders, starting with the empty order.
Schedule every proposed finite one-point extension of every
finite suborder after the named points are available, with
repetition. A valid prescription specifies points below,
above and incomparable to the new point. In the whole current
order put the downward closure of the prescribed lower set
below the new point, and the upward closure of the prescribed
upper set above it, leaving the other points incomparable.
These closures are disjoint, every lower point is below every
upper point, and their intersections with the named finite
suborder are as prescribed. On an invalid request add an
isolated point. No comparison among old points changes.
The finite verification proves the partial order axioms by
induction on stages in $\RCA$. Successive extensions embed
any given countable partial order externally.

Use the c.e.\ index for the principal down-set of each
element $a$. If $a\preceq b$ the finite comparison is provable
and transitivity gives the required inclusion in $\RCA$.
If $a\not\preceq b$, the down-set inclusion fails at $a$,
and the separating $\omega$-model rules out provability.
This finishes the proof.
\end{proof}

\begin{cor}\label{R:cor:infinite}
For each of the two sequences the following hold in the
respective backgrounds of Theorem~\ref{R:th:patterns}.
\begin{enumerate}
\item The binary relation of $\omega$-model implication on
these indices is $\Pi^0_2$-complete.
\item The principle indexed by $\N$ can hold in an
$\omega$-model in which every principle indexed by a finite
set fails.
\item Every finite propositional consequence among the
singleton principles is already valid under arbitrary Boolean
assignments.
\end{enumerate}
\end{cor}
\begin{proof}
Use c.e.\ inclusion for (i). Its upper bound follows by asking
for a later witness to every entry. For hardness fix the first
set to be $\N$ and the second to be the halting domain of a
program. The totality index set is $\Pi^0_2$-complete by
search for the witness in an arbitrary $\forall n\exists m$
computable predicate. For (ii) take the ideal of all finite
sets. Part (iii) follows by assigning arbitrary values to
the finitely many singletons in Theorem~\ref{R:th:ind}.
\end{proof}

The finite union law therefore has no direct countable
counterpart, even on a computable sequence of singletons.
The two ranks give different reasons. At rank two all the
cuts are present in the smallest possible jump ideal, and it
is their simultaneous enumeration that changes. At rank
three the ideal can instead contain a strictly increasing
sequence of degrees of cuts without any single degree
bounding them. This persists in Scott sets.

\section{Analytic families of truth assignments}\label{R:sec:analytic}

The join property of incompatible nodes has a further
consequence. It allows us to arrange that a single branch accounts
for \emph{every} true coordinate in a model. We use lightface
$\Sigma^1_1$ and $\Pi^1_1$ throughout this section. We recall
the tree representation to specify the uniformity being used.
A $\Sigma^1_1$ class of binary sequences is the projection
of the paths through a recursive tree on pairs of a bit and a
natural number. Indeed, put the arithmetic matrix after the
existential real quantifier into prenex form. Code the witness
real and Skolem functions for the existential number moves
in one sequence. The remaining universal number tests can be
checked by finite simulations, excluding a prefix when a
violation has appeared within the stage and with all queries
settled. On a full branch every failed test would eventually
be detected. This gives recursive trees uniformly also for
predicates with numerical parameters. The construction is
external in ordinary mathematics.

For any recursive set $V$ of nonempty nodes of $\N^{<\N}$
write $R_0(V)$ for the principle of the rank-three sum in
Section~\ref{R:sec:cut} using exactly the blocks $B_\sigma$
with $\sigma\in V$. Each node now has its own numerical label,
including those ending in zero. Use the same standard padding.
The order always has type $T_3$. Inclusion and finite union
satisfy Lemma~\ref{R:lem:sums} in every $\omega$-model.
Say that $V$ \emph{meets a branch infinitely often} if some
$p\in\N^\N$ has $p\res n\in V$ for infinitely many $n$.

\begin{lem}[Recognizing a branch]\label{R:lem:detect}
In an $\omega$-model with second-order part $\cS$ failing
$\ACA$, if $R_0(V)$ holds then $O'\notin\Jump(\cS)$ and
\[
     \{\sigma\in V:A_\sigma\in\Jump(\cS)\}
\]
is an infinite chain under extension. Conversely, for each
branch $p$ there is an $\omega$-model of $\WKL+\RT+\ST$
consisting of low$_2$ sets and omitting $O$ such that
for every recursive $V$ simultaneously,
\[
           R_0(V)\quad\Longleftrightarrow\quad
           \exists^\infty n\ (p\res n\in V).
\]
\end{lem}
\begin{proof}

For the first assertion apply Lemma~\ref{J:lem:necessary} and
Lemma~\ref{X:sumtest}(i). Conversely choose the low family. The
test of Lemma~\ref{X:sumtest}(ii) holds for all the sums in the
same $\J_p$. Apply Proposition~\ref{R:prop:test}(ii) to the
countable family of unlisted orders. Part (i) of that proposition
rules out the remaining principles. The jump bound gives the
low$_2$ conclusion.
\end{proof}

To compare two sets one must be able to skip nodes. A branch
may visit $U\minus V$ and also $V$ infinitely often. We encode
a choice of subsequence in the order itself. For recursive $V$
let $V^*$ consist of the nonempty strings of numerical codes
for nonempty nodes
\[
                  u_0\subsetneq\cdots\subsetneq u_{k-1}
\]
in the proper prefix order, with only the final node required
to belong to $V$. Put $R(V)=R_0(V^*)$. This operation commutes
with union, intersection and set difference. Infinitely many
valid prefixes of a branch ensure that the whole sequence of
decoded nodes is strictly increasing.

\begin{thm}[Implication modulo finite intersections with branches]
\label{R:th:branch}
For recursive $U,V$ the following are equivalent.
\begin{enumerate}
\item $R(U)\to R(V)$ holds in all $\omega$-models of $\RCA$.
\item It holds in all $\omega$-models of $\WKL+\RT+\ST$.
\item $U\minus V$ meets no branch infinitely often.
\end{enumerate}
\end{thm}
\begin{proof}
If (iii) fails, fix an infinite sequence of strictly extending
nodes in $U\minus V$. Use their codes as the branch in
Lemma~\ref{R:lem:detect}. Every nonempty prefix belongs to $U^*$
and none to $V^*$. This refutes (ii). The implication
(i)$\Rightarrow$(ii) is immediate.

Suppose (iii) holds. Then $(U\minus V)^*$ contains no infinite
chain. By Lemma~\ref{R:lem:detect} its principle implies $\ACA$
in every $\omega$-model. The finite union law gives
\[
           R(U)\ \longleftrightarrow\
               R(U\cap V)\lor R(U\minus V).
\]
The first alternative implies $R(V)$ by inclusion, and so does
the second by $\ACA$ and the standard descent in the padding
blocks. This proves (i).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{R:th:univ}]
A countable $\omega$-model, together with all witnesses
to a failure of a fixed implication, can be coded by one
real. Satisfaction of the required axioms and statements
is arithmetic in the code, using the Turing ideal formulation
of $\RCA$ and quantification over row numbers. If an
uncountable model witnesses failure, take a countable
elementary submodel, retaining all standard numbers. This
gives the $\Pi^1_1$ upper bounds in both backgrounds.

For a recursive tree $T$ on the naturals let $U$ be its
nonempty nodes. By Theorem~\ref{R:th:branch} with
$V=\varnothing$, $R(U)$ implies $\ACA$ in all the indicated
models if and only if $T$ is well-founded. Here
$R(\varnothing)$ is equivalent to $\ACA$. The tree
representation at the start of this section makes
well-foundedness $\Pi^1_1$-complete. All the output orders
are computable copies of the same $T_3$.

Now fix a lightface $\Pi^1_1$ quasiorder $\preceq$ on $\N$.
Take uniformly recursive trees $T_{ij}$ with an infinite
branch exactly when $i\not\preceq j$. Construct a recursive
tree whose paths code a binary sequence $b$ and, for each
pair with $b(i)=1,b(j)=0$, a path in $T_{ij}$. At a finite
stage check all obligations whose two bits have been assigned
on the available initial parts of their witness sequences.
One explicit coding uses at position $n$ a bit and a single
natural number coding the $n$-th entry of a common array of
witnesses, with pairing increasing in the entry index for
each fixed pair. Thus each $b(i)$ is visible by length $i+1$.
This also gives a tree on the naturals by coding pairs.

Let $U_i$ be the nodes with the $i$-th bit already assigned
one. If $i\preceq j$, no branch meets $U_i\minus U_j$
infinitely often. Conversely if $i\not\preceq j$, use
$b(k)=1$ exactly when $i\preceq k$. Reflexivity and
transitivity ensure $b(i)=1,b(j)=0$ and all the required
witness paths exist. This branch witnesses failure of (iii).
Hence $i\mapsto R(U_i)$ is the desired computable reduction.
\end{proof}

There is an exact simultaneous version of the argument.
We use one additional principle $P_*$ to require that the
model see an infinite chain in the tree of witnesses.

\begin{thm}[Analytic spectra]\label{R:th:analytic}
For each lightface $\Sigma^1_1$ class
$\mathcal C\subseteq 2^\N$ there are uniformly computable
copies of $T_3$ with principles $P_*,P_0,P_1,\ldots$ such that
\[
 \big\{(\mathbf 1_{\cM\models P_i})_{i\in\N}:
   \cM\text{ is an }\omega\text{-model of }
     \RCA+P_*+\neg\ACA\big\}=\mathcal C .
\]
The same equality holds on requiring in addition
$\WKL+\RT+\ST$ and that all sets be low$_2$.
Conversely, any family of truth assignments obtained in
this way from uniformly computable orders is lightface
$\Sigma^1_1$.
\end{thm}
\begin{proof}
Represent $\mathcal C$ by a recursive tree with the projected
bit at position $i$ visible by level $i+1$. Let $T$ denote
its nonempty nodes, and $U_i$ those with visible $i$-th bit
one. Use $P_*=R_0(T)$ and $P_i=R_0(U_i)$. A path projecting
to any given $b\in\mathcal C$ realizes the desired pattern
by Lemma~\ref{R:lem:detect}.

Conversely, from $P_*$ in a model failing $\ACA$ obtain the
infinite chain of accessible nodes in $T$ from that lemma.
Its union is a path, with projected sequence $b$. Every
accessible node in $T$ lies on this path by the incompatibility
condition. If $b(i)=0$ none of the nodes in $U_i$ are
accessible, so $P_i$ fails. If $b(i)=1$ only finitely many
nodes in $T\minus U_i$ are accessible. The finite-list argument
again rules out $R_0(T\minus U_i)$. The union law applied
to $P_*$ gives $P_i$. Therefore the truth assignment is
exactly $b$. This reasoning also covers the empty class.
Finally a countable model code witnesses membership in any
such spectrum by an arithmetic test. Requiring all rows
to be low$_2$ is arithmetic as well. A countable elementary
submodel suffices simultaneously for all the displayed
sentences.
\end{proof}

\section{Changing the real parameter}\label{X:parameter}
Earlier the recursive choice of summands varied with the problem.
We now fix the presentation and change the sets that a model must
contain. Throughout this section and the next, use the random
columns of Lemma~\ref{C:lem:columns} for every block. In particular
$R_0(V)$ here uses these columns. Put $B_0=\RCA$ and
$B_1=\WKL+\RT$.

For a fixed computable presentation $L$ and a background $B$
extending $\RCA$, define
\[
 \cA_B(L)=\{X\in 2^\N:
       \text{every $\omega$-model of $B+P_L$ containing
                $X$ satisfies $\ACA$}\}.
\]
This is upward closed in Turing degree. It is coanalytic for
the backgrounds used here. Failure is witnessed by a real
coding a countable Turing ideal with the required arithmetic
properties. The extra principles are fixed sentences,
interpreted by quantification over row numbers. If an
uncountable model witnesses failure, take a countable
elementary submodel retaining $X$ and the standard numbers.

\begin{thm}[One fixed order]\label{C:th:fixed}
There is a computable presentation $L$ of
\[
                  (\omega\cdot(\omega+\omega^*))\cdot\omega
\]
of Hausdorff rank three, and a continuous map $T\mapsto X_T$
on trees on the natural numbers, such that for every
$T$ and each $\RCA\subseteq B\subseteq B_1$,
\[
           T\text{ is well-founded}
                \quad\Longleftrightarrow\quad X_T\in\cA_B(L).
\]
Thus $\cA_{B_0}(L)$ and $\cA_{B_1}(L)$ are complete coanalytic.
The map can be computed with $0''$ as an extra oracle. For
rank at most two, $\cA_{B_0}(L)$ is $\Sigma^0_5$ and
$\cA_{B_1}(L)$ is all of $2^\N$.
\end{thm}

The same $X_T$ will control a sequence
of orders simultaneously. We first prove the single-order result.
Inclusion between backgrounds means inclusion of theorems.

\begin{prop}[Jump models]\label{C:prop:test}
For a computable $L$ the following are equivalent.
\begin{enumerate}
\item $X\notin\cA_{B_i}(L)$.
\item There exists a countable Turing ideal $\J$ containing
$X'$ in which $L$ is not listed. For $i=1$ the ideal must
also be a Scott set.
\end{enumerate}
In (i) a witnessing model can be required to omit $X'$
and satisfy $\WKL$. In particular $\cA_{\WKL}(L)=\cA_{B_0}(L)$.
\end{prop}
\begin{proof}
These are the necessity and inversion results of
Lemma~\ref{J:lem:necessary} and Theorems~\ref{J:th:real} and \ref{J:th:ram}. For necessity
take the sets computable in some jump of the countable
witnessing model. Cohesiveness, implied by $\RT$, gives a
Scott set at this level. In the other direction the inversion
construction produces a model containing $X$ and omitting
$X'$ with exactly the given jump ideal. Its Ramsey version
applies to a Scott set.
\end{proof}

\begin{cor}[Eventual behavior]\label{C:cor:cone}
Every computable scattered order $L$ has $\cA_{B_0}(L)$
containing a Turing cone. If $L$ is ill-founded, on a cone
$P_L$ is equivalent to $\ACA$ in $\omega$-models. If $L$ is
nonscattered, $\cA_{B_1}(L)$ is empty, and $P_L$ is equivalent
on a cone to slow transfinite induction.
\end{cor}
\begin{proof}
A countable scattered order has only countably many cuts
\cite[Proposition 2.4]{KM}. Indeed, an uncountable family of
cuts could be split into two uncountable subfamilies according
to membership of some point. Otherwise removing the countably
many small sides would leave at most one cut. Iterating the
split constructs a dense binary system of separating points,
giving a copy of $\Q$. In the scattered case put all the cuts
in one real, and include a descent when one exists. Then
Proposition~\ref{C:prop:test} and \cite[Proposition 3.4]{F}
give the claims. For a genuine well-order $L$, $P_L$ is
false, as $D_L(2\cdot L)$ descends by using lower copies
before position $n$ and the upper copy at $n$.

For a nonscattered order, adjoin an embedding of $\Q$ in $L$
to any given parameter. By Proposition~\ref{J:th:general} the principle is then equivalent to
slow transfinite induction. In any Scott set containing the
embedding the order is unlisted by Lemma~\ref{X:diagonal}.
Take a countable Scott set
containing the embedding and $X'$ by repeatedly adding paths.
Apply Proposition~\ref{C:prop:test} and upward closure.
\end{proof}

\begin{prop}[The lower ranks]\label{C:prop:low}
If $L$ has rank at most two, $\cA_{B_0}(L)$ is given by the
existence of an $X'$-computable list of all cuts. This is
$\Sigma^0_5$ in $X$. With cohesiveness, every $X$ qualifies.
\end{prop}
\begin{proof}

By the rank-two argument of Theorem~\ref{R:th:sharp} each cut
is individually computable in $O$. Apply Proposition~\ref{C:prop:test}
to the ideal below $X'$ for the first assertion. For the assertion
with cohesiveness use Corollary~\ref{J:cor:coh}. Recall that
$a\sim b$ means finite distance in the order.

For the complexity calculation test totality of an $X'$-table,
a $\Pi^0_3(X)$ assertion. Adjacency of the classes of $a<b$
is $\Pi^0_3$, by requiring $a\not\sim b$ and
$\forall u\in[a,b]\,(u\sim a\lor u\sim b)$. For a total table
a mismatch with the cut on such a pair is c.e.\ in $X'$.
Existence of a matching row is therefore $\Sigma^0_3(X)$.
Universally quantify the implication for $a,b$ and then
existentially quantify the table index, as claimed.
\end{proof}

\subsection{Coding a tree by one parameter}

A tree $T$ is a prefix-closed subset of $\N^{<\N}$ containing
the empty string, with its usual topology as a space of
characteristic functions. No effectiveness of $T$ is assumed.

\heading{Fixing whole columns}

We will place $S_\sigma$ in a column of an array whenever
$\sigma\notin T$. The index of the column is chosen separately
for each $\sigma$. We first give a way to make this choice
in the presence of finitely many measure constraints.

\begin{lem}[Sections at a random real]\label{C:lem:slice}
Let $E$ be effectively open relative to $B$ in a product of
countably many fair coin spaces. Write $q_j(V)$ for the
measure of its section on fixing column $j$ to $V$. If
$V$ is random over $B$, then for each rational $\epsilon>0$
\[
                q_j(V)\le\mu(E)+\epsilon
                \quad\text{for all sufficiently large }j.
\]
The same conclusion holds for any computable sequence of
disjoint infinite columns in a larger fair coin space.
\end{lem}
\begin{proof}
Choose a rational $u$ strictly between $p=\mu(E)$ and
$p+\epsilon$. The sets $\{V:q_j(V)>u\}$ are uniformly
effectively open in $B$, by using finite unions of cylinders.
As functions of the full array $G$, the functions
$g_j(G)=q_j(G_j)-p$ are centered and pairwise orthogonal
by independence. Integration on sections gives
\[
  \langle {\bf 1}_E-p,g_j\rangle=\|g_j\|_2^2,\qquad
  \sum_j\|g_j\|_2^2\le p(1-p).
\]
For the inequality expand the squared norm after subtracting
any finite sum of the $g_j$. The sum of measures of the
displayed open sets is therefore at most $p(1-p)/(u-p)^2$.
Randomness gives the result. The choices of $p$ and $u$
need not be uniform.
\end{proof}

\begin{lem}[Choosing the parameter]\label{C:lem:guard}
There is a continuous map $T\mapsto Y_T$, computable with
$K$, such that $Y_T\ge_T O$ and
\begin{enumerate}
\item $S_\sigma\le_T Y_T$ for all $\sigma\notin T$,
\item for every nonempty $\tau\in T$, $R_\tau$ is jointly
random over $Y_T$.
\end{enumerate}
\end{lem}
\begin{proof}
Build $Y_T=O\oplus G$, where $G$ is a binary array. At a finite
stage we have fixed finitely many whole columns to distinct
$S_\sigma$ outside $T$, and finitely many other bits. On the
remaining bits take product measure. Let $F$ be the labels
of the fixed columns. For each of finitely many protected
nodes $\tau\in T$ we have chosen an index $k_\tau$ and keep
the open event
\[
                   E_\tau=\{G:R_\tau\in U_{k_\tau}^{O\oplus G}\}
\]
of conditional measure at most $\epsilon_\tau$, where
$\epsilon_\tau=2^{-i-4}$ for node number $i$ in a fixed
enumeration. This event on the free bits is effectively open
relative to $B_\tau=O\oplus R_\tau\oplus\bigoplus_{\sigma\in F}
S_\sigma$. The node codes, fixed bits and column numbers
are finite parameters.

Process the nonempty nodes one by one. For a new node
$\tau\in T$, the tuple $R_\tau$ is random over
$B=O\oplus\bigoplus_{\sigma\in F}S_\sigma$ by
Lemma~\ref{C:lem:columns}(iii). For a variable tuple $R$ the
set of $R$ for which
\[
             \mu_G\{G:R\in U_k^{O\oplus G}\}>\epsilon_\tau
\]
is effectively open in $B$ and has measure at most
$2^{-k}/\epsilon_\tau$. Indeed the first assertion follows
from lower approximation by finite rectangles and the
second by integration, with the current restrictions on $G$.
The sum over $k$ is finite. Thus some $k_\tau$ gives the
required measure bound for $R_\tau$.

For a new node $\sigma\notin T$, fix an untouched column
to $S_\sigma$. For each previously protected $\tau$ this
real is random over $B_\tau$, since no member of
$F\cup\{\sigma\}$ is a prefix of $\tau$. By
Lemma~\ref{C:lem:slice} all sufficiently large untouched
columns leave the new conditional measure of $E_\tau$
at most $2\epsilon_\tau$. There are finitely many constraints,
so one column works for all. The argument does not require
the different $R_\tau$ to be jointly random.

After either action the union of the finitely many events
has measure less than one. Fix a further finite prefix on
the free bits, including the first free bit, on which the
measure of each event is again at most $\epsilon_\tau$.
To see existence, approximate the open union from inside
by a clopen set. On the complement of the clopen set the
average conditional measure of the union can be made smaller
than the least budget. Subdivide that complement into
cylinders of a common sufficiently large length and choose
one. With no constraints fix just the next bit.

Each search for simultaneous upper bounds on open measures
is decidable per candidate with $K$, by Lemma~\ref{C:lem:low}. Indeed each individual
measure test is $\Pi^0_1$ relative to its own $B_\tau$, after
including any proposed new commitment. These are valid finite
selections. We decide the tests separately and take a finite
conjunction, without jumping the join of the different
$B_\tau$. Use the first successful candidate. Each stage asks only one membership question of
$T$. The fixed bits and column commitments eventually determine
every output bit. If the limit lay in a forbidden open event,
a finite witness would eventually force conditional measure
one. Thus all the requirements hold and the map has the
stated continuity and effectiveness.
\end{proof}

\begin{lem}[Choosing the lower real]\label{X:invertparam}
There is a continuous map $T\mapsto X_T$ computable relative
to $K$, with $X_T'\equiv_T Y_T$ for the reals of
Lemma~\ref{C:lem:guard}.
\end{lem}
\begin{proof}

First invert the jump. Given $Y=Y_T\ge_T O$, build a binary
real $X=X_T$ by finite strings. At step $e$ ask $O$ if a
finite extension makes the $e$-th jump computation converge.
Take the first such extension in a fixed search when possible,
and otherwise keep the old string. Append the bit $Y(e)$.
This computes $X$ and its jump in $Y$. From $X$ and $O$
one reconstructs the deterministic steps and reads off the
appended bits. Hence $X'\equiv_T Y$. The procedure for $X$
is continuous in the given data with $O$ available, so the
composition is continuous with the stated oracle bound.

\end{proof}

Let $\mathcal U=\N^{<\N}\minus\{\varnothing\}$. Denote by $L[V]$
the computable sum giving $R_0(V)$ for recursive $V\subseteq
\mathcal U$, and write $P[V]=P_{L[V]}$, $P_*=P[\mathcal U]$.
In particular $P[V]$ uses the nodes themselves and does not
apply the operation $V\mapsto V^*$.

\begin{lem}[One parameter and all node sets]\label{X:simparam}
For every tree $T$ the following two assertions hold.
\begin{enumerate}
\item In every $\omega$-model of $\RCA+P_*+\neg\ACA$
containing $X_T$, the accessible nodes in the jump ideal are
exactly the nonempty initial segments of some $p\in[T]$.
For any recursive $V$, $P[V]$ can hold only if $V$ meets these
initial segments infinitely often.
\item For every $p\in[T]$ there is an $\omega$-model of
$\WKL+\RT+\ST$ containing $X_T$ and omitting $X_T'$, in which,
simultaneously for all recursive $V$,
\[
 P[V]\quad\longleftrightarrow\quad
 \exists^\infty m\ (p\res m\in V).
\]
\end{enumerate}
\end{lem}
\begin{proof}
For (i), write $\J$ for the jump ideal. By
Lemma~\ref{J:lem:necessary} the sum for $\mathcal U$ is unlisted.
By Lemma~\ref{X:sumtest}(i) the accessible nodes form an infinite
chain and $K\notin\J$. They are closed under nonempty prefixes.
Their union is a branch $p$. No such node $\sigma$ can lie
outside $T$. Otherwise $S_\sigma\le_T Y_T\equiv_T X_T'$ and hence
$S_\sigma\in\J$. Together with $A_\sigma$ this computes $K$,
by Lemma~\ref{C:lem:columns}. This gives $p\in[T]$. Apply the
same two lemmas to $V$ for the last assertion of (i).

For (ii), Lemma~\ref{C:lem:guard}(ii) gives the hypothesis
of Proposition~\ref{X:branchtest} on this branch for $Z=Y_T$.
The resulting Scott set contains $X_T'$. By
Lemma~\ref{X:sumtest}(ii) we know precisely which sums are
unlisted. Use Theorem~\ref{J:th:ram} with $X=X_T$ for all of
them at once. They include $L[\mathcal U]$, so that
Proposition~\ref{J:th:general} gives $\ST$. Since $X_T'$ is
missing, Lemma~\ref{J:lem:necessary} rules out every listed sum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:th:fixed}]
Use $L=L[\mathcal U]$. Its type follows from the padded sum
construction. Part (i) of Lemma~\ref{X:simparam} turns a failure
at the weakest background into a path. Part (ii) turns any
path into a failure at the strongest background. The reduction
has the asserted continuity by Lemma~\ref{X:invertparam}.

Well-foundedness of trees on the naturals is complete coanalytic
\cite[Theorem 27.1]{Kechris}. The statement on the lower
ranks was proved in Proposition~\ref{C:prop:low}.
\end{proof}

Since the set of parameters is upward closed and contains a
cone by Corollary~\ref{C:cor:cone}, one might try to describe it
as the union of countably many cones. This is impossible for
the order just constructed. Each principal cone is Borel by
the arithmetic definition of Turing reducibility, and a
countable union of Borel sets is Borel.

The use of randomness in this proof concerns the order of
the quantifiers. When choosing a path through a tree at stage
$n$ we need to preserve the randomness of each finite initial
tuple of the remaining columns. It would not suffice to
preserve just one nonreduction at that stage. Also, we never
assume randomness of the infinite join along the branch, which
could encode the branch itself.

\section{The exact parameter complexity at rank two}\label{X:five}
We now keep a rank-two presentation fixed. Its cuts may fail to
admit a single list in $O=0'$, but each cut separately is computable
in $O$. These two facts suffice for a dichotomy.

\begin{thm}[One fixed presentation at rank two]\label{X:fiveone}
Let $L$ be a computable order of rank at most two. Either
$\cA_{B_0}(L)=2^\N$ or $\cA_{B_0}(L)$ is
$\boldsymbol{\Sigma}^0_5$-complete under continuous reductions.
The first case holds exactly when $O$ computes a table of all
cuts. Both cases occur for copies of $T_2$. With $\WKL$ in
place of $B_0$ the same conclusion holds, with the same set of
parameters.
\end{thm}

\begin{thm}[Parameters for implications]\label{X:fiveimpl}
For computable copies $L,K_0$ of $T_2$, let $\mathcal I(L,K_0)$
be the set of reals $X$ such that every $\omega$-model of $\RCA$
containing $X$ satisfies $P_L\to P_{K_0}$. This set is either
all of $2^\N$ or $\boldsymbol{\Sigma}^0_5$-complete. The same
holds for the implication from $P_L$ to a nonempty finite
disjunction of such targets. The sets are unchanged with any
background between $\RCA$ and $\WKL+\ST$.
\end{thm}

We treat both results by a statement about tables of functions.
A table \emph{meets} a family of classes if each class contains
some row of the table. Extra rows are unrestricted. For singleton
classes of binary reals this is the subuniformity convention
of \cite{Jock}.

\begin{thm}[Tables above a jump]\label{X:tables}
Let $\mathcal F$ be a countable family of nonempty classes in
$\N^\N$, each effectively closed relative to $O$ and each
containing an $O$-computable point. No uniformity in the
members is assumed. Suppose no $O$-computable table meets
$\mathcal F$. Then
\[
  \mathcal E(\mathcal F)=\{X:X'\text{ computes a total table
                                     meeting }\mathcal F\}
\]
is $\boldsymbol{\Sigma}^0_5$-complete. In fact for each
$\boldsymbol{\Sigma}^0_5$ set $D\subseteq 2^\N$ there is a
continuous map $x\mapsto X$ such that
\begin{align*}
 x\in D &\ \Longrightarrow\ O''\le_T X'',\\
 x\notin D &\ \Longrightarrow\ X\notin\mathcal E(\mathcal F).
\end{align*}
\end{thm}

\heading{Plan}
The positive outcome records a fixed real $H=O''$ by the parities
of finitely many marks in each of countably many columns. If a
column receives infinitely many marks, we use those marks to pass
control to the next program to be defeated. The next program
must be tested against the \emph{original} jump, so we retain a
computable description of the possible continuations at each
passage. The input to this procedure is itself given by a limit.
We first arrange that the finite work of a mistaken guess can be
absorbed in one further symbol at the next correct step.

\subsection{The two levels of coding}
Use the discrete alphabet $\mathcal D=\{0,1\}\times\N$. The first
component of a symbol is its bit, the second is its tag. Use fixed
effective codes for finite strings, with the specified type
understood from context.

\begin{lem}[Recording an editable sequence]\label{X:editable}
There is a total $O$-computable map
$\Psi_0:\mathcal D^\N\to 2^\N$ with the following properties.
Each $A\in\mathcal D^\N$ determines a binary real $X$ with
$\Psi_0(A)=X'$ and $A\le_T X'$. The construction proceeds by
finite extensions for successive symbols. After retaining a
finite initial sequence of symbols one may discard any finite
number of subsequent symbols \emph{without} deleting their
binary output. One can resume with a symbol of bit zero and
a suitable tag, computable from the finite histories. This
resumed encoding extends the entire output already written.
\end{lem}
\begin{proof}
Partition the bit positions of $X$ into infinitely many
computable columns, with a computable pairing. At a finite
boundary retain the binary prefix $s$ already written and
a finite set $F$ of column indices on which all bits must stay
zero. Begin with both empty. To encode the symbol $(b,u)$ at
position $j$, first append the binary string coded by $u$, if
it respects the zeros on $F$, and otherwise append nothing.
Choose a fresh column $k$ above all indices touched so far or
in $F$, coding $(b,u)$ in $k$. For example take the least such
$k$ with first pairing coordinate $\langle b,u\rangle$. Put
$k$ in $F$ and extend with zeros to include a position in
this new column. Ensure that each smaller column outside $F$ has
a one by extending the prefix, filling unused positions by
zeros. The new column and all older reserved columns get
only zeros.

Use $O$ to decide if some finite binary extension respecting
$F$ makes the jump computation at index $j$ halt. If so take
the first such extension in a fixed search, and otherwise
retain the current prefix. Append a zero in either case. The
decision is final on every continuation of this encoding.
This gives a total $O$-computable map from symbol sequences to
jump bits. The indices of the all-zero columns are precisely
the successively chosen $k$'s, because they increase without
bound. They can be enumerated in increasing order using $X'$.
Their first coordinates recover the whole input, tags included.

For the last assertion restore the state $(s,F)$ of the retained
prefix only for purposes of calculating the next output. The
already written suffix beyond $s$ respects this $F$. Use that
suffix as the new tag, with bit zero. The first step of the
encoding appends exactly this suffix. All calculations from then
on use the new list of symbols. In particular every discarded
reserved column will eventually receive a one.
\end{proof}

\begin{ex}[Resuming a computation]
Suppose the first three symbols are retained and symbols four
and five were based on a guess which has changed. At position
four the replacement tag records all bits written after position
three. The two old marker columns lie below the next fresh marker
and lose their status as all-zero columns. The jump questions
at the discarded positions are decided afresh, with the old
binary string still present.
\end{ex}

\begin{lem}[Defeating one table]\label{X:dense}
Let $\Psi:\mathcal D^\N\to 2^\N$ be total and computable in $O$.
Fix a finite prefix $s$ and a computable set of positions beyond
$s$ where the bit must be zero. All tags remain unrestricted.
For each index $e$ one can extend $s$ to a permitted $t$ and
choose an $O$-computable procedure $f$ taking a row number $j$
and a permitted prefix $v$ extending $t$ to a permitted finite
extension $f(j,v)\supseteq v$, as follows. Every infinite
permitted continuation $A$ of $t$ which extends such an
$f(j,v)$ for every $j$ fails to have $\Phi_e^{\Psi(A)}$ as
a total table meeting $\mathcal F$.
\end{lem}
\begin{proof}
If some permitted extension precludes an answer at some
cell on every further continuation, use it for $t$ and take
$f(j,v)=v$. Otherwise, for any permitted prefix and any cell one
can search in $O$ for a finite permitted extension witnessing
an answer. Simulate $\Psi$ on finite information, accepting
only computations for which every queried symbol is supplied.

There must be a fixed $C\in\mathcal F$ such that for every row
$j$ and permitted prefix $v$ some permitted finite extension
witnesses that row $j$ falls outside $C$. A witness consists
of convergences giving a forbidden initial segment of the row.
Indeed, for each pair $(j,v)$ independently, starting at $v$,
extend successively to obtain answers in row $j$ at arguments
$0,1,\ldots$, always retaining the earlier computations. This
gives a uniformly $O$-computable table of rows indexed by these
pairs. By hypothesis some $C$ misses all of them. Since $C$ is
closed, for each pair a finite step of its search already
witnesses nonmembership. It is important here to use nested
extensions within each row. We need no compatibility between
different rows.

Fix an $O$-index for the open complement of this one $C$, set
$t=s$, and search for such an extension for row $j$ on input
$(j,v)$. This gives $f$. Selection of the case, of $t$, and of
an index for $C$ need not be effective in $\Psi,e,s$.
\end{proof}

\subsection{Passing to the next program}
We describe a construction with an ordinary binary array
$z(a,n,r)$ as input. For now the bits are known exactly.
We will remove this assumption below. The following formulation
allows a prescribed, arbitrary tag at the start of every finite
step.

\begin{lem}[Successive programs]\label{X:successive}
There is a procedure writing nonempty finite words over
$\mathcal D$, one word at each call. The first symbol of a word
has bit zero and any tag requested at that call. Each call uses
only finitely many entries of $z$. For the concatenated stream
$A$ and $Y=\Psi_0(A)$, independently of the supplied tags,
\begin{align}
  \exists a\,\forall n\ (\{r:z(a,n,r)=1\}\text{ is finite})
           &\ \Longrightarrow\ H\le_T Y',\label{X:succpos}\\
  \forall a\,\exists n\ (\{r:z(a,n,r)=1\}\text{ is infinite})
           &\ \Longrightarrow\ Y\text{ computes no table meeting }
                            \mathcal F .\label{X:succneg}
\end{align}
The choices of the procedure can be fixed in advance. No
effectivity of the procedure as a function of $z$ is asserted.
\end{lem}

\begin{proof}
At level $a$ the current stream is $A_a$ and there is a fixed
total $O$-computable map $\Psi_a$ on the whole symbol space.
The root uses $a=0$. Along the infinite streams to be considered,
the invariants are
\[
               Y=\Psi_a(A_a),\qquad A_a\le_T Y .
\]
They hold at the root by Lemma~\ref{X:editable}. We use the
index $a$ also for the table program to be defeated at this
level. Each newly started stream has its own counter of calls.
Split its symbol positions into computable infinite columns
numbered by $n$. A mark means bit one.

\heading{Schedule}
At each call write a zero with the prescribed tag. At the first
call do nothing more. On later calls, numbered $k=1,2,\ldots$,
read the pair $(n,r)$ with $\langle n,r\rangle=k-1$ using a
pairing with $n\le k$. Visit $n$ if $r=0$, or if $r>0$ and
$z(a,n,r-1)=1$. Otherwise end the call. A visit cancels the
records of every larger column. It never writes a one in a
smaller column. The first visit to $n$ after cancellation,
or its first visit ever, initializes its record.

\heading{The map belonging to a record}
At initialization take the present prefix as $s$ in
Lemma~\ref{X:dense}, with future bits in columns smaller than
$n$ required to be zero. Use $\Psi_a$ and $e=a$. Append the
extension to $t$ and retain the resulting $f$ and $t$.
All the choices in that lemma are fixed once for each finite
situation. We specify a total $O$-computable map $G$ from
a child stream to the present stream, beginning with $t$.

For child symbol $(b,u)$ at position $j$, decode $u$ as a
finite word of parent symbols. Append it as padding if its
ones are in columns strictly greater than $n$ at the positions
where it would be written. Otherwise use empty padding. Write
zeros up to the next position of column $n$ and put a mark
there with tag $\langle b,u\rangle$. With the prefix now $v$,
extend to $f(j,v)$. Finally make the total number of marks so
far in column $n$ have parity $H(n)$, appending one more mark
in this column if needed and using zeros to reach it. Unspecified
tags are zero. The single bit $H(n)$ is a constant of this
record. This finishes one child symbol.

\heading{Why the finite code can be decoded}
Let $G_j$ denote the output after encoding the first $j$ child
symbols, with $G_0=t$. For every $j$ we have
\[
  G_j\prec v_j\preceq f(j,v_j)\preceq G_{j+1},
  \qquad
  \#\{\text{marks in column }n\text{ of }G_{j+1}\}
       \equiv H(n)\pmod 2 .
\]
Here $v_j$ is the prefix ending at the delimiter just inserted.
The first inclusion is strict even for an empty padding word.
Given the boundary $|G_j|$, the first subsequent mark in column
$n$ must be that delimiter. In particular one need not know the
length of the padding to locate the tag that describes it.
The extension chosen by $f$ can introduce further marks in column
$n$ but none before this delimiter.

The resulting map $G$ is total and computable in $O$. Its output
extends $t$, respects the smaller columns, and satisfies
Lemma~\ref{X:dense} at every row. The child stream is recoverable
from this output and $O$. Starting with $t$, read the tag at this
delimiter to recover the next child symbol. Recompute $f(j,v_j)$
and the parity adjustment to obtain the exact next boundary.
This induction uses only $O$ and the fixed data of the record,
including the single bit $H(n)$. No uniform access to $H$ is needed.
In particular $\Psi_{a+1}=\Psi_a\circ G$ is a suitable total
map for the next level. Since $O\le_T Y$, the two invariants
pass to any infinite child stream encoded this way.

\heading{Implementing visits}
At initialization start a fresh child with this map. At every
visit to $n$, including initialization, make one call to its
child. The first tag requested of the child codes the entire
parent word written since the previous completed child encoding,
or the empty word just after initialization. This intervening
word has no marks in columns $\le n$. Indeed a smaller visit
would have cancelled the record, and larger visits respect these
columns. The leading zero of the current call is allowed in
this word. Encode the finite answer of the child by $G$, omitting
the initial padding which is already present. The requested
tag ensures exact agreement. For all further symbols of this
answer simply follow $G$. A recursive call either goes down the
finite tree of existing records or reaches a fresh child, whose
first call ends immediately. This proves finiteness of every
call.

\heading{The boundary after a return}
Suppose this record has received $j$ child symbols so far.
Until cancellation or the next visit its parent prefix has the
form $G_j w$, with all marks of $w$ in columns greater than $n$.
This holds with $w$ empty just after encoding. A call that makes
no visit adds only a zero. A larger visit respects columns through
$n$, and a smaller visit cancels the record. On a return, the first
child symbol has bit zero and tag coding $w$, including the leading
zero of the returning call. Its padding is therefore exactly $w$.
The new encoding extends the prefix already written, and the
invariant starts again at the new boundary.

After the visit on call $k$, correct the parity in each column
$m$ with $n<m\le k$ to $H(m)$, adding at most one mark per
column with zeros as needed. This is outside the just completed
encoding, so it is available as padding for a later visit.
It does not affect the encoding in smaller columns. All records
in the corrected columns have already been cancelled.

\heading{Verification}
Consider a level receiving infinitely many calls. If every
column receives finitely many visits, then each column $m$ has
finitely many marks. Only visits to indices at most $m$ can
write them. The last of these visits occurs on a call $k\ge m$
since the unconditional visit to $m$ has occurred. That last
visit sets the parity correctly, either within $G$ or by the
final correction. The jump of $A_a$ computes the parity by
searching for the last mark, allowing the case of no mark.
Thus $H\le_T A_a'\le_T Y'$.

Otherwise let $n$ be the least column visited infinitely often.
After all visits to smaller columns have ended, its final record
is initialized or is already active. The parent stream is
exactly $G(A_{a+1})$ for this record. Every intervening word
is eventually included as padding, and the child receives
infinitely many calls. Therefore $\Phi_a^Y$ fails to be a
table meeting the family and the invariants hold at the next level.
If a least $a$ as in \eqref{X:succpos} exists, it is reached
after finitely many such passages. Otherwise every index is
defeated. In the negative case, for each fixed $a$ the finitely many
final records on the way to level $a$ give a composition of
total $O$-computable maps. Its value under $\Psi_0$ is the original
$Y$. Hence it is the proposed table relative to this same $Y$
that fails at level $a$, even though the child streams vary.
The verification concerns a separate finite level
at a time and requires no uniform computation of the sequence
of final records.
\end{proof}

\subsection{From the input real to the parameter}
\begin{proof}[Proof of Theorem~\ref{X:tables}]
For the upper bound quantify a table index. Total output
relative to $X'$ is $\boldsymbol{\Pi}^0_3$ in $X$. For a fixed
member of $\mathcal F$ and a fixed row, a witnessed forbidden prefix is
$\boldsymbol{\Sigma}^0_2$. With totality imposed, the existence
of a correct row is therefore $\boldsymbol{\Sigma}^0_3$.
For a fixed program, taking the intersection over the
countable family gives a $\boldsymbol{\Pi}^0_4$ condition, still
of that class after imposing totality. The union over program
indices is $\boldsymbol{\Sigma}^0_5$. Here the index for the
open complement of each class can be fixed separately. The
countable intersection is a boldface Borel operation.

For the lower bound write a given $\boldsymbol{\Sigma}^0_5$ set
$D$ in the form
\[
  x\in D\quad\longleftrightarrow\quad
  \exists a\,\forall n\,\exists b\,\forall k\
                                      (x\in U_{anbk}),
\]
where the $U_{anbk}$ are open. Fix increasing clopen approximations
to each open set. For fixed $a,n$ let $c_r$ be the least $b\le r$
such that $x\in U_{anbk}$ for all $k\le r$, with default $r+1$.
These numbers are nondecreasing. They are bounded exactly when
some $b$ works for all $k$. Set
$z(a,n,r)=1$ when $c_{r+1}>c_r$ and zero otherwise. Indeed a failed candidate never becomes viable again when
$r$ increases, and the next new candidate is at least the previous
default. If $(c_r)$ stabilizes at $b$, then for each $k$ one may
take $r\ge\max\{k,b\}$ after stabilization. The default is now
impossible, so $x\in U_{anbk}$. Conversely a successful $b$ bounds
every $c_r$, even at stages $r<b$. Thus the
positive case of Lemma~\ref{X:successive} is precisely $x\in D$.
Using the clopen approximations at stage $s$ gives arrays $z_s$
continuous in $x$ and eventually correct at each fixed coordinate.

Run the procedure of Lemma~\ref{X:successive} with these changing
answers. Keep a stack of completed root calls, recording the
finitely many questions to the array at all recursive levels
within each call, their answers and the states at the call
boundaries. At stage $s$ discard from the first call with an
answer contradicted by $z_s$ onwards. Restore the procedure
to the retained state. Extend by one root call answered by $z_s$.
For its initial zero use the tag of Lemma~\ref{X:editable}
recording the discarded binary suffix, empty if there was no
discard. Apply the binary encoding to the new word. The binary
output therefore grows at every stage, including a stage of
cancellation. In particular, when a call is cancelled a second time, the
replacement tag contains the actual binary suffix then present,
including any padding copied on the first cancellation. The
restriction to zeros on the retained columns holds by induction
on the stages. No reservation first imposed in the discarded
part is needed for this induction.

At each fixed stage the output depends locally
on finitely many clopen questions about $x$. Its union $X$ is
continuous in $x$.

Every fixed number of initial calls stabilizes. For precision,
suppose the preceding calls have settled. The next call may
use a different tag at every restart. The only array questions
are the scheduling questions of Lemma~\ref{X:successive}.
Their indices during that call are determined by the retained
tree of counters and by the answers to earlier scheduling
questions within the call. They do not depend on the new tag
or on the extensions selected in Lemma~\ref{X:dense}. The
tree of records at the start is finite, and a fresh child
asks no question. More explicitly, a call follows at most one child at
each step. For each existing record its current counter fixes the
only possible query there. A newly initialized record terminates
its first call without a query. Thus the finite set of records
at the retained boundary gives a finite bound on the possible
queries, independently of the size of the discarded suffix.
This argument bounds the questions to $z_s$, not the length of
the binary word produced at a retry. Eventually all their answers are
correct. A surviving call has correct answers, and after the
last correction no new attempt can be discarded. This proves
stabilization by induction.

Consequently $X$ is exactly the encoding of a stream $A$ produced
by the procedure for the true array $z$, with the successive
surviving tags. Each retained call adds at least one symbol and
hence the retained encodings exhaust $X$. We have
$Y=X'=\Psi_0(A)$. In the negative case there is no
table meeting $\mathcal F$ in $Y$. In the positive case $O''\le_T Y'$.

Finally the latter bound gives a table in $Y$ listing even
\emph{all} total $O$-computable functions. The indices of total
$O$-programs form a set computable in $O''$, hence with a
$Y$-computable limiting approximation. On row $(e,s)$ and
argument $j$, simulate $\Phi_e^O(j)$ while monitoring this
approximation to totality from stage $s$ onwards. Return its
output if seen, or zero when a negative approximation
is seen. Use bounded simulations at successive stages. A partial
program eventually has negative approximations,
and a total one converges on every input. Hence the
table is total. For each total program take $s$ beyond
the last error at its index. This gives a correct row and
finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{X:fiveone}]
Apply Proposition~\ref{C:prop:low} with $\mathcal F$ the family
of singleton classes of cuts of $L$. A table of numerical functions
can be converted to binary rows by truncating the values at one.
An $O$-computable table is available in
every $X'$. If none exists, Theorem~\ref{X:tables} applies.
The standard presentation and the independent copies of
Theorem~\ref{R:th:ind} give the two cases. The assertion for
$\WKL$ follows from Proposition~\ref{C:prop:test}.
\end{proof}

The distinction from Theorem~\ref{R:th:index} is that here no
index of an order is part of the input. All choices of the
fixed cuts used in Lemma~\ref{X:dense} can be made externally.
The reductions in this section are continuous and do not claim
uniform computability in an index of the presentation.

\begin{proof}[Proof of Theorem~\ref{X:fiveimpl}]
For each cut $I$ of $L$ use the class $C_I$ of all functions
coding a choice of one target and a monotone map to its
endpoint extension separating $I$. Use the first value of
the function to select the target and the remaining values
for the map. A failure of validity, monotonicity or separation
is witnessed by finite information with oracle $I$. Thus $C_I$
is effectively closed in $O$ individually, since $I\le_T O$.
The two-valued map for $I$ is an $O$-computable point.
By Theorem~\ref{X:compareth} the parameter set in question is
precisely $\mathcal E(\{C_I:I\in\mathcal C(L)\})$, where
$\mathcal C(L)$ denotes all cuts. To check the reverse direction
with extra rows, replace an invalid target by a default target
and clamp successive values to the interval permitted by earlier
values, just as in the proof of that theorem. This makes all
rows monotone without changing any correct one. If $O$ computes
a meeting table the parameter set is full. Otherwise use
Theorem~\ref{X:tables}.
\end{proof}

\begin{cor}[Simultaneous reductions]\label{X:sync}
Let $(\mathcal F_i)_{i\in\N}$ be any sequence of families
satisfying the hypotheses of Theorem~\ref{X:tables}. For every
$\boldsymbol{\Sigma}^0_5$ set $D$ there is a single continuous
map $x\mapsto X$ such that
\[
   x\in D \ \longleftrightarrow\
   X\in\mathcal E(\mathcal F_i)\qquad\text{for every }i .
\]
\end{cor}
\begin{proof}
Index levels $a$ by pairs $(i,e)$, with every pair occurring.
Keep the array test at level $a$ unchanged. At each initialization
at that level use Lemma~\ref{X:dense} for $\mathcal F_i$ and
program $e$ in place of $\mathcal F$ and program $a$.
Only the resulting finite prefix and the individual $O$-program
for $f$ enter the child map. Thus the child map is still total
and $O$-computable. Scheduling and stabilization are unchanged.
If there is no positive level, the final record at the least
infinitely visited column of each level defeats its assigned
pair. In the positive case the table of all total $O$-computable
functions meets every family. The indexing of the families
need not be effective.
\end{proof}

\begin{cor}[Parameters for finite formulas]\label{X:trichotomy}
For a fixed finite Boolean formula in principles of computable
copies of $T_2$, the set of parameters $X$ for which it is true
in all $\omega$-models containing $X$ is empty, full, or
$\boldsymbol{\Sigma}^0_5$-complete. The set is independent of
the background between $\RCA$ and $\WKL+\ST$.
\end{cor}
\begin{proof}
Both constant assignments occur at every parameter. For all
ones use the full model. For all zeros relativize the simultaneous
failure argument of Corollary~\ref{X:binary}, taking a countable
Scott set containing $X''$ and using Theorem~\ref{J:th:real}
for the rational order with $X$ in the lower model.
If either assignment falsifies the formula the parameter set
is empty. Otherwise in conjunctive normal form each clause
has both signs. By Corollary~\ref{X:finiteclause} the set is
a finite intersection of finite unions of the sets in
Theorem~\ref{X:fiveimpl}. This gives the upper bound. If it is
not full, one clause has no full alternative, since each
alternative holding at the computable parameter holds everywhere.
Apply Corollary~\ref{X:sync} to the families of all nonfull
alternatives in the formula, repeating them if necessary. A
positive input satisfies every clause, whereas a negative input
fails the chosen clause. This proves completeness.
\end{proof}

\subsection{Comparing two parameter sets}\label{X:pairsec}
Write $\mathcal C(L)\subseteq 2^\N$ for the compact space of
all cuts of $L$, including both trivial cuts. Any finite binary
string consistent with downward closure extends to a cut. This
test is decidable for a computable order.

\begin{thm}[Inclusion of parameter sets]\label{X:pair}
Let $L,K_0$ be computable orders of rank at most two. The following
are equivalent.
\begin{enumerate}
\item $\cA_{B_0}(K_0)\subseteq\cA_{B_0}(L)$.
\item Every $Y\ge_T O$ computing a table covering $\mathcal C(K_0)$
computes one covering $\mathcal C(L)$.
\item There is a uniformly $O$-computable sequence of maps
$F_j:\mathcal C(K_0)^{m_j}\to 2^\N$, total on the indicated
domains, with uniformly $O$-computable finite arities, such that
\[
             \mathcal C(L)\subseteq
             \bigcup_j F_j[\mathcal C(K_0)^{m_j}].
\]
\end{enumerate}
On pairs of computable copies of $T_2$ this comparison is
$\Sigma^0_5$-complete on the promise, also with $\WKL$ in place
of $B_0$.
\end{thm}
\begin{proof}
Proposition~\ref{C:prop:low} gives (ii)$\Rightarrow$(i).
Every $Y\ge_T O$ has the degree of a jump, by the construction
of Lemma~\ref{X:invertparam} applied to $Y$. This gives the
converse. For (iii)$\Rightarrow$(ii), correct each row of
the given table to a cut by the procedure of Definition~\ref{X:list}.
Apply all the maps to all tuples of the indicated lengths.
It makes no difference if the resulting rows are also corrected
to cuts of $L$.

\heading{Extracting the maps}
For (ii)$\Rightarrow$(iii) consider a finite sequence $s$ of
\emph{whole} cuts of $K_0$. An extension appends further whole
cuts. A completed sequence $Z$ is used as a binary table,
together with $O$. At a fixed program index $e$ and given
$s$, first ask whether a finite extension $t$ and a cell
exist such that no completed sequence extending $t$ gives
a binary answer there from $\Phi_e^{O\oplus Z}$. If so, use
$t$ to defeat this index.

Otherwise binary answers can be obtained at each cell over
every finite extension. For every $m$ and row $r$ define a
map on $m$ cuts as follows. Append these cuts to $s$. On input
$n$ search for a finite simulation giving a binary answer
at $(r,n)$ using $O$, the fixed rows and the supplied cuts,
and arbitrary consistent finite pieces of further rows.
Every such witness extends to an actual completion. The
search terminates by our case assumption. Use the first
answer. The cuts in $s$ are individually $O$-computable
and there are only finitely many of them, so these maps
are uniformly computable in $O$.

If (iii) fails, some $C\in\mathcal C(L)$ lies outside all
the images just obtained. For each $r$ and each finite
extension of $s$ there is consequently a further extension
giving a definite disagreement with $C$ in row $r$.
Indeed use the map on the currently appended tuple and a
coordinate where its value differs from $C$. Freeze enough
extra whole rows to witness the finite simulation. These
disagreement requirements persist under further extensions.

If (iii) fails we can therefore build one sequence defeating
every index. At stage $e$ treat the next program as above,
meet the disagreement requirements for the first $e+1$ rows
of every program so far in the second case, and append the
next cut in an external enumeration of $\mathcal C(K_0)$.
That space is countable by the individual $O$ bound. The
resulting $O\oplus Z$ contradicts (ii).

\heading{Index complexity}
Code the maps in (iii) by a single program which on $(j,n)$
returns an arity and a finite table of possible input prefixes
with an output string of length $n$. It may use a common input
length, enlarged as necessary. This form follows effectively
on the totality promise by searching for finite covers of
the compact domain by convergent computations. At a fixed
length every compatible input prefix extends, so the cover
test is finite. Totality is $\Pi^0_2(O)$, and agreement of
arities and consistency of outputs under refinement are
universal finite checks on the tables returned.

For points $a<b$ in adjacent finite-distance classes of $L$,
the separating cut is computed pointwise in $O$ from $a,b$
as in the proof of Theorem~\ref{R:th:index}. For a fixed $j$
the cut is in the image precisely if every finite prefix
occurs in the corresponding finite output table on some
compatible input. Compactness gives a single tuple realizing
all these prefixes. Failure has a finite witness c.e.\ in
$O$ on the adjacency and totality promises. Thus the
existence of a suitable $j$ has a $\Sigma^0_2(O)$ test there.
For arbitrary $a,b$ use the same test by forbidding any
witnessed mismatch once the required cut bits converge.
Under the $\Pi^0_3$ adjacency antecedent the cut procedure
is total. Universally close the implication over pairs,
include the totality and compatibility tests, and quantify
the single program index existentially. This is $\Sigma^0_5$.
Principal and trivial cuts can be covered by constant maps.
For hardness fix $K_0$ to be the standard presentation of
$T_2$, so that (i) asks whether $\cA_{B_0}(L)$ is full.
Apply Theorem~\ref{R:th:index}. Proposition~\ref{C:prop:test}
gives the assertion with $\WKL$.
\end{proof}

\begin{cor}[A cone of exact tests for implication]\label{X:paircone}
Assume $K_0$ is ill-founded. If condition (i) of Theorem~\ref{X:pair} fails, take any $Z$ witnessing its failure. For all
$X\ge_T Z$, the following are equivalent for $B=\RCA$ or $\WKL$.
\begin{enumerate}
\item All $\omega$-models of $B$ containing $X$ satisfy
$P_L\to P_{K_0}$.
\item $X\in\cA_{B_0}(L)$.
\end{enumerate}
With $X=Z\oplus V$, the set of such $V$ is
$\boldsymbol{\Sigma}^0_5$-complete.
\end{cor}
\begin{proof}
On this cone $P_{K_0}$ entails $\ACA$ by upward closure.
Conversely every $\omega$-model of $\ACA$ contains a descent
of $K_0$. To see this, take an external descent. Its classes
modulo finite distance either stabilize, giving a descent by
search within a class, or descend without bound in the locally
finite quotient. In the latter case search for successively
lower classes. Both searches are arithmetical using $0''$ to
test equivalence of points. Thus $\ACA$ gives $P_{K_0}$ in
these models. This proves the equivalence.

Relativize Theorem~\ref{X:tables} to $Z$ with the family of
cuts of $L$. There is no $Z'$-computable covering table by the
choice of $Z$. In Lemma~\ref{X:editable} the decisions now
use $Z'$ for computations with the fixed oracle $Z$ joined to
the binary real being written. The markers are readable from
$(Z\oplus V)'$ as before. In the positive case $(Z')''$
is computable in $(Z\oplus V)''$. All remaining arguments
relativize directly. This proves the asserted completeness.
\end{proof}

In particular condition (i) of Theorem~\ref{X:pair} is necessary
for implication in all $\omega$-models for copies of $T_2$.
The converse is a different issue. The maps of (iii) produce
lists in the jump model. They have no prescribed monotonicity
that would transport a well-order or an embedding in the lower
model.

\section{A fixed sequence representing analytic families}\label{X:universal}
For $i\in\N$ choose, once and for all,
\[
 U_i=\{\sigma\in\mathcal U:|\sigma|>i,\ \sigma(i)\text{ is odd}\},
 \qquad Q_i=P[U_i].
\]
The presentations $L[U_i]$ are uniformly computable copies of
$T_3$. For a real $X$ and a background $B$ let $\mathcal F_B(X)$
consist of the $b\in2^\N$ for which some $\omega$-model $\mathcal M$
of $B+P_*+\neg\ACA$ contains $X$ and satisfies
\[
             b(i)=1\quad\longleftrightarrow\quad\mathcal M\models Q_i
             \qquad(i\in\N).
\]
Here and below parameters belong to the second-order part. We now
use analytic and coanalytic in the boldface sense. No effectiveness
is imposed on a closed set representing an analytic class.

\begin{thm}[Uniform parameter representation]\label{X:fullanalytic}
For every tree $T$,
\[
 \mathcal F_B(X_T)=
       \{(p(i)\bmod 2)_{i\in\N}:p\in[T]\}
 \qquad(\RCA\subseteq B\subseteq\WKL+\RT+\ST).
\]
For every analytic $\mathcal D\subseteq 2^\N\times2^\N$ there
is a continuous map $z\mapsto X_z$ such that simultaneously for
all these backgrounds,
\[
             \mathcal F_B(X_z)=\{b:(z,b)\in\mathcal D\}.
\]
Conversely, for either $B_0$ or $B_1$ the relation
$b\in\mathcal F_B(X)$ is analytic in $(X,b)$.
\end{thm}

\begin{proof}
Suppose $\mathcal M$ witnesses membership in $\mathcal F_B(X_T)$.
Take $p$ given by Lemma~\ref{X:simparam}(i). If $p(i)$ is even,
no prefix belongs to $U_i$, so $Q_i$ fails. If $p(i)$ is odd,
only finitely many prefixes belong to $\mathcal U\minus U_i$,
so $P[\mathcal U\minus U_i]$ fails. Since
\[
           P_*\ \longleftrightarrow\ Q_i\lor P[\mathcal U\minus U_i]
\]
by Lemma~\ref{R:lem:sums}, we have $Q_i$. The use of the
complement here is essential to the argument. Mere presence of
infinitely many cuts in an arbitrary ideal would give no reason
for a proposed list to miss any of them. Conversely, for a given
$p\in[T]$, Lemma~\ref{X:simparam}(ii) yields the correct values
at every coordinate in a single model.

Represent $\mathcal D$ by the projection of a closed set of
triples $(z,b,a)$, $a\in\N^\N$, and take a tree $H$ of their
finite approximations. Include the root even when the closed
set is empty. For a string $\sigma$ of length $m$, decode
$\sigma(i)=2u(i)+v(i)$ with $v(i)\in\{0,1\}$. Define
\[
          \sigma\in T_z\quad\longleftrightarrow\quad
                    (z\res m,v,u)\in H .
\]
Each question about $T_z$ uses a finite prefix of $z$. Compose
this continuous map with Lemma~\ref{X:invertparam} and use the
first assertion. Finally, a countable model code witnesses
membership in the stated relation. Checking the two backgrounds,
the parameter, $P_*$, failure of jump closure and the truth
assignment to the uniformly presented $Q_i$ uses only arithmetic
quantification in that code. As in Section~\ref{X:parameter},
a countable elementary submodel suffices.
\end{proof}

\begin{cor}[Removing the two restrictions]\label{X:unconditioned}
For arbitrary $X$ and the same range of backgrounds the truth
assignments in all $\omega$-models of $B$ containing $X$ and
failing $\ACA$ are exactly $\mathcal F_B(X)\cup\{0^\infty\}$.
Allowing $\ACA$ as well adds $1^\infty$.
\end{cor}
\begin{proof}
Each $Q_i$ implies $P_*$ by inclusion of node sets. To realize
all zeros, take a countable Scott set containing $X'$ and $K$.
It has a table for every sum by Lemma~\ref{X:sumtest}(i).
Apply Theorem~\ref{J:th:ram} with the rational order, using
Lemma~\ref{X:diagonal}. The resulting model satisfies $\ST$,
contains $X$, omits $X'$ and satisfies none of the $Q_i$ by
Lemma~\ref{J:lem:necessary}. All these sums have computable
descents in their standard padding, so every $\omega$-model of
$\ACA$ satisfies all $Q_i$ by Proposition~\ref{J:th:general}.
The full standard model witnesses that possibility.
\end{proof}

\subsection{Quasiorders and the complexity of implication}
Let $i\preccurlyeq_{B,X} j$ mean that every $\omega$-model of $B$
containing $X$ satisfies $Q_i\to Q_j$. This definition involves
neither $P_*$ nor failure of comprehension.

\begin{thm}[Parametrized implication]\label{X:quasi}
The single sequence $(Q_i)$ has all the following properties.
\begin{enumerate}
\item Every quasiorder $E$ on $\N$ is $\preccurlyeq_{B,X_E}$ for
one real $X_E$ and all the backgrounds of
Theorem~\ref{X:fullanalytic}. The map $E\mapsto X_E$ can be taken
to be a continuous embedding computable relative to $K$.
\item More generally, suppose $E_z$ is a quasiorder on $\N$ for
each $z\in2^\N$ and the relation $iE_zj$ is coanalytic in
$(z,i,j)$. There is a continuous map $z\mapsto X_z$ such that
$E_z$ equals $\preccurlyeq_{B,X_z}$ for every such $B$.
\item For each fixed $i\ne j$ and either $B_0$ or $B_1$, the set
$\{X:i\preccurlyeq_{B,X}j\}$ is complete coanalytic under
continuous reductions.
\end{enumerate}
\end{thm}

\begin{proof}
Use the tree of binary strings whose ones are upward closed
under the restriction of $E$ to their length. Its branches are
precisely the characteristic functions of upward closed sets.
By Theorem~\ref{X:fullanalytic} these are the assignments in
$\mathcal F_B(X_E)$, and the two constant assignments are already
among them. Thus Corollary~\ref{X:unconditioned} gives the same
answer without restrictions on the models. If $iEj$ every such
assignment respects this implication. If $(i,j)\notin E$,
the upward closure of $\{i\}$ contains $i$ and omits $j$.
The tree map uses only finitely many entries of $E$ per node,
and the remaining transformation is computable with $K$. The
implications recover $E$, so this is a continuous injection.
It is an embedding since the space of quasiorders is a closed
subspace of $2^{\N\times\N}$ and hence compact.

For (ii), the relation saying that $b$ codes an upward closed set
is analytic. For each pair with $b(i)=1$ and $b(j)=0$ require
an analytic witness to $\neg(iE_zj)$. The countably many witnesses
can be coded by one real, using a fixed closed representation of
the complement of the relation. Apply the second assertion of
Theorem~\ref{X:fullanalytic} and the preceding argument.

For (iii), failure has a countable model witness. For hardness,
fix a binary sequence $b$ with $b(i)=1$ and $b(j)=0$. Send $T$
to the tree of strings $2u+b\res |u|$ for $u\in T$, taking
the sum coordinatewise. Its only possible parity sequence is
$b$, realized exactly when $T$ has a branch. By
Corollary~\ref{X:unconditioned}, the resulting parameter admits
a counterexample to the implication exactly in that case.
This reduces well-foundedness to the parameter set.
\end{proof}

\begin{ex}[One implication]
For the quasiorder generated by $0E1$ and the diagonal, the first
two bits can be $00,01,11$. The node $10$ is excluded at length
two. The assignment $01$ witnesses failure of $Q_1\to Q_0$.
The orders in these two formulas are unchanged if one reverses
the arrow by using the quasiorder generated by $1E0$ instead.
\end{ex}

\paperpartinline[IV]{Arithmetic and well-ordering consequences}
\section{First-order theories at rank two}\label{X:fo}
Write $\fo(T)$ for the first-order arithmetic consequences of $T$,
and distinguish first-order $\IS$ from $\IST$ with set parameters.
The ordinal by itself does not recover the first-order part.
We prove the following two results together.

\begin{thm}[The lower endpoint]\label{N:th:fo}

There is a primitive recursive presentation $L$ of $\Z\cdot\omega$,
provably linear in $\RCA$ and with an explicit descent, such that every
countable $M\models\IS$ has an expansion to a model of
$\WKL+P_L$ omitting its halting set. In particular
\[
  \fo(\RCA+P_L)=\fo(\WKL+P_L)=\fo(\IS).
\]
The ordinal dichotomy of Theorem~\ref{O:th:main} gives
$|\RCA+P_L|=\varepsilon_0$ for this same presentation.
\end{thm}

\begin{thm}[Arithmetic conditions at rank two]\label{X:four}
Uniformly for each first-order $\Sigma_4$ sentence $\delta$ in
prenex form with bounded matrix there is a primitive recursive
presentation $G_\delta$ of $\Z\cdot\omega$, provably linear in
$\RCA$ with an explicit descent, such that for $B=\RCA$ or $\WKL$,
\begin{align}
  \fo(B+P_{G_\delta})&=
       \mathrm{Th}(\IS+\delta)\cap\mathrm{Th}(\PA),\label{X:fourfo}\\
  \RCA+P_{G_\delta}&\vdash\delta\lor\ACA,\qquad
  \RCA+\COH\vdash P_{G_\delta}\leftrightarrow\ACA.
  \label{X:fourcoh}
\end{align}
Every countable model of $\IS+\delta$ has an expansion to
$\WKL+P_{G_\delta}$ omitting its halting set. The external
order type is the same for false and true $\delta$.
\end{thm}

For a true sentence provable in $\PA$, the intersection in
\eqref{X:fourfo} simplifies to $\mathrm{Th}(\IS+\delta)$.
Theorem~\ref{N:th:fo} is the case $\delta=\top$, padded with
dummy quantifiers. We reserve $L=G_\top$ for the proof of the next
result about identical standard comparisons.

\begin{proof}[Proof of Theorems~\ref{N:th:fo} and \ref{X:four}]
The construction assigns a separate block to each pair consisting
of a proposed outer witness and a proposed table. It is the
depth of a pivot, not the index of the table, which tests the
universal quantifier following that witness. If no witness works,
every block has a last permanent pivot. The same row algorithm
then works on all blocks without first finding any last pivot.

\heading{The order}
Use $\delta=\exists u\,\forall n\,\exists m\,\forall t\,
D(u,n,m,t)$ with $D$ bounded. Write $O$ for the halting set,
$O_t$ for its increasing finite approximation, and $W^O(u,n,m)$
for the test $\forall t\,D(u,n,m,t)$, decidable by one halting
query. With $b=\langle u,e\rangle$ put
\[
  G_\delta=\omega^*+\sum_{b\in\omega}B_b,\qquad
                   c(b,p)=2\langle b,p\rangle+1 .
\]
The even codes give the reverse summand. The odd code $c(b,p)$
names point $p$ of block $b$ in order of creation. Pairing and its
inverses are primitive recursive.

Use the stack and pairs of intervals in Lemma~\ref{R:lem:piv}.
Run each block in its own local time. At each visit to a last
pivot $p$ of depth $n$, replace the two pairs as before. Using
the current $O_t$ for at most $t$ steps search for both
\[
         \exists m\,W^O(u,n,m)
      \qquad\text{and}\qquad
         \Phi_e^O(n,c(b,p))\downarrow\ \in\{0,1\}.
\]
The search is a fixed deterministic oracle program, testing
successive $m$ and simulating the table query in parallel.
On success put the child on the side specified by the
\emph{opposite} of the returned table bit. Record all oracle
answers of both searches up to success. As before, cancel from
the first refuted link at the start of each stage. The root
has depth zero and the local code zero. Each visit creates at
least four points, even when one of the searches is unsuccessful.
Thus the comparison of any two given points has a primitive
recursive simulation bound. Linearity is verified on finite
histories in $\RCA$.

\heading{The upper model}

Let $M$ be any countable model of $\IS$. In this section $O$ means
$0'_M$ and all indices, stages and finite codes are interpreted in $M$.
Use the upper model $(M,\J)$ of all sets computable in $O$ on $M$,
with number parameters. It satisfies $\RCA$. Indeed the sets computable
on $M$ without the jump give a model of $\RCA+\IST$, since substituting
total computable predicates preserves the complexity of $\Sigma_2$
formulas. Apply Lemma~\ref{J:lem:models}. Equivalently, a finite oracle transcript
in $O$ is verified by supplying halting witnesses for the positive
answers and checking a universal condition on the negative answers.
The finite truth table on any bounded set of queries exists by
maximizing the number of verified positive answers. This translates
$\Sigma_1(O)$ induction into induction available in $M$.

\lead{Permanence.}
A pivot is permanent if it is never removed from the stack. Given its
creation record, removal at some later stage is a computably enumerable
event without an oracle, so permanence is decidable in $O$. A link made
at a permanent parent survives precisely when its negative answers
remain correct. Its positive answers are already correct. Two permanent
pivots are comparable in the stack because cancellation never reuses a
local point.

\heading{A working witness and a total table}
Suppose $M\models\delta$ with witness $u$. Fix any total binary
table in $\J$ and take an index $e$ for it, including its number
parameters. Work in block $b=\langle u,e\rangle$. Suppose $p$ is
permanent at depth $n$. The search for a witness $m$ terminates
and the table computation $\Phi_e^O(n,c(b,p))$ returns a bit.
The combined computation has a finite transcript.

There is a stage $t_0$ beyond its running time, the birth of $p$ and
all enumeration times for its positive answers. Such a bound exists
also for a nonstandard transcript, by bounded collection for halting
witnesses. All simulations of this computation from stage $t_0$ on
therefore return the true bit with a correct record.

If $p$ already has a permanent child we are done. Otherwise any child
still on the stack at $t_0$ is eventually removed. At removal the
permanent parent is served immediately, since no link up to it is
refuted. If $p$ is already last, it is served at once. In either
case it acquires a permanent child. The assertion that a permanent
pivot exists at depth $n$ is $\Sigma_1(O)$, with the creation record
as part of the witness. Induction in $(M,\J)$ now gives a permanent
pivot $p_n$ for every $n\in M$. This is the induction needed to
diagonalize against \emph{all} rows of the internal table.

\lead{Reading the missed cut.}
For a local point $x$, find a permanent nonroot pivot created strictly
after $x$'s stage of birth. This search in $O$ terminates because at
most one child is created per stage and the permanent depths are
unbounded in $M$. Declare $x$ to be in the cut if it lies below the
pivot found. At the birth of this pivot the chosen interval contains
no previously existing point in its interior. All later permanent
descendants lie inside that interval. Thus every later permanent choice
gives the same answer on $x$. To see downward closure, use a common
permanent pivot born after both points under comparison.

Extend this cut to $G_\delta$ by taking every earlier summand and no later
summand. The resulting set $I$ belongs to $\J$. Applying the test
for membership of $p_n$ with the permanent child $p_{n+1}$ gives
\[
        c(b,p_n)\in I
        \quad\Longleftrightarrow\quad
        \Phi_e^O(n,c(b,p_n))=0 .
\]
Indeed, output zero places the child to the right of $p_n$. Output
one places it to the left. Hence $I$ differs from row $n$ for every
$n\in M$. We have shown that no single table in $\J$ lists all the
initial segments of $G_\delta$ in $\J$. We did not need to classify the
blocks of partial programs inside $M$.

Use Theorem~\ref{J:th:real} with $X=\varnothing$, this upper
model and the single order $G_\delta$. Since this order is
computable, the realization satisfies $P_{G_\delta}$ by
Proposition~\ref{J:th:general}. It has the required numbers,
satisfies $\WKL$ and omits $O$.

\heading{When every witness fails}
Now work in the jump model $(M,\J)$ of an arbitrary model of
$\RCA+P_{G_\delta}$, using Lemma~\ref{J:lem:models}.
Assume $\neg\delta$. For each $b=\langle u,e\rangle$ choose
an $n$ for which no $m$ works. No permanent pivot at this depth
has a permanent child. The permanent depths in this block form
a nonempty initial segment bounded by $n$. Membership of a
depth is $\Sigma_1(O)$, so there is a greatest permanent depth
by induction in the upper model. Its pivot is visited unboundedly
often. An eventual absence of visits would leave an unrefuted
child, which would be permanent.

We give the internal listing argument since the last pivots of
all blocks need not be available as a sequence. Use the two rows
for every candidate pivot from Lemma~\ref{R:lem:piv}(ii).
On input $x$ a permanent candidate either has a permanent child
or is visited after $x$ was born. Both events can be searched
for in $O$. A nonpermanent candidate is recognized by $O$ and
gets default rows. For the last permanent pivot the two rows
separate the two sides at their respective shrinking gaps.

To see completeness inside the model, on either side of the
last pivot each point is eventually below a fresh pair or above
it. In the first case it has only a coded finite set of predecessors
on that side, and in the second only a coded finite set of
successors there. Indeed the witnessing visit bounds their
creation stages. A cut splitting that side which omits a point
of the first kind has a least omission, by finite search.
If it includes a point of the second kind it has a greatest
included point there. Otherwise its restriction is the row
of the gap. A cut stopping right at the pivot or between blocks
is given by endpoint or boundary data. A nonfull cut in the sum
which includes the reverse part has a first affected block by
$\Sigma_1$ minimization relative to the cut. Include all boundary
rows, both sorts of principal rows, and the trivial cuts, extending
block rows by the earlier summands. This yields a single table
in $\J$ using only $O$. Lemma~\ref{J:lem:necessary} gives $\ACA$.

\heading{With cohesiveness}
Even for arbitrary $\delta$, each cut in this upper model is
individually computable in $O$ with number parameters. Within
its first affected block, the case of bounded permanent depths
was just proved. Otherwise one can find a later permanent pivot
for any input by search in $O$. Its chosen gap determines the
side of the input, with all subsequent insertions inside the gap.
The same finite search argument gives exactly the principal
possibilities and this one further cut. The classification is
per block and requires no uniform decision of the two cases.
With $\COH$ the jump model satisfies $\WKL$ and totalizes the
universal partial binary function relative to $O$ as in
Corollary~\ref{J:cor:coh}. This supplies one table, even on
nonstandard numbers. Apply Lemma~\ref{J:lem:necessary} again.
Conversely $\ACA$ proves $P_{G_\delta}$ by the explicit even
descent and \cite[Proposition 3.4]{F}.

\heading{First-order consequences}
Each countable model of $\IS+\delta$ has the expansion just
constructed. Each countable model of $\PA$ can use its
arithmetically definable sets with parameters to satisfy $\ACA$.
These give inclusion from left to right in \eqref{X:fourfo} by
completeness. The other inclusion follows by cases on $\delta$,
since the base with $P_{G_\delta}$ already gives $\IST$ and
in the negative case gives $\ACA$.

\heading{External type}

Return to the standard numbers. If the permanent chain in a block
is infinite, each old point eventually lies outside a permanently
chosen interval, with all subsequent insertions inside it. Each such
step adds points on both outside sides of the retained gap. Thus the
block is $\omega+\omega^*$. If there is a last permanent pivot,
it is visited infinitely often, since every temporary child is eventually
cancelled. On either side of that pivot the nested endpoint pairs
exclude each old point at a later visit. All still later insertions
on that side are between those endpoints. Hence each side has type
$\omega+\omega^*$ and the block has type
$\omega+\Z+\omega^*$. In the whole sum each reverse segment joins
the following forward segment to form a copy of $\Z$. The optional
middle copies contribute additional such intervals. There are
$\omega$ of them in all. The finite-distance quotient has type
$\omega$, so the external rank is two. The initial even codes give
a descent. These facts verify the hypotheses of Theorem~\ref{O:th:main}.

\end{proof}

\lead{The opposite endpoint.}
For the usual presentation $H$ of $\Z\cdot\omega$ the first-order
part is $\mathrm{Th}(\PA)$. Indeed, a cut is full, starts omitting
points at the beginning of a block, or has a least omitted point.
In the last case one uses a point on each side inside the block
to bound a finite search. In all nonfull cases the first affected
block exists by $\Sigma^0_1$ minimization. This gives one computable
table, provably complete already in $\RCA$. Thus Theorem~\ref{J:th:criterion}
gives $P_H\to\ACA$. Conversely $\ACA$ proves $P_H$, since a descent
of words over a well-order would stabilize coordinatewise and give
an embedding of $H$ into that well-order, contrary to its explicit
descent. Finally every model of $\PA$ expands to $\ACA$ by taking
its arithmetically definable sets with parameters.

The two endpoints have the same external order type and the same
ordinal. The next construction keeps even the standard order relation
fixed. It illustrates how formal implication can still vary.

\subsection{First-order theories at an identical standard relation}

Take $L$ from Theorem~\ref{N:th:fo}. For a first-order $\Pi_1$ sentence
$\theta=\forall s\,R(s)$ with a bounded test, define $K_\theta$
as follows. Leave the even codes in reverse order before the odd
codes. Retain the odd codes $2j+1$ for which $\forall s\le j\,R(s)$
in their original $L$-order. Place all other odd codes afterwards
in increasing numerical order. Each comparison is primitive recursive.
The cuts between these parts need not be known to perform a comparison.
If $\theta$ is true, the standard relation on the numbers is precisely
$L$. Use programs for comparisons as the presentations in the
sentences $P_{K_\theta}$.

\begin{prop}[A switch on comparisons]\label{N:th:switch}

For either $B=\RCA$ or $B=\WKL$ we have
\begin{align}
  \RCA&\ \vdash\
    P_{K_\theta}\ \longleftrightarrow\
               P_L\land(\theta\lor\ACA), \label{N:eq:switch}\\
  \fo(B+P_{K_\theta})
    &=\mathrm{Th}(\IS+\theta)\cap\mathrm{Th}(\PA).
    \label{N:eq:fo}
\end{align}
In particular if $\PA\vdash\theta$, the first-order part is exactly
$\mathrm{Th}(\IS+\theta)$.

\end{prop}

\begin{proof}
When $\theta$ holds, the orders agree. Otherwise let $b$ be the
first failure. The order is $\omega^*+F+\omega$ with $F$ a coded
finite order of size $b$. Map $2j$ to $-j-1$, each retained odd code
to its zero-based rank in $F$, and each remaining $2j+1$ to $j$.
This is a coded embedding in $\Z$ even for nonstandard $b$. Thus
$P_{K_\theta}$ implies $P_{\Z}$ by Proposition~\ref{J:th:general}, and $P_{\Z}$
implies $\ACA$ by Theorem~\ref{J:th:criterion} using the table of integer
thresholds and the two trivial cuts. Conversely $\ACA$ proves both
$P_L$ and $P_{K_\theta}$ by the explicit even descent and stabilization
as above. This establishes \eqref{N:eq:switch}. Here $\ACA$ inside a
formula stands for existence of the jump of each set over $\RCA$.

Every countable model of $\IS+\theta$ expands to $B+P_{K_\theta}$
by Theorem~\ref{N:th:fo}. Every countable model of $\PA$ does so by
arithmetical definability. Completeness gives inclusion in the
intersection. In the converse direction a model of $B+P_{K_\theta}$
satisfies $\IS$ in its number sort. If $\theta$ holds use the first
theory in the intersection. Otherwise \eqref{N:eq:switch} gives
$\ACA$, so the number sort satisfies the second.
\end{proof}

\begin{ex}[Consistency of the fragment]\label{X:rho}

Set $\rho=\mathrm{Con}(\IS)$, using the usual proof predicate.
Then $\PA\vdash\rho$ by reflection for fixed fragments \cite[Theorems 8.2, 8.3 and 9.1]{Frie}.
G\"odel's second incompleteness theorem gives $\IS\nvdash\rho$.
Consequently $L$ and $K_\rho$ have the same standard comparisons,
but only the latter principle proves $\rho$ over either base.
Its first-order part $\mathrm{Th}(\IS+\rho)$ is still strictly
below $\mathrm{Th}(\PA)$, by finite axiomatizability of $\IS$
and nonfinite axiomatizability of $\PA$.

\end{ex}
\begin{thm}[Formal implication at rank two]\label{N:th:quasi}

For each computably enumerable quasiorder $\preceq$ on $\N$
there is a uniform family of primitive recursive programs $K_i$
computing the identical standard relation $L$ of type $\Z\cdot\omega$.
For either $B=\RCA$ or $B=\WKL$, put $T_i=B+P_{K_i}$. Then
\[
 i\preceq j
 \quad\Longleftrightarrow\quad T_i\vdash P_{K_j}
 \quad\Longleftrightarrow\quad \fo(T_j)\subseteq\fo(T_i).
\]
The last comparison can be restricted to $\Pi_1$ sentences.
All $T_i$ for a fixed base have the same $\omega$-models.

\end{thm}
\begin{proof}
Use Lemma~\ref{V:lem:sentences} in Appendix~\ref{X:appsignal}
with the consistent first-order theory $U=\IS+\neg\rho$ of
Example~\ref{X:rho}. Call the resulting sentences $\psi_i$.
No soundness assumption on $U$ is required.

Take $\theta_i=\rho\lor\psi_i$ in equivalent $\Pi_1$ form and
$K_i=K_{\theta_i}$. All $\theta_i$ are provable in $\PA$.
For $i\preceq j$, use $\IS\vdash\theta_i\to\theta_j$ and
\eqref{N:eq:switch} to obtain the formal implication, hence the inclusion.
Otherwise $\IS+\theta_i\nvdash\theta_j$, since a proof would give
$U\vdash\psi_i\to\psi_j$. Now \eqref{N:eq:fo} separates $T_j$ from
$T_i$ by $\theta_j$ itself. The assertion on $\omega$-models follows
from identity of the standard comparisons.
\end{proof}

\section{The conditional form for integer powers}\label{X:integer}
We pass from finite rank to arbitrary exponents. The list argument
now has a different use. If the exponent is well-ordered in the
jump model, the highest coordinate across a cut provides the
finite data needed to list it.

For a nonempty linear order $\beta$ let
\[
   H(\beta)=\Z^{(\beta)},\qquad R_\beta=P_{H(\beta)} .
\]
Elements of $H(\beta)$ are finitely supported integer functions
compared at the greatest differing coordinate. Use increasing
enumeration of valid numerical codes to obtain domain $\N$.
A point of $\beta$ yields an explicit descent by placing
successive negative integers there. In particular every
$R_\beta$ is provable in $\ACA$ by \cite[Proposition 3.4]{F}.

\begin{thm}[Conditional form]\label{V:th:power}
For every nonempty $\beta$, over $\RCA$,
\[
 \boxed{\quad R_\beta\quad\longleftrightarrow\quad
      \ST\ \land\ \big(\WO(2^\beta)\longrightarrow\ACA\big).\quad}
\]
\end{thm}

One implication in the theorem extends the finite-rank
phenomenon of \cite[Corollary 3.13 and Remark 3.14]{F}.
The converse explains why well-foundedness of the binary
power is the relevant condition. It also distinguishes two
notions of strength for the same, explicitly presented order.
We will prove the following results.

\begin{thm}[Translation]\label{V:th:translation}
For nonempty computable orders $\alpha,\beta$ provably presented
in $\RCA$, one has
\[
        \RCA+R_\alpha\vdash R_\beta
        \quad\Longleftrightarrow\quad
        \RCJ+\WO(\beta)\vdash\WO(\alpha).
\]
One may add $\WKL$ on the left. If one adds cohesiveness or
Ramsey's theorem for pairs on the left, use $\WKL$ on the
right as well. The equivalences hold also for consequence
in $\omega$-models.
\end{thm}

\begin{thm}[Conservation]\label{V:th:high}
Let $\mathcal D$ be any family of nonempty computable orders
provably presented in $\RCA$, each with a provable embedding
of the usual $\omega^\omega$ into it. Then
\[
  \WKL+\RT+\ST+\{R_\beta:\beta\in\mathcal D\}+\neg\ACA
\]
is $\Pi^1_1$-conservative over $\Base$. If one $\beta$ is an
actual well-order, this theory has no $\omega$-model.
\end{thm}

Theorem~\ref{V:th:high} will also apply to a transfinite
descending chain constructed in Appendix~\ref{X:appck}.
\subsection{The well-order seen by the jump model}
In a model $(M,\cS)$ of $\Base$ put $\J=\Jump(\cS)$. The upper model
satisfies $\RCA$ by Lemma~\ref{J:lem:models}. Recall that
$P_L$ rules out upper embeddings into lower well-orders and,
in the absence of comprehension, rules out an upper table of cuts.
These are Proposition~\ref{J:th:general} and
Lemma~\ref{J:lem:necessary}, respectively.

\begin{lem}\label{V:lem:equiv}
In a model of $\RCA+\ST$, for every coded order $\beta$,
\[
       (M,\cS)\models\WO(2^\beta)
           \quad\Longleftrightarrow\quad
       (M,\J)\models\WO(\beta).
\]
If the two conditions fail, the jump model has a copy of
$\Q$ in $2^\beta$.
\end{lem}
\begin{proof}
A descent $(b_i)$ in $\beta$ in the jump model embeds the
order of nonempty finite subsets of $\N$ compared at the
least differing index into $2^\beta$, via $F\mapsto\{b_i:i\in F\}$.
The domain is the order of the dyadics in $(0,1)$, isomorphic
to $\Q$ by finite back-and-forth. A well-order $2^\beta$ in the lower model would now contradict
$P_{\Q}$ by Proposition~\ref{J:th:general}.

Conversely, let $(w_j)$ be a coded descent in $2^\beta$ in
the original model, each word listing exponents in decreasing
order. In the jump model, using the jump of the data, start
with $(j,i)=(0,0)$. If some $k>j$ has a defined entry at $i$
strictly below $w_j(i)$, take the least such $k$ and move to
$(k,i)$. Otherwise move to $(j,i+1)$. Every later word agrees
in the entries before $i$. In the second case the entry at
$i$ is fixed on the tail, since no word can end at the common
prefix and have a smaller successor with that prefix. Thus
the next entry exists in the current word. Both moves strictly
decrease the exponent read. Induction on the finite record
establishes the common-prefix assertion by $\Pi^0_1$ induction
and existence of every finite record by $\Sigma^0_1$ induction
in the jump model. This is the descent extraction of
\cite[Theorem 3.1]{MM}.
\end{proof}

\begin{prop}[A conditional reversal]\label{O:prop:conditional}
Over $\RCA$, for a coded linear order $\beta$,
\[
            P_L+\WO(2^\beta)+\Emb(L,\Z^{(\beta)})
                   \quad\Longrightarrow\quad\ACA .
\]
\end{prop}
\begin{proof}

In a model of the hypotheses use $P_L$ to obtain $\ST$.
Then $\beta$ is a well-order of the jump model by
Lemma~\ref{V:lem:equiv}. The limit embedding is an actual
embedding there. Lemma~\ref{O:lem:threshold} gives a table and
Lemma~\ref{J:lem:necessary} yields the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{V:th:power}]

If $R_\beta$ holds we have $\ST$. Under $\WO(2^\beta)$
use Proposition~\ref{O:prop:conditional} with the identity
embedding.

Conversely $\ACA$ suffices by the displayed descent in
$H(\beta)$. If $\ST$ holds and $\WO(2^\beta)$ fails, the
jump model has a copy of $\Q$ in $2^\beta$, hence in
$H(\beta)$ by the inclusion of binary coefficients. An
embedding of $H(\beta)$ in an original well-order in the
jump model would contradict $P_{\Q}$ by composition. This
gives $R_\beta$.
\end{proof}

More generally the same formula holds for any presented
ill-founded $L$ with a coded descent, a limit embedding of
$2^\beta$ into $L$, and a limit embedding of $L$ into
$H(\beta)$. For the forward direction pull the finite
thresholds back along the latter embedding. For the reverse
direction use the former embedding in the jump model.
In particular, for a genuine nonempty well-order $\beta$
every $\omega$-model of $R_\beta$ satisfies $\ACA$.

\section{Translation of consequences}\label{V:sec:trans}

For clarity we record the rational instance of
Theorems~\ref{J:th:real} and \ref{J:th:ram}. The cut hypothesis
holds by Lemma~\ref{X:diagonal}. Let
$(M,\J)$ be a countable model of $\RCA$ containing $X'$.
There is $\cS$ with jump model $\J$, containing $X$, omitting
$X'$ and satisfying $\WKL+\ST$. If $(M,\J)\models\WKL$ we
may require $\RT$ in $\cS$ as well. Conversely, cohesiveness
in $\cS$ gives weak K\"onig's lemma in $\J$ by
\cite[Theorem 3]{Bel}, and $\RT$ implies cohesiveness.

For a finite propositional formula $\Phi$ in predicates
$R_{\beta_i}$ let $\Phi^\dagger$ replace every such predicate
by $\neg\WO(\beta_i)$ and keep the Boolean operations.
We allow arithmetical subformulas with retained parameters
unchanged. Let $B=\RCA$ for $H$ empty, and $B=\WKL$ for
$H=\COH$ or $H=\RT$.

\begin{prop}[Boolean translation]\label{V:prop:bool}
Suppose $\theta(X)$ is arithmetical. For fixed computable
orders $\beta_i$ as in Theorem~\ref{V:th:translation},
\begin{align*}
 \RCA+H+\ST+\neg\ACA &\ \vdash\
             \forall X\,(\theta(X)\to\Phi(X))\\
 &\quad\Longleftrightarrow\
 B\ \vdash\ \forall X\,((\exists X'\land\theta(X))
                                         \to\Phi^\dagger(X)).
\end{align*}
We can add $\WKL$ on the left. There is also an
$\omega$-model version.
\end{prop}
\begin{proof}
In any countermodel on the left, its jump model contains the
jump of the witness $X$. By Theorem~\ref{V:th:power} and
Lemma~\ref{V:lem:equiv}, each $R_{\beta_i}$ has the truth value
of $\neg\WO(\beta_i)$ in that jump model. Arithmetic formulas
in $X$ agree. Conversely use the inversion just described on
a countable countermodel on the right, retaining the witness
and omitting its jump. The same translation of individual
truth values applies. Countable countermodels suffice by
two-sorted completeness, and for $\omega$-models by elementary
substructures with all numerals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{V:th:translation}]
A counterexample to the implication on the left automatically
satisfies $\ST$ and fails $\ACA$. In Proposition~\ref{V:prop:bool}
take $\Phi$ to be $R_\alpha\to R_\beta$ and use a dummy
parameter. Existence of some jump is equivalent here to
existence of $0'$. Contraposition on the right gives the result.
\end{proof}

\section{Adjoining a descent without losing induction}
\label{V:sec:forcing}

We use the conventional polynomials in $\omega$ of finite
degree, ordered at the greatest difference. In a nonstandard
model a polynomial may have nonstandard degree. All inequalities
below are finite comparisons in the model.

\begin{lem}[Intervals of nonstandard exponent]\label{V:lem:force}
Every countable nonstandard model of $\RCA$ can be extended
on the same numbers to a model of $\RCA+\neg\WO(\omega^\omega)$.
If the original sets are all computable from one top set in the model, one may also require $\WKL$ in the extension.
\end{lem}
\begin{proof}
Let $(M,\mathcal U)$ be the given model. A condition consists
of a nonempty finite descending stem $\sigma$ of polynomials,
a floor $a$ and a nonstandard number $h$ with
\[
                        a+\omega^h\le\operatorname{last}(\sigma).
\]
Extension lengthens the stem, possibly leaving it unchanged,
and raises or retains the floor. All terms must stay strictly
above the new floor. The height $h$ witnesses the available
interval and can decrease. Start with one term $\omega^h$ and
floor zero. Arbitrary lengths in $M$ can be reached. For any
$m$ one may append
\[
   a+\omega^{h-1}+m,\ \ldots,\ a+\omega^{h-1}+1,\
                                  a+\omega^{h-1}
\]
and retain height $h-1$. The computations on these codes are
primitive recursive.

We force least numbers for $\Sigma^0_1$ formulas with the graph
of the union as a new oracle and all old parameters allowed.
For a fixed formula $\varphi(x)$ and current stem, let
$E(x,t)$ say that some finite descending extension of the stem
ending at or above $t$ certifies $\varphi(x)$. The unchanged
stem is permitted. Certification includes the existential
witness and a finite computation settling the bounded matrix,
all queries to the graph lying in the part fixed by the
extension. This is a $\Sigma^0_1$ predicate in the old model.
No height restriction is placed on the trial extensions.
It is downward closed in the threshold $t$.

Put $k=h-1$ and $t_j=a+\omega^k\cdot j$ for $j\ge1$.
If there is no $x$ with $E(x,t_1)$, raise the floor to
$t_1$ and retain height $k$. No continuation can witness
$\varphi$. Otherwise fix $x_0$ with $E(x_0,t_1)$.
Consider instead, for $0\le j\le x_0+1$, the thresholds
\[
              u_j=a+\omega^{k-1}\cdot j .
\]
They are all below $t_1$. For each of them there is a least
$x\le x_0$ satisfying $E(x,u_j)$. The whole finite table
of answers for $x\le x_0$ and $j\le x_0+1$ exists in $M$.
Indeed, maximize the number of positive entries verified
by any stage using $\Sigma^0_1$ induction. At a maximizing
stage all true entries are present.

These minima are nondecreasing and have only $x_0+1$ possible
values. Hence two adjacent ones are equal, at $u_j,u_{j+1}$
say, with value $x_*$. Take the stem witnessing
$E(x_*,u_{j+1})$, put the new floor at $u_j$, and keep
height $k-1$. This is a condition because
$u_j+\omega^{k-1}=u_{j+1}$. It certifies $\varphi(x_*)$.
No later extension can witness a smaller value, as such an
extension would also witness the old $E(x,u_j)$. In the case
$j=0$ the lower threshold is the old floor and the selected
upper threshold still lies strictly above it.

Interleave these requirements for all formulas and all
parameters with the length requirements. The construction is
external and countable. At every standard stage the remaining
height is nonstandard. Every bounded part of the resulting
graph is coded by a sufficiently long stem. A true existential
statement with bounded matrix has a certificate on some stem,
since all its queries have a bound determined by the matrix
and the witnesses. Thus all least-number decisions are valid.
Closing under recursive comprehension with the new graph and
finitely many old sets preserves $\Sigma^0_1$ induction by
substitution of computations. This gives the claimed extension.

If the original model had a top set, the join of that top and
the new graph is a top for the extension just constructed.
Apply the binary-tree part of \cite[Lemma 7.1]{I} repeatedly,
scheduling trees from all earlier stages. In that lemma the
finite jump decisions, made by lexicographically maximizing
feasible histories, preserve $\Sigma^0_1$ induction without
a stronger bounding hypothesis. The union gives $\WKL$ and
retains the descent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{V:th:high}]
Take a countable countermodel of $\Base$ to a universal set
sentence and retain a real $X$ coding its witnesses. By
compactness we can arrange nonstandard numbers, taking an
elementary extension if necessary. Its jump model satisfies
$\RCA$ and contains $X'$. Restrict to the sets computable
from $X'$ and apply Lemma~\ref{V:lem:force}, with $\WKL$ in
the resulting upper model. That model contains a descent
in every indicated $\beta$, by the given embeddings. Use
rational jump inversion retaining $X$, omitting $X'$, and
requiring both $\WKL$ and $\RT$ in the lower model. Every
$R_\beta$ holds there by Theorem~\ref{V:th:power} and
Lemma~\ref{V:lem:equiv}. The original arithmetic counterexample
persists. For the last claim an actual well-order is a
well-order in every jump model on the standard numbers.
\end{proof}

The proof allows the same additional first-order axioms on both
sides, since the elementary extension preserves them and the
remaining operations do not change the numbers. It also shows
that $\WKL+\RT+\ST+\neg\ACA+\neg\WO(2^{\omega^\omega})$
is $\Pi^1_1$-conservative over $\Base$. The ordinal of
$2^{\omega^\omega}$ is $\omega^{\omega^\omega}$.

\section{How a presentation can impose an arithmetic condition}
\label{V:sec:programs}

An index for an order specifies a formula in second-order
arithmetic. Equality of two computed relations in the standard
structure need not give provable equality of the formulas.
We first show how much arithmetic information a single
presentation can carry. Put $\gamma=\omega^\omega$ in the
usual notation and $P=R_\gamma$. The next construction always
provides a computable descent with a proof of correctness in
$\RCA$.

\begin{thm}[Arithmetic conditions]\label{V:th:arithmetic}
For each first-order $\Pi^0_3$ sentence $\varphi$, uniformly in
its code, there is a computable order $L_\varphi$ provably
presented in $\RCA$ such that
\[
       \RCA\vdash
       P_{L_\varphi}\ \longleftrightarrow\
                         P\ \land\ (\varphi\lor\ACA).
\]
For true $\varphi$ all the presentations have type
$\omega^*+\omega^{\omega^\omega}+\omega^2$. For any
$\Pi^1_1$ sentence $\psi$ we have
\begin{align*}
 \RCA+P_{L_\varphi}\vdash\psi
    \quad\Longleftrightarrow\quad
      (\Base+\varphi\vdash\psi)\text{ and }(\ACA\vdash\psi).
\end{align*}
The same holds with $\WKL+\RT$ on the left.
\end{thm}

\begin{proof}
Write $\varphi$ as $\forall n\exists m\forall t\,R(n,m,t)$
with a bounded test, using finite computation codes if needed.
In a model of $\Base$ use its jump model. For each numerical
code $j$ of a point of $2^\gamma$ admit this point if there
is a tuple of witnesses for the requirements at $n<j$.
Represent an admitted point by $j$ together with the least
code of such a tuple. Testing a specified tuple is universal
with a bounded matrix. Thus testing a represented point,
including minimality, is decidable with $0'$. Order the
admitted points by their values in $2^\gamma$ and append
an explicit $\omega$ to obtain $D$. It has a presentation on
the numbers by enumeration of the valid tagged codes.
If $\varphi$ holds, $\Sigma^0_2$ bounding and finite coding
give witnesses for each initial segment. Equivalently, the
jump model sees totality of the searches for the witnesses
using $0'$ and uses $\Sigma^0_1$ induction for the tuples.
Thus $D$ is a copy of $2^\gamma+\omega$ in the jump model.
If $\varphi$ fails at $n_*$, only codes $j\le n_*$ can be
admitted. The represented points in this case form a finite
set in the jump model, by bounded $\Sigma^0_1$ comprehension
there for the existence of the least tuple.

Apply the tracking construction of Lemma~\ref{R:lem:invert} to
the $0'$-computable prescription for $D$. This gives a
computable $C$ whose projection onto $1+D$ and section belong
to the jump model. Each fibre has a first point and order
type $\omega$. Use
\[
                          L_\varphi=\omega^*+C.
\]
We provide some formal details about the tracking step, since
we use it on possibly nonstandard numbers. Approximate the
orders on the first $s$ labels by bounded stage simulations.
Use the longest initial diagram giving a linear order, filling
unused labels in numerical order. Keep the representatives of
the longest initial segment unchanged since the previous
stage and deactivate the others, without deleting their points.
Insert fresh representatives in increasing label order at the
right end of their required gaps, just before the active upper
neighbour if present. A permanent bottom representative is
always present. Add a new inactive point at the right end of
each gap following an active point. This is primitive recursive
on finite records and yields an infinite linear order irrespective
of convergence.

In $\Base$ each fixed initial diagram stabilizes by bounding,
so the permanent representatives exist and are ordered as
$1+D$. Permanence is a $\Pi^0_1$ test at creation. For an
inactive point $x$, take the greatest permanent representative
below $x$ among those active at deactivation, or creation if
born inactive. It remains the greatest one below $x$. Indeed,
an insertion below $x$ requires an active upper neighbour
below $x$. If that neighbour is temporary, the new representative
has larger label and is removed from the active list no later
than its neighbour. Induction on the finite insertion records
gives the claim. The transient active points between the
chosen representative and $x$ disappear by a common stage,
as do all their active dependents, by bounding their
deactivations. No further point can then enter the interval.
Consequently every initial interval of the fibre is finite,
and each subsequent stage adds a point to the fibre of a
permanent representative. These verifications also give the
projection and section using $0'$.

Suppose first that $\varphi$ fails or the jump model sees
$\gamma$ as a well-order. In either case it lists the cuts
of $D$. The only nontrivial case is $2^\gamma$, for which
we restrict the finite thresholds for $H(\gamma)$. Initial
segments of the explicit $\omega$ are listed separately.
The jump model then lists the cuts of $L_\varphi$. A cut
splitting a fibre properly is given by the least excluded
point in the fibre, and a union of whole fibres is obtained
by pulling back a cut of $1+D$ using the projection. The
section tests which fibres are present. The initial reverse
summand has explicit cuts. Thus $P_{L_\varphi}$ entails
$\ACA$ in this case. If instead $\varphi$ holds and the
jump model has a descent in $\gamma$, the section embeds
$2^\gamma$ and hence $\Q$ in $L_\varphi$ in that model.
Under $\ST$ this gives $P_{L_\varphi}$ by composition.

Both sides of the claimed equivalence imply $\ST$, hence
$\Base$, and $\ACA$ proves $P_{L_\varphi}$ using the
explicit reverse summand. The cases just proved, together
with Theorem~\ref{V:th:power} and Lemma~\ref{V:lem:equiv}, give
the equivalence over $\RCA$. In the standard case with true
$\varphi$ the type is
$\omega^*+\omega\cdot(1+2^\gamma+\omega)$, as stated.

Finally $\ACA$ proves the principle, and the branch with
$\neg\ACA$ and $\varphi$ is $\Pi^1_1$-conservative over
$\Base+\varphi$ by Theorem~\ref{V:th:high} and its first-order
extension. This gives necessity of both proofs of $\psi$.
For sufficiency split on $\ACA$ and use the equivalence.
\end{proof}

For Appendix~\ref{X:appsignal} we only need true $\Pi^0_1$ sentences.
Here one can work with an even simpler presentation. For a
bounded predicate $S$ and $\varphi=\forall t\,S(t)$ put
\[
     K_\varphi=\omega^*+
          \big(2^\gamma\res\{j:\forall t<j\, S(t)\}\big)+\omega .
\]
The restriction uses numerical codes. Use a fixed tagging of
the three summands, with the same numerical coding for each
program. When $\varphi$ is true these programs all give
\emph{the identical relation}. When it fails, the middle is
bounded and provably finite. The same list argument, now
without tracking, gives
\begin{equation}\label{V:eq:simple}
       \RCA\vdash
       P_{K_\varphi}\ \longleftrightarrow\
                        P\ \land\ (\varphi\lor\ACA).
\end{equation}
For an explicit partial machine test use a bounded simulation
through $j$ in place of the first $j$ individual tests, with
a witness to failure permanently recorded once seen. This
retains primitive recursive uniformity.

\paperpartinline[V]{Ordinal bounds}
\section{Two possible ordinals}\label{X:ordinals}
We use the rank $h$ and the ordinal $|T|$ of
Section~\ref{X:conventions}. The ordinal is computed from all
provable well-ordering assertions, so a change of presentation
can affect the individual assertions even when the supremum is
unchanged.

\begin{thm}[Ordinal dichotomy]\label{O:th:main}
Let $L$ be an ill-founded computable linear order on $\N$ whose
presentation is provably total and linearly ordered in $\RCA$.
Then
\[
 \boxed{\quad
     |\RCA+P_L|=
       \begin{cases}
           \varepsilon_0,&h(L)<\omega^\omega,\\[2pt]
           \omega^{\omega^\omega},&h(L)\ge\omega^\omega .
       \end{cases}\quad}
\]
The lower line includes all nonscattered orders. No descent
in $L$ need be provable in the base.
\end{thm}

For example, the rational order has the second value. Every
computable copy of $\Z\cdot\omega$ in the scope of the theorem
has the first value, even when its principle fails to imply
arithmetical comprehension. Such examples are constructed in
Section~\ref{R:sec:two}. Thus two orders of the same type can give incomparable
principles of the same ordinal. In the opposite direction,
scattered orders can already have the smaller ordinal. The
first discontinuity in Theorem~\ref{O:th:main} occurs at the
actual order $\Z^{(\omega^\omega)}$.

An ordinal computation with added well-orders distinguishes
further principles. For $1\le\tau<\varepsilon_0$ set
\[
 r_\tau=\omega^{\omega^\tau},\qquad
 q_\tau=\omega^{r_\tau},\qquad
 \mathcal B_\tau=\RCA+
       \{\WO(\omega^\gamma):\gamma<r_\tau\}.
\]
The last expression denotes a collection of sentences for
standard ordinal terms, with no universal quantifier over codes.
Use ordinary Cantor terms below $\varepsilon_0$, with primitive
recursive comparisons. For a fixed term $\gamma$, the order
$\omega^\gamma$ can equivalently be coded as finite-support natural
coefficients on the terms below $\gamma$, ordered by the last
difference. These are provably linear irrespective of the
well-foundedness assertions.

\begin{thm}[Higher thresholds]\label{O:th:higher}
For the same $L$ and each $1\le\tau<\varepsilon_0$,
\[
   |\mathcal B_\tau+P_L|=
       \begin{cases}
          \varepsilon_0,& h(L)<r_\tau,\\
          q_\tau,&h(L)\ge r_\tau .
       \end{cases}
\]
More generally, on adding any nonempty family of such principles
the first case holds if one member has rank below $r_\tau$,
and the second holds otherwise.
\end{thm}

\begin{cor}[A long descending chain]\label{O:cor:chain}
Let $L_\tau$ be the standard presentation of
$\Z^{(r_\tau)}$. For $1\le\sigma<\tau<\varepsilon_0$ one has,
in increasing order of strength over $\RCA$,
\[
         \ST\ <\ P_{L_\tau}\ <\ P_{L_\sigma}\ <\ \ACA .
\]
All the middle theories have ordinal $\omega^{\omega^\omega}$
over $\RCA$. The sequence has length $\varepsilon_0$.
\end{cor}

Section~\ref{O:sec:application} proves the corollary. Its strict
comparisons between high ranks concern provability. In fact
Theorem~\ref{V:th:power} shows why the corresponding principles
agree in all $\omega$-models.

\sect{The two inputs}
We use the iteration theorem of Buriola, Cozzi, Dammrau and
Freund \cite[Theorem 4.8]{BCDF}. It converts the upper bound
into estimates on order types of finite iterates. For the lower
bound we use Proposition~\ref{O:prop:conditional}.
Section~\ref{O:sec:jump} removes the need to have its embedding
available in the model.
Section~\ref{O:sec:relative} treats arbitrary backgrounds of
well-ordering principles. Section~\ref{O:sec:all} gives a second upper
bound argument for all sound backgrounds. The two main ingredients are the rank comparison
in Lemma~\ref{O:lem:compare} and the passage from external embeddings
to provably well-founded orders in Lemma~\ref{O:lem:kb}.

\section{Condensation and the tree of embeddings}\label{O:sec:cond}

For this section work in ordinary set theory. Define convex
equivalence relations $E_\xi^B$ on a countable order $B$ as
follows. At zero take equality. At a successor $x\,E_{\xi+1}^B\,y$
means that the closed interval from $x$ to $y$ meets only
finitely many $E_\xi^B$-classes. At a limit take the union
of the earlier relations. Convexity, transitivity and increase
with $\xi$ follow by induction, using the union of two finite
intervals at the successor step.

\begin{lem}\label{O:lem:condensation}
For a countable ordinal $\xi$, $E_\xi^B$ is universal on $B$
if and only if $B$ embeds into $\Z^{(\xi)}$. Moreover
$h(\Z^{(\xi)})=\xi$.
\end{lem}
\begin{proof}
For points in a suborder of $\Z^{(\xi)}$, agreement at all
coordinates at least $\eta$ implies $E_\eta$ for $\eta\le\xi$.
At a successor only finitely many integer values at the new
coordinate occur between the points. At a limit use finite
support. This proves one direction. For the full power the
converse holds as well. At a successor, two distinct tails
on coordinates above $\eta$ leave infinitely many
$E_\eta$-classes between the points, by increasing the
coordinate $\eta$ of the lower point through arbitrarily
many values. At a limit use the union definition. This
also proves the rank assertion.

For the other direction use induction. A singleton requires
no coordinates. At a successor the quotient by $E_\eta$
has finite intervals and hence embeds in $\Z$, by counting
distances from a fixed point. Each class embeds in
$\Z^{(\eta)}$ by induction. Combine the embeddings with the
quotient coordinate. Here the relations on a convex suborder
are precisely the restrictions of the ambient relations, as
is seen from the interval definition.

At a nonzero limit $\xi$ choose a strictly increasing cofinal
sequence $\eta_n<\xi$. Fix $b\in B$, ignoring the empty case.
The classes of $b$ at $\eta_n$ exhaust $B$. Embed the first
class using its lower coordinates. For $n>0$ the two new
pieces of the class at $\eta_n$, to the left and right of
the preceding class, embed in $\Z^{(\eta_n)}$. Give them
respectively the additional values $-1$ and $1$ at coordinate
$\eta_n$. Put zeros elsewhere. Later layers surround the
earlier ones, as required.
\end{proof}

Let $T(L,A)$ be the tree of the words defining $D_L(A)$,
including the empty word. If $L$ is ill-founded and $A$ is a
well-order this tree has no infinite path, since a path gives
an embedding. Write $d(u)$ for its tree rank, with
\[
                   d(u)=\sup_{v\text{ child of }u}(d(v)+1).
\]
We will repeatedly use the following elementary estimate.
If all extensions at a prescribed depth $k$ above $u$ have
rank at most $\theta$, then $d(u)\le\theta+k$, by induction
on $k$. This includes the case where some branches end early.

\begin{lem}[Comparing a pair]\label{O:lem:compare}
Suppose $a,b$ lie in the domain of $u\in T(L,A)$ and
\[
      \neg(a\,E_\xi^L\, b), \qquad
                u(a)\,E_\xi^A\,u(b).
\]
Then $d(u)<\omega\cdot(\xi+1)$.
\end{lem}
\begin{proof}
At zero the hypotheses contradict injectivity. At a limit,
one earlier stage already identifies the images and still
separates the original points, so induction applies.
Let $\xi=\eta+1$. Say the image interval meets $m$ classes
at stage $\eta$. In the domain interval choose $m+1$ points
in distinct $E_\eta^L$-classes. Fix a finite depth at which
all these points must have been assigned images. Each extension
to that depth maps two of the points into a common
$E_\eta^A$-class. The pair may depend on the extension.
By induction the ranks there are below
$\omega\cdot(\eta+1)$. Moving back finitely many levels gives
rank strictly below $\omega\cdot(\eta+2)$.
\end{proof}

\begin{cor}\label{O:cor:height}
If $h(L)\ge r_\tau$ and $\alpha<q_\tau$ is an ordinal,
then the root of $T(L,\alpha)$ has rank below $r_\tau$.
\end{cor}
\begin{proof}
Choose $\xi<r_\tau$ with $\alpha<\omega^\xi$.
Cantor coefficients embed $\alpha$ in $\Z^{(\xi)}$.
By Lemma~\ref{O:lem:condensation} some pair in $L$ is separated
at stage $\xi$, whereas every target pair has coalesced.
At the first length containing that domain pair use
Lemma~\ref{O:lem:compare}, and add a finite number of steps
to return to the root. The result is below $r_\tau$ since
$r_\tau$ is closed under addition and multiplication of
smaller ordinals. Indeed $\omega^\tau$ is additively
indecomposable and is a limit for $\tau\ge1$.
\end{proof}

\begin{lem}[A bound without the rank hypothesis]\label{O:lem:any}
For any ill-founded $L$ and any $\alpha<\varepsilon_0$,
the root rank of $T(L,\alpha)$ is below $\varepsilon_0$.
\end{lem}
\begin{proof}
Fix an actual descending sequence $a_0>_L a_1>_L\cdots$.
For any node $u$ containing $a_i$ with image $y$, we have
$d(u)<\omega\cdot(y+1)$. Prove this by induction on $y$,
simultaneously for all $i,u$. At a fixed later depth containing
$a_{i+1}$, every extension has assigned it some $z<y$.
All the ranks there are bounded by $\omega\cdot y$.
Adding a finite depth gives the desired bound, also when
there are no extensions. Use the same estimate from the
first depth containing $a_0$ back to the root to get a
bound $\omega\cdot\alpha+k$ for finite $k$.
\end{proof}

\section{Bounding the iterates}\label{O:sec:upper}

\begin{lem}\label{O:lem:lex}
Let $A$ have ordinal type $\alpha$ and let $u$ have tree rank
$d$. The lexicographic order on the extensions of $u$,
including $u$, has type at most $(2+\alpha)^{d+1}$.
Consequently
\begin{align*}
 \alpha<\varepsilon_0&\ \Longrightarrow\
                 D_L(\alpha)<\varepsilon_0,\\
 h(L)\ge r_\tau,\quad\alpha<q_\tau
       &\ \Longrightarrow\ D_L(\alpha)<q_\tau .
\end{align*}
We identify a well-order with its type in these inequalities.
\end{lem}
\begin{proof}
The lexicographic order consists of a first point followed
by the orders at the children, in the order of the possible
next images. The children therefore have index type at most
$\alpha$. By induction their individual types are at most
$(2+\alpha)^d$. The total is at most
\[
  1+(2+\alpha)^d\cdot\alpha
     \ \le\ (2+\alpha)^d\cdot(1+\alpha)
     \ \le\ (2+\alpha)^{d+1}.
\]
This proves well-foundedness at the same time. The first
implication follows from Lemma~\ref{O:lem:any} and closure
below $\varepsilon_0$. For the second use
Corollary~\ref{O:cor:height}. Bound $2+\alpha$ by
$\omega^\eta$ for some $\eta<r_\tau$. The exponent
$\eta\cdot(d+1)$ is still below $r_\tau$ by multiplicative
closure. Hence the displayed bound is below $q_\tau$.
\end{proof}

We use the following result of Buriola, Cozzi, Dammrau and
Freund \cite[Theorem 4.8]{BCDF}. If $E$ is a computable
dilator provably a predilator in $\RCA$, assume that for
some $i$ the base proves $\omega\hookrightarrow E^i(0)$,
and for each $i$ there is $j$ such that the base proves
$E^i(0)^2\hookrightarrow E^j(0)$. Then
\[
        |\RCA+\Dil(E)|=\sup_{n<\omega} E^n(0).
\]
Here $E^n$ means functor iteration. The square is an ordinary
lexicographic product. The theorem does not require the ordinal
function of $E$ to be normal.

\begin{prop}\label{O:prop:upper}
For a finite family $L_1,\ldots,L_m$ as in
Theorem~\ref{O:th:main} and a primitive recursive well-order
$\kappa<\varepsilon_0$ provably linear in the base, one has
\[
        \big|\RCA+\WO(\kappa)+P_{L_1}+\cdots+P_{L_m}\big|
                      \ \le\ \varepsilon_0.
\]
If also $\kappa<q_\tau$ and all $h(L_i)\ge r_\tau$, the
upper bound improves to $q_\tau$.
\end{prop}
\begin{proof}
A direct application of the iteration theorem to $D_L$ would
miss an important hypothesis. Its finite inputs are finite
and so are all its iterates starting at zero. Instead set
\[
       E(A)=\omega+\kappa+A^2+
                        \sum_{i=1}^{m}D_{L_i}(A).
\]
This is a computable predilator provably so in $\RCA$.
The first summands have empty support, a pair is supported
by its entries, and a word by its range. Applying embeddings
entrywise gives functoriality, monotonicity and the support
condition. Lemma~\ref{O:lem:lex} gives preservation of genuine
well-orders. The two required embeddings are now given by
the first summand at the first iterate and the square summand
at each following iterate. They are available in the base
with $j=i+1$.

Over $\RCA$, $\Dil(E)$ is equivalent to the axioms displayed
in the proposition. One direction uses the individual
summands, testing the constant at the empty order. For the
other, finite sums and binary products of well-orders are
well-ordered, by stabilization of the summand or the major
coordinate in any proposed descent. By Lemma~\ref{O:lem:lex}
each iterate stays below the asserted bound. Both bounds
are closed under finite sums and products of smaller ordinals.
Now apply the iteration theorem.
\end{proof}

A proof using any set of the additional well-order axioms in
$\mathcal B_\tau$ uses just finitely many of them. Their sum
is a permissible $\kappa<q_\tau$. This explains the choice of
a scheme of standard instances in Theorem~\ref{O:th:higher}.

\section{Using an embedding which is absent from the model}
\label{O:sec:jump}

Proposition~\ref{O:prop:conditional} uses a limit embedding
to reach comprehension. A bound on the external rank supplies
only an actual embedding in the surrounding universe.

The remaining step is to remove the embedding from the
hypotheses of an ordinal lower bound. We supply the argument
since the absence of an internal embedding can genuinely
change the reverse-mathematical strength of $P_L$.

\begin{lem}[Synchronized trees]\label{O:lem:kb}
Let $K$ be a primitive recursive presentation, and suppose an
extension $T$ of $\RCA+\ISI$ proves
$\Emb(L,K)\to\ACA$. If $L$ embeds in $K$ externally, then
for each primitive recursive well-order $a$ whose
well-foundedness is provable in $\ACA$ there is a primitive
recursive order $B_a$ of type at least $\operatorname{otp}(a)$
such that $T\vdash\WO(B_a)$.
\end{lem}
\begin{proof}
Take the tree of pairs of equal-length words. The first is a
finite embedding $L\res n\to K$, and the second a descent of
length $n$ in $a$. Use the usual Kleene--Brouwer order on the
tree with extensions smaller, comparing distinct entries by
their numerical codes. This is $B_a$. If the comparison
program for $L$ is only provably total, include at position
$i$ a time bound witnessing all its calculations on
$\{0,\ldots,i\}^2$. Check these bounds by finite simulation.
This makes the tree primitive recursive. The analogous convention
for domain tests is harmless. Standard codings give a primitive
recursive order on a primitive recursive domain.

Externally the tree is well-founded because of its second
projection. Using a fixed actual embedding and actual computation
records exhibits the full tree of descents in $a$ as a subtree,
preserving strict extension. That tree has root rank
$\operatorname{otp}(a)$, by induction on its last entries.
The position of a node in the Kleene--Brouwer order bounds
its tree rank from above, since all its children precede it.
This proves the type bound. No computability of the external
embedding is used.

Inside $T$, suppose there is a coded descent in $B_a$.
For each $k$ a tail has length at least $k$ and agrees on
its first $k$ entries. This is a $\Sigma^0_2$ induction.
Once the prefix is fixed no later word has precisely that
length, because it would have no smaller successor with
that prefix. The next digits are nonincreasing natural
numbers and therefore stabilize. Reading the first
components of the digits with default values when missing
now gives $\Emb(L,K)$. Every finite comparison holds on a
common tail, where the computation records are valid.
The conditional hypothesis gives $\ACA$. In particular
the limits of the second components form a set, a descent
in $a$ contradicting its provable well-foundedness. This
proves $\WO(B_a)$.
\end{proof}

\begin{cor}\label{O:cor:eps}
If $L$ embeds externally into $\Z^{(\beta)}$ for a standard
term $\beta<\varepsilon_0$, and $T$ extends $\RCA+P_L$ and
proves $\WO(2^\beta)$, then $|T|\ge\varepsilon_0$, assuming
the soundness needed to define its ordinal.
\end{cor}
\begin{proof}
Use Proposition~\ref{O:prop:conditional} and Lemma~\ref{O:lem:kb}
with $K=\Z^{(\beta)}$. The supremum over $a$ is
$\varepsilon_0$ by \cite[Corollary 4.5]{BCDF}.
\end{proof}

\section{Proofs and applications}\label{O:sec:application}

\begin{proof}[Proof of Theorem~\ref{O:th:higher}]
The background already proves well-foundedness of orders
cofinal in $q_\tau$. If all the ranks are at least $r_\tau$,
the finite-use argument following Proposition~\ref{O:prop:upper}
bounds the ordinal by $q_\tau$. Otherwise choose $\beta<r_\tau$
with an external embedding for one member. The binary power
$2^\beta$ embeds in $\omega^\beta$ by using only coefficients
zero and one. This is a coded embedding in the base.
Corollary~\ref{O:cor:eps} gives the lower bound
$\varepsilon_0$, and Proposition~\ref{O:prop:upper} gives
the upper bound, again by finite use.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{O:th:main}]
The upper bounds are the instances of Proposition~\ref{O:prop:upper}
with $\kappa=0$ and $\tau=1$. Freund's Corollary 3.10 and
Lemma 4.1 give $\ISI$ from $P_L$. This supplies the lower
bound $\omega^{\omega^\omega}$ by
\cite[Corollary 4.12]{BCDF}.

For the other case take a standard $n\ge1$ with
$h(L)<\omega^n$. We spell out why $2^{\omega^n}$ is
well-ordered in $\RCA+\ISI$. If $A$ is a well-order
with a least element zero, the finite lexicographic powers
$A^k$ are well-ordered uniformly in $k$. In a proposed
descent stabilize the successive coordinates by
$\Sigma^0_2$ induction on prefix length. At each step a
nonincreasing sequence in $A$ must stabilize, since otherwise
successive strict drops can be found by search. Hence the
finite-support power with natural exponents and coefficients
in $A$ is also well-ordered. The leading exponent of the
first term bounds all later supports, so one finite power
with zero padding suffices. Starting with $\omega$, iterate
this construction a fixed $n$ times. Grouping Cantor
coefficients into consecutive blocks of size
$1,\omega,\ldots,\omega^{n-1}$ gives the usual presentation
of $\omega^{\omega^n}$. Binary coefficients give the required
suborder. Apply Corollary~\ref{O:cor:eps} with $\beta=\omega^n$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{O:cor:chain}]
For each fixed pair $\sigma<\tau$ the standard coordinate
inclusion $L_\sigma\hookrightarrow L_\tau$ is available in
$\RCA$ by the finite comparison of their ordinal bounds.
It gives $P_{L_\sigma}\to P_{L_\tau}$ by composition in
Proposition~\ref{J:th:general}. Each order has an explicit descent
using negative integers at its least coordinate, so $\ACA$
proves all the principles by \cite[Proposition 3.4]{F}.
Their lower bound $\ST$ is \cite[Corollary 3.10]{F}.
Theorem~\ref{O:th:main} and Lemma~\ref{O:lem:condensation} give
the stated common ordinal, strictly below $\varepsilon_0$.

If the middle implication reversed, it would still reverse
after adding the axioms of $\mathcal B_\tau$. But
\[
  |\mathcal B_\tau+P_{L_\sigma}|=\varepsilon_0,\qquad
  |\mathcal B_\tau+P_{L_\tau}|=q_\tau<\varepsilon_0
\]
by Theorem~\ref{O:th:higher}. This is impossible by monotonicity.
If $\ST$ implied $P_{L_\tau}$, take any $\nu$ strictly
between $\tau$ and $\varepsilon_0$. Then $P_{L_\nu}$
would imply $P_{L_\tau}$, which was just excluded. Finally
the positive ordinals below $\varepsilon_0$ have order
type $\varepsilon_0$.
\end{proof}

\begin{cor}[A direct test at the first threshold]\label{O:cor:test}
For an $L$ as in Theorem~\ref{O:th:main}, its theory has ordinal
$\varepsilon_0$ if and only if $E_{\omega^n}^L$ is universal
for some standard positive integer $n$.
\end{cor}
\begin{proof}
The sequence $\omega^n$ is cofinal in $\omega^\omega$.
Use Lemma~\ref{O:lem:condensation} and Theorem~\ref{O:th:main}.
\end{proof}

\begin{ex}
The order $\sum_{n\ge1}\omega^n\cdot(\omega+\omega^*)$
has rank $\omega$, so its theory has ordinal $\varepsilon_0$.
For the upper rank bound put successive summands at increasing
fresh leading coordinates and use the lower coordinates for
the finite ordinal polynomials and the forward or reverse
block indices. For the lower bound every well-ordered suborder
of $\Z^{(k)}$ has type at most $\omega^k$ for finite $k$,
by induction on the highest coordinate. The displayed sum
contains copies of $\omega^n$ for every $n$. In contrast,
$\Z^{(\omega^\omega)}$ has rank exactly $\omega^\omega$ and
gives the smaller ordinal. Both calculations apply to all
the presentations covered by the theorem.
\end{ex}

\section{Arbitrary backgrounds of well-ordering principles}
\label{O:sec:relative}

We now remove the restriction on the added well-orders. We allow
axioms asserting that given computable predilators preserve all
well-orders. The result uses only the ordinals of the background
with the two endpoint principles. In this section the formulas
$r_\tau=\omega^{\omega^\tau}$ and $q_\tau=\omega^{r_\tau}$ are
used for all countable $\tau$. Write $\lambda_{\rm CK}$ for the
supremum of the recursive ordinals.

Let $\mathcal F$ be any family of computable dilators $F$ for
which $\RCA$ proves that $F$ is a predilator. Put
\[
  T=\RCA+\{\Dil(F):F\in\mathcal F\},\qquad
  b=|T+\ST|,\qquad c=|T+\ACA|.
\]
In particular a constant functor allows us to adjoin an arbitrary
computable well-order provably linear in the base. The following
formulation also allows families for which there is no effective
enumeration. A proof still uses only finitely many of the axioms.

\begin{thm}[Relative dichotomy]\label{O:th:relative}
There is a unique countable $\tau\ge1$ with $b=q_\tau$.
For any nonempty family $\mathcal L$ as in
Theorem~\ref{O:th:main},
\[
 \left|T+\{P_L:L\in\mathcal L\}\right|=
 \begin{cases}
     c,&h(L)<r_\tau\text{ for some }L\in\mathcal L,\\
     b,&h(L)\ge r_\tau\text{ for all }L\in\mathcal L.
 \end{cases}
\]
The two values may coincide.
\end{thm}

We give the details of three closure arguments. The second and
third involve only actual order types and can therefore be used
for presentations that are difficult to recognize in the theory.

\begin{lem}[Closure under the background]\label{O:lem:close}
For either $\delta=b$ or $\delta=c$, each $F\in\mathcal F$
satisfies $F(\alpha)<\delta$ whenever $\alpha<\delta$.
Also $c$ is an epsilon number.
\end{lem}
\begin{proof}
A provable well-order has type strictly below the supremum because
we may append a point. Computable orders proved total and
well-ordered can be used in place of primitive recursive ones in
this argument. At a point with numerical code $n$, attach the
least time bound verifying all domain and comparison computations
on codes through $n$. The resulting domain and comparison are
primitive recursive, and totality gives the isomorphism by
recursive comprehension. Use a provable well-order of type at
least $\alpha$ in the definition of $\delta$, apply $F$ and use
monotonicity of the actual dilator on order types. The same
argument with $\alpha\mapsto\omega^\alpha$ applies to $c$ by the
usual well-ordering theorem in $\ACA$ \cite[Section 4]{BCDF}.
Taking the supremum gives $\omega^c=c$.
\end{proof}

\begin{lem}[Closure under binary powers]\label{O:lem:growth}
The ordinal of any sound extension of $\RCA+\ST$ is of the
form $q_\tau$ with $1\le\tau\le\lambda_{\rm CK}$.
\end{lem}
\begin{proof}
Write $\delta$ for this ordinal. By \cite[Theorem 1.2]{I}
we have $P_{\Q}$. If $\alpha<\delta$ and $2^\xi<\delta$,
take provable well-orders of types at least $\alpha$ and $2^\xi$
respectively. Their product in this order is provably well-ordered,
as is its image under $D_{\Q}$. In the actual order types,
\cite[Proposition 3.9]{F} gives
\[
                 (1+\alpha)^\xi
                 \ \le\ D_{\Q}(\alpha\cdot 2^\xi)
                 \ <\ \delta .
\]
The second input need not be presented as a binary power.
No embedding of $2^\xi$ into that input is used inside the
theory.

In particular, if $q_\sigma<\delta$, start with
$\eta_0=r_\sigma$ and put $\eta_{n+1}=\eta_n\cdot\eta_n$.
Whenever $\omega^{\eta_n}<\delta$ we have
$2^{\eta_n}\le\omega^{\eta_n}<\delta$, so the displayed
inequality with $\alpha=\omega^{\eta_n}$ and $\xi=\eta_n$
gives $\omega^{\eta_{n+1}}<\delta$. Since
\[
 \sup_{n<\omega}\eta_n
 =\sup_{n<\omega}\omega^{\omega^\sigma\cdot 2^n}
 =\omega^{\omega^{\sigma+1}}=r_{\sigma+1},
\]
we have $q_{\sigma+1}\le\delta$. On the other hand
$\delta\ge q_1$ by $\ISI$ and \cite[Corollary 4.12]{BCDF}.
The function $\tau\mapsto q_\tau$ is strictly increasing and
continuous. The least $\tau$ with $\delta\le q_\tau$ exists
since $\delta\le\lambda_{\rm CK}$ and
$q_{\lambda_{\rm CK}}=\lambda_{\rm CK}$, by closure of recursive
ordinals under ordinal exponentiation. The successor argument
and continuity force equality.
\end{proof}

\begin{lem}[Changing both presentations]\label{O:lem:double}
Suppose $U$ is a sound extension of $\RCA+P_L$ and
$U\vdash\WO(K)$ for a primitive recursive $K$. If there are
actual embeddings
\[
             L\hookrightarrow\Z^{(\beta)},\qquad
             2^\beta\hookrightarrow K
\]
for a recursive ordinal $\beta$, then $|U|\ge|U+\ACA|$.
\end{lem}
\begin{proof}
Use a primitive recursive copy of $\beta$ provably linear in the
base. One can first speed up the presentation as in
Lemma~\ref{O:lem:close} and, if necessary, check each finite initial
diagram for linearity. On discovering the first failure, keep
the last valid diagram and append the remaining points in numerical
order. This guarantees provable linearity without changing the
actual order. The empty and finite cases can use the standard
copies.

Inside $U$ suppose both embeddings are supplied by limit arrays.
The model of $\Delta^0_2$ sets contains them. In this model
$\beta$ must be well-ordered. A descent in $\beta$ would put
a copy of $\Q$ in $2^\beta$ by using the finite subsets of that
descent ordered by their first differing index and omitting
the empty subset. These are the dyadics strictly between zero
and one. The usual finite back-and-forth is available in
$\RCA$. Every countable linear order embeds into $\Q$ by
successive insertion. Composing with the second embedding
would give a limit embedding of $L$ into $K$, impossible by
Proposition~\ref{J:th:general} and $\WO(K)$ in the original model.
Now the first embedding and Lemma~\ref{O:lem:threshold} give a
cut list in the jumped model, hence $\ACA$ in the original
model by Lemma~\ref{J:lem:necessary}.

For each primitive recursive $a$ with $U+\ACA\vdash\WO(a)$
use the construction of Lemma~\ref{O:lem:kb} with three
synchronized coordinates. The first two give finite parts of
the two embeddings, and the third gives a descent in $a$.
For a domain which is a subset of the numbers, at length $n$
assign images to domain elements of code below $n$, using
fixed dummy values elsewhere. Include finite computation
records as before. An internal Kleene--Brouwer descent gives
both limit embeddings and thus $\ACA$. The third coordinate
then contradicts $\WO(a)$. Externally the two actual
embeddings give the full tree of descents in $a$, so the
provable order has type at least $\operatorname{otp}(a)$.
Take the supremum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{O:th:relative}]
Use Lemma~\ref{O:lem:growth} to write $b=q_\tau$. Put
$U=T+\{P_L:L\in\mathcal L\}$. By Freund's lower bound
$|U|\ge b$. If $b=\lambda_{\rm CK}$ there is nothing to prove.
If $h(L)<r_\tau$ choose $\beta=h(L)$, which is recursive
since $r_\tau\le b<\lambda_{\rm CK}$. Then
$2^\beta\le\omega^\beta<b$. A provable well-order $K$ in
$U$ can therefore be chosen of type at least $2^\beta$.
Lemma~\ref{O:lem:double} gives $|U|\ge|U+\ACA|\ge c$.

For the upper bounds take the finitely many axioms used in a
proof, with functors $F_i$ and orders $L_j$. In the application
of \cite[Theorem 4.8]{BCDF} use
\[
          E(A)=\omega+A^2+\sum_i F_i(A)+\sum_j D_{L_j}(A).
\]
The verification of the hypotheses is the one in
Proposition~\ref{O:prop:upper}. The proof of Lemma~\ref{O:lem:any}
and the estimate of Lemma~\ref{O:lem:lex} work below every epsilon
number. Thus all iterates stay below $c$ by Lemma~\ref{O:lem:close}.
If every rank is at least $r_\tau$, the proofs of
Corollary~\ref{O:cor:height} and Lemma~\ref{O:lem:lex} apply at this
$\tau$ as well, since $r_\tau$ is multiplicatively closed.
All iterates then stay below $b$. Taking suprema proves both
bounds.
\end{proof}

\begin{cor}[Arbitrary well-order axioms]\label{O:cor:kappa}
Let $T=\RCA+\{\WO(K_i):i\in I\}$, with each $K_i$ a
computable well-order provably linear in $\RCA$. Let $\tau\ge1$
be least such that $q_\tau>\operatorname{otp}(K_i)$ for every
$i$. Let $c_*$ be the least epsilon number strictly above
each $\operatorname{otp}(K_i)$. Then Theorem~\ref{O:th:relative}
applies with $b=q_\tau$ and $c=c_*$. In particular one
additional axiom of type $q_\sigma$, $\sigma\ge1$, changes
the rank threshold to $r_{\sigma+1}$.
\end{cor}
\begin{proof}
The lower bounds are Lemmas~\ref{O:lem:growth} and~\ref{O:lem:close}.
For $b$ use $P_{\Q}$ in place of $\ST$ by
\cite[Theorem 1.2]{I}. In the last iteration argument use only
the finitely many constant functors and $D_{\Q}$. They preserve
the bound $q_\tau$. For $c$ use the same constant functors
and $A\mapsto\omega^A$, which characterizes $\ACA$ over
$\RCA$ \cite[Section 4]{BCDF}. The iterates stay below $c_*$.
Strict inequality with each individual constant is essential.
A cofinal family below $q_\sigma$ can have supremum $q_\sigma$
without containing an order of that type.
\end{proof}

\section{Arbitrary sound extensions}\label{O:sec:all}

We now dispense with the hypothesis on the form of the
background axioms. The upper bound will use a tree of
simultaneous interval splittings. The preceding iteration
argument remains useful for computing the two endpoint
ordinals, as in Corollary~\ref{O:cor:kappa}.

\begin{thm}[Dichotomy over a sound theory]\label{O:th:arbitrary}
Let $T$ be any extension of $\RCA$ true in the standard
full model, with $b=|T+\ST|=q_\tau$ and $c=|T+\ACA|$.
For any nonempty family $\mathcal L$ as in
Theorem~\ref{O:th:main},
\[
 |T+\{P_L:L\in\mathcal L\}|=
 \begin{cases}
  c,&\exists L\in\mathcal L\ (h(L)<r_\tau),\\
  b,&\forall L\in\mathcal L\ (h(L)\ge r_\tau).
 \end{cases}
\]
\end{thm}

\begin{lem}[Simultaneous splitting]\label{O:lem:splitting}
Let $B_0,\ldots,B_k$ be nonempty computable orders provably
presented in $\RCA$. There is a primitive recursive order $V$
provably linear in $\RCA$ with the following properties.
\begin{enumerate}
\item In $\RCA+\ISI$, a descent in $V$ yields limit
embeddings of $\Q$ into all the $B_i$.
\item Externally, if one $B_i$ is well-ordered and all have
rank at least a nonzero limit ordinal $\lambda$, then $V$
is a well-order of type at least $\omega^\lambda$.
\end{enumerate}
\end{lem}
\begin{proof}
A node of length $n$ gives $n$ levels of a binary splitting
in each order. The initial interval is the entire order.
To split an interval choose two closed subintervals with
distinct endpoints and a separating point, all strictly
inside the given interval, in the order
\[
           a_0<b_0<x<a_1<b_1 .
\]
For the initial interval there are no bounding endpoints.
At one level split all current intervals in all orders,
retaining both subintervals in every case. A digit codes
the finite level, verifying time records where needed, and
an arbitrary extra natural number. Use the Kleene--Brouwer
order on the resulting tree, including the root. Testing
digits by bounded simulations makes the tree primitive
recursive. The extra number gives infinitely many copies
of every allowed next step.

As in Lemma~\ref{O:lem:kb}, a descent gives a limit array
of successive levels by $\Sigma^0_2$ induction. The separating
points in the full binary system are ordered like the
interior dyadic rationals, by projecting a node to the
midpoint of its binary subinterval of $(0,1)$. This order
has a computable isomorphism with $\Q$ by back-and-forth.
Each finite comparison occurs at a stable finite level.
This proves (i), and an actual infinite branch is impossible
if some $B_i$ is a well-order. In that case $V$ is externally
well-ordered.

Call an interval sufficient at $\xi$ if it contains two
points not $E_\xi$-equivalent in its order. If an interval
is sufficient at $\eta+1$, it contains infinitely many
$E_\eta$-classes. Choose five strictly interior points in
different classes. This gives a split with both resulting
intervals sufficient at $\eta$. At a node where every current
interval is sufficient at $\xi$, the subtree has order type
at least $\omega^\xi$. This follows by induction. At zero
use the node itself. At a successor there are infinitely
many children with the predecessor property, whose subtrees
occur in numerical order, so their sum gives the required
bound. At a limit use all earlier bounds at the same node.
By Lemma~\ref{O:lem:condensation} the whole of each $B_i$ is
sufficient at every $\xi<\lambda$. Taking the supremum at
the root gives (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{O:th:arbitrary}]
Lemma~\ref{O:lem:growth} gives the stated form of $b$. Put
$U=T+\{P_L:L\in\mathcal L\}$. Every $P_L$ is true in
the full model by actual ill-foundedness and
\cite[Proposition 3.4]{F}. We have $|U|\ge b$ by
\cite[Corollary 3.10]{F}.

First $|U|\le c$. Suppose $U\vdash\WO(a)$ for a primitive
recursive $a$. Keep just the finitely many $P_{L_i}$ used
in a proof. Form the Kleene--Brouwer order on simultaneous
finite descents in $a$ and in each $L_i$, using equal
lengths and the computation records of Lemma~\ref{O:lem:kb}.
Externally, fixing one actual descent in each $L_i$ gives
tree rank at least $\operatorname{otp}(a)$, so the order
type is at least this large. In $T+\ACA$ a descent in that
order yields actual descents in every coordinate, since
arithmetical comprehension forms the limits. The descents
in $L_i$ give the finitely many $P_{L_i}$ by the same
proposition of Freund, contradicting the descent in $a$.
This proves the upper bound. The same proof starting with
a proof in $U+\ACA$ gives $|U+\ACA|=c$.

If $b=\lambda_{\rm CK}$ all three ordinals agree. Otherwise,
when some $h(L)<r_\tau$, the two actual embeddings needed
in Lemma~\ref{O:lem:double} exist exactly as in the proof of
Theorem~\ref{O:th:relative}. Thus $|U|=c$ in that case.

Suppose now that all $h(L)\ge r_\tau$. If $|U|>b$, choose
a primitive recursive $a$ with $U\vdash\WO(a)$ of type at
least $b=\omega^{r_\tau}$. We may arrange that linearity
is provable in $\RCA$ by the finite-diagram convention in
Lemma~\ref{O:lem:double}. Under the original proof of
well-ordering the corrected diagram is identical. The rank
of $a$ is at least $r_\tau$. Indeed for $\xi<r_\tau$ the
points $0$ and $\omega^\xi$ in its initial ordinal segment
are not $E_\xi$-equivalent. At successors use the infinitely
many consecutive copies of $\omega^\eta$ below
$\omega^{\eta+1}$ and at limits use the union definition.

Apply Lemma~\ref{O:lem:splitting} to $a$ and all $L_i$
used in that finite proof, with $\lambda=r_\tau$.
Internally in $T+\ST$, a descent in $V$ would give limit
embeddings of $\Q$ into all these orders. The embeddings
into $L_i$ give $P_{L_i}$, since any limit embedding of
$L_i$ into a well-order could be composed in the jump model
to contradict $P_{\Q}$, by Proposition~\ref{J:th:general} and
\cite[Theorem 1.2]{I}. Hence $\WO(a)$ by the given proof.
The limit embedding into $a$ now contradicts $P_{\Q}$
itself. Consequently $T+\ST\vdash\WO(V)$. But $V$ has
type at least $b$, impossible since a new last point can
always be appended. This proves $|U|=b$.
\end{proof}

The proof separates two kinds of information. An actual
descent is sufficient to control the upper endpoint without
having it as a parameter. At the lower endpoint, high rank
makes a simultaneous tree large enough to rule out any
increase. Neither argument enumerates the axioms of $T$.

\section{Cut enumerations for limit patterns}\label{B:sec:multi}

We conclude with an application of the simultaneous realization
theorem to predilators not necessarily of the form $D_L$.
Use the finite trace data and priority permutations of
\cite[Section 11]{I}. For trace elements $\sigma,\tau$, let
$p(\sigma,\tau)$ be the comparison length defined there. A
pattern is a sequence $(\tau_n)$ of distinct trace elements
with $p(\tau_n,\tau_m)\ge n+1$ for $n<m$. Its induced order
$L_\tau$ compares the priority positions using their stabilized
relative order. The first $n+1$ positions are already decided
at $\tau_n$.

For a model $(M,\cS)$ of $\Base$, Theorem~11.4 of \cite{I}
and Lemma~\ref{J:lem:models} give the following exact criterion.
A predilator $D$ in the model is a dilator there if and only if
$\WO(D(\omega^2))$ holds there and
$\mathsf{Des}_{\cS,\J}(L_\tau)$ holds for every pattern in
$\J=\Jump(\cS)$. Indeed patterns and embeddings in $\J$ are
exactly the limits of the corresponding arrays in $\cS$.
Say that $\mathsf N(D)$
holds if
\[
      \text{every pattern $\tau$ of $D$ satisfies }
                            \neg\Lists(L_\tau).
\]
Here a pattern is a set in the model in which $\mathsf N(D)$
is evaluated. A pattern in $\mathsf J(\cS)$ corresponds to a
limit pattern over $\cS$.

\begin{thm}[Several patterns]\label{B:th:many}
Let $D$ be a computable predilator provably so in $\Base$
with
\[
                     \Base\vdash\WO(D(\omega^2)).
\]
For purposes of using $D$ in the upper model, take its given
index to have total, correct finite data whenever $0'$ exists
there. This is automatic from the hypotheses, by restricting
to the computable sets on those numbers. For $H$ empty use
$B=\RCA$, and for $H=\COH$ use $B=\WKL$. Then
\[
  \Base+H+\Dil(D)\vdash\ACA
   \quad\Longleftrightarrow\quad
  B+\exists 0'\ \vdash\
       \exists\tau\ (\tau\text{ is a pattern of }D\land\Lists(L_\tau)).
\]
The assertions remain equivalent for $\omega$-model consequence.
Adding weak K\"onig's lemma on the left preserves all
$\Pi^1_1$ consequences. When $H=\COH$ one can add $\RT$ as
well, with the same conservation.
\end{thm}
\begin{proof}
If a lower model satisfies $\Dil(D)$ and fails $\ACA$,
the criterion above and Lemma~\ref{J:lem:necessary} give
$\mathsf N(D)$ in its jump model. The latter satisfies $B$,
using the characterization of cohesiveness in
\cite[Theorem 3]{Bel} for the second case. It contains $X'$
for each original parameter $X$.

Conversely let $(M,\J)$ be a countable model of $B$ with
$X'\in\J$ and $\mathsf N(D)$. Take the family of all the
$L_\tau$ for its patterns. These orders belong to $\J$, since
each comparison is given by a finite permutation. Include $\Q$
as well so that the family is nonempty even if there is no
pattern. This extra order is unlisted by Lemma~\ref{X:diagonal}.
Apply Theorem~\ref{J:th:real}, using Theorem~\ref{J:th:ram}
for the Ramsey option. The lower model contains $X$, omits $X'$,
and has exactly the prescribed jump model. It satisfies $\Base$
and thus the assumed test on $D(\omega^2)$. All the required
descent conditions hold simultaneously, so the criterion above
gives $\Dil(D)$. Taking
$X=\varnothing$ proves the equivalence by countable
countermodels. To obtain the conservation assertions retain
the join $X$ of any finite tuple witnessing failure of a
universal set sentence and use the same construction. A
model already satisfying $\ACA$ needs no extension. Countable
elementary submodels suffice in the $\omega$-model version.
\end{proof}

For the test in this theorem, $\WO(D(\omega^2))$ in the
lower model is essential in the criterion in \cite[Theorem 11.4]{I}. One
can separate that test from the construction by assuming
instead that $\WO(D(\omega^2))$ holds in the prescribed
jump model. In that case it holds in every lower model
constructed inside it. Downward absoluteness alone gives no such implication in
the reverse direction.

\clearpage
\section{Open questions}\label{X:questions}
\begin{openq}[Two comparisons at rank two]\label{q:sep}
For computable copies $L,K_0$ of $T_2$, does
$\cA_{B_0}(K_0)\subseteq\cA_{B_0}(L)$ imply
$\mathsf{Sep}_{0'}(L,\{K_0\})$?
\end{openq}
Theorem~\ref{X:pair} permits computations on finite tuples of cuts.
Theorem~\ref{X:compareth} requires a family of monotone maps, one of
which separates each given cut. The two index problems have the
same complexity, which leaves open whether the relations coincide.

\begin{openq}[Cuts beyond the first jump]\label{q:jump}
For $X$-computable orders $L,K_0$ with an arithmetical descent
relative to $X$ in $K_0$, what is the complexity of deciding
$P_L\to P_{K_0}$ in all $\omega$-models of $\RCA$ containing $X$
if every cut of $L$ is computable in $X''$ but some cut is
not computable in $X'$?
\end{openq}
The proof of Lemma~\ref{X:preservetarget} uses the individual
$X'$ bound to select an omitted cut without increasing the jump.
At rank three the unrestricted problem already has the universality
of Theorem~\ref{R:th:univ}.

\begin{openq}[Oracle for a continuous reduction]\label{q:oracle}
Can the reduction in Theorem~\ref{C:th:fixed} be computed in
$0'$ in place of $0''$?
\end{openq}
A computable map takes both the one-node tree and the full tree
to computable reals. No degree-invariant target separates them.
More generally any oracle computing the reduction must belong
to $\cA_{B_0}(L)$ by the one-node tree and upward closure.

\begin{openq}[First-order fragments]\label{q:fo}
Which theories occur as $\fo(B+P_L)$ for computable presentations
of $\Z\cdot\omega$ provably linear in $\RCA$, with $B=\RCA$ or $\WKL$?
\end{openq}
Theorem~\ref{X:four} gives one family of exact answers. For a false
condition its proof uses a last permanent pivot in each block
without collecting witnesses across the blocks. Can this feature
be preserved at higher quantifier complexity?

\begin{openq}[Conservation at high ranks]\label{q:rank}
For which computable presentations $L$ of rank at least
$\omega^\omega$, provably linear in $\RCA$, is
$\WKL+\RT+\ST+P_L+\neg\ACA$ $\Pi^1_1$-conservative over $\Base$?
\end{openq}
Theorem~\ref{V:th:high} gives a sufficient condition for integer
powers. Varying $\varphi$ in Theorem~\ref{V:th:arithmetic} shows
why the rank alone cannot suffice. Proposition~\ref{V:prop:bool}
suggests looking for presentations in which an ill-founded order
can be added to the jump model while preserving $\Sigma^0_1$ induction.

\appendix
\paperpart{Appendices}
\section{The low version of the branch construction}\label{X:applow}
This alternative is used only when one requires all reals of the
lower model to be low$_2$. We choose the degrees so that the
cones below the prefixes already form a Scott set. We use $O=0'$
and $K=O'$ as before.

Write $D\gg A$ if $D$ computes a total binary extension of
the universal partial binary function relative to $A$. In
particular $D$ computes a path in any infinite $A$-computable
binary tree, by excluding choices with a finite subtree.

\begin{lem}[Splitting into complementary columns]\label{R:lem:ptree}
There are sets $A_\sigma$ for $\sigma\in\N^{<\N}$ such that
\begin{enumerate}
\item $A_{\varnothing}=O$. The sets and their jumps are uniformly
computable in $O'$.
\item If $\sigma$ is an immediate successor of $\tau$, then
$A_\sigma\ge_T A_\tau$ and $A_\sigma\gg A_\tau$.
\item If $\sigma$ and $\tau$ are incompatible, then
$A_\sigma\oplus A_\tau\equiv_T O'$. In particular these sets
are incomparable.
\item For nonempty $\sigma$ the real $\rho(A_\sigma)$ is
neither left-c.e.\ nor right-c.e.\ in $O$.
\end{enumerate}
\end{lem}
\begin{proof}
First work on the binary tree. At the root place $O$.
Given a parent $A$ with $A'\le_T O'$, the two children will
have the fixed three-column format
\[
            V_i=A\oplus G_i\oplus P_i\qquad(i<2),
   \qquad G_0(n)+G_1(n)\equiv O'(n)\pmod 2 .
\]
Here $P_i$ will be a binary totalization relative to $A$.
The equation ensures that both children together compute $O'$.

Build $G_0,G_1$ with finite strings of equal length satisfying
the equation through that length. At every step either string
may be extended arbitrarily. Fill the extension on the other
side using $O'$. For each $i,e$ ask $A'$ whether some finite
extension on side $i$ gives convergence of the $e$-th jump
computation in $A\oplus G_i$. If so, use such an extension.
Otherwise divergence is permanent. Interleaving these decisions
makes both jumps computable in $O'$.

For each side treat each c.e.\ set of rationals relative to $O$,
once as a proposed lower cut and once as an upper cut of $\rho(V_i)$.
At the next free position of $G_i$, the corresponding position
$d$ in $\rho(V_i)$ is specified in advance. Membership of the
finitely many dyadics in $[0,1]$ of denominator $2^d$ in the
proposed cut is decidable in $O'$ (number the digits from one).
For a correct cut this determines digit $d$, as the target real
is not dyadic. Append the opposite bit, using a default on
inconsistent finite data. No information about the future
column $P_i$ is needed. Complete the other string by the equation.
These requirements ensure that the lengths tend to infinity.

For $P_i$ take a low path relative to $A\oplus G_i$ in the
tree of binary totalizations relative to $A$. In detail, at
each jump question restrict the current tree to nodes where
the computation has not converged by their length, using only
available bits, if this subtree is infinite. Otherwise every
path gives convergence. Infinitude is decidable by
$(A\oplus G_i)'$. Restrict also to extendible nodes of increasing
length, retaining their prefixes. This yields $V_i'\le_T O'$,
uniformly. The operations produce indices for both new sets
and their jumps from the earlier indices by effective substitution.
All simulations run only when the corresponding bits are needed.
Induction on finite depth gives uniformity on the full binary
tree. Each extension is strict, since an oracle cannot compute
a totalization of its own universal partial binary function.

Finally encode a natural number $n$ by the binary string $1^n0$
and a finite string by concatenation. This preserves prefix
and incompatibility. Use the sets on the resulting binary
nodes for $A_\sigma$. The first binary step after a node
already supplies the required totalization, and it is computable
from any descendant. Incompatible nodes lie above opposite
children of their common ancestor and so together compute $O'$.
No individual node computes $O'$, by the jump bound and the
strict jump theorem. This proves all four claims.
\end{proof}

For $p\in\N^\N$ let
\[
            \J_p=\{D:\exists n\ D\le_T A_{p\res n}\}.
\]
It is a countable Scott set by (ii), since a tree computable at
one node has a path at the next. Every member is low over $O$,
and $O'\notin\J_p$ by (i). The exact membership test
\begin{equation}\label{R:eq:branchlow}
          A_\sigma\in\J_p \quad\Longleftrightarrow\quad
                    \sigma\text{ is a prefix of }p
\end{equation}
follows from (iii) by moving sufficiently far along $p$.
The real $p$ is used externally.

For $B\le_T A_{p\res n}$ we have
$A_{p\res m}\not\le_T B$ for every $m>n$, since the immediate
successor computes a binary diagonal avoidance function relative
to the parent by (ii), and all further successors compute it too.
This gives the last condition of Proposition~\ref{X:branchtest}
and completes the verification required by Lemma~\ref{X:sumtest}.

\section{A finite signal and formal implication}\label{X:appsignal}
We use the same numerical coding at the two ordinal values.
For the smaller value the separating sentence in
Theorem~\ref{N:th:quasi} is first-order. For the larger value
the separating sentence will assert the well-foundedness of a
particular computable copy of $\omega$.

\begin{lem}[True sentences]\label{V:lem:sentences}
Let $U$ be a consistent computably axiomatized theory containing
$\mathsf I\Sigma_1$, in first- or second-order arithmetic. Uniformly
in a presentation of $U$ and in the c.e.\ quasiorder there are true $\Pi^0_1$
sentences $\varphi_i$ such that
\[
 \begin{split}
 i\preceq j &\ \Longrightarrow\
              \mathsf I\Sigma_1\vdash\varphi_i\to\varphi_j,\\
 i\not\preceq j &\ \Longrightarrow\
              U\nvdash\varphi_i\to\varphi_j .
 \end{split}
\]
\end{lem}
\begin{proof}
Use a single program which can issue at most one finite
signal and then stops. For a program index $e$ let
$\varphi_i^e$ say that no signal has been issued by that
program with a finite set omitting $i$. This is $\Pi^0_1$
by bounded simulation. Run the following algorithm using
its own index $e$ in these sentences. At stage $s$ compute
the reflexive transitive closure $R_s$ on $[0,s]$ of all
pairs of $\preceq$ seen by then within the interval.
Inspect proofs seen by stage $s$ in the computably axiomatized
theory $U$. If one proves
$\varphi_i^e\to\varphi_j^e$ for $i,j\le s$ with
$(i,j)\notin R_s$, use the first such pair, issue the signal
\[
                       \{k\le s:(i,k)\in R_s\}
\]
and stop. Otherwise continue.

For precision about self-reference, let $d(x)$ be an effective
index for the empty-input program which runs program $x$ on
$x$. Take $u$ to be an index of the procedure on input $x$
which performs the displayed algorithm with the numeral
$d(x)$ in the formulas. Use $e=d(u)$. This is ordinary
program substitution. The initial call followed by the stated
stage simulation can be verified in $\mathsf I\Sigma_1$ by induction on
finite computation records. One may use a fixed program
template for the initial call and for the final signal.

There is no actual signal. If one occurred, the finite
run and termination would prove $\varphi_i^e$ and
$\neg\varphi_j^e$ in $\mathsf I\Sigma_1$ for its chosen pair. The triggering
proof would contradict consistency of $U$. Hence all
$\varphi_i=\varphi_i^e$ are true. For a nonrelated pair,
a proof in $U$ would trigger a signal by a sufficiently
late stage since every $R_s$ is contained in the actual
quasiorder. For a related pair choose a standard stage $s$
with $(i,j)\in R_s$. Absence of a signal through this finite
stage is provable in $\mathsf I\Sigma_1$. Every later possible signal
containing $i$ contains $j$ by finite transitive closure and
persistence of the earlier comparison. These finite algorithmic
properties are provable in $\mathsf I\Sigma_1$, giving the first implication.
\end{proof}

\subsection{Well-ordering sentences as separators}
Use $P=R_\gamma$, $\gamma=\omega^\omega$, as in
Section~\ref{V:sec:programs}. Let $T_0$ be either $\RCA$ or
$\WKL+\RT$.

\begin{thm}[Formal implication]\label{V:th:programs}
Let $\preceq$ be any c.e.\ quasiorder on $\N$. There are uniform
computable indices for orders $K_i$ all computing the same linear
order, and indices for computable orders $W_i$ all of actual
type $\omega$, such that the following are equivalent for
all $i,j$ and for either choice of $T_0$.
\begin{enumerate}
\item $i\preceq j$.
\item $T_0+P_{K_i}\vdash P_{K_j}$.
\item Every $\Pi^1_1$ consequence of $T_0+P_{K_j}$ is a
consequence of $T_0+P_{K_i}$.
\item $T_0+P_{K_i}\vdash\WO(W_j)$.
\end{enumerate}
The same indices work for both backgrounds. All the theories
have ordinal $\omega^{\omega^\omega}$ and the same
$\omega$-models as $\ACA$.
\end{thm}

\begin{proof}[Proof of Theorem~\ref{V:th:programs}]
Take $U=\Base$ in Lemma~\ref{V:lem:sentences}.
Use $K_i=K_{\varphi_i}$ from \eqref{V:eq:simple}. For each $j$
take an $\omega$-sum of slots indexed by $s$. Slot $s$ of
$W_j$ is a singleton if no counterexample to $\varphi_j$
has appeared through stage $s$, and is $2^\gamma$ otherwise.
This is computable by finite simulation. Each actual order
is the standard sum of singletons. Internally,
\[
    \RCA\vdash
     \WO(W_j)\ \longleftrightarrow\
                        \varphi_j\ \lor\ \WO(2^\gamma).
\]
Indeed a descent in the sum eventually stays in one slot,
and any counterexample produces a slot containing the entire
binary power. Also $\ACA\vdash\WO(2^\gamma)$, by the usual
finite iteration of ordinal exponentiation. Thus
$P_{K_j}$ implies $\WO(W_j)$.

Lemma~\ref{V:lem:sentences} and \eqref{V:eq:simple} give
(i)$\Rightarrow$(ii). The implications to (iii) and then
(iv) follow. If $i\not\preceq j$, the theory
$\Base+\varphi_i+\neg\varphi_j$ is consistent. By
Theorem~\ref{V:th:high}, with these first-order conditions,
so is its extension with $\WKL+\RT+P+\neg\ACA$.
This theory has $P_{K_i}$ and $\neg\WO(2^\gamma)$.
Hence it refutes $\WO(W_j)$, proving (iv)$\Rightarrow$(i).

The standard order has an explicit initial reverse summand.
In $\omega$-models the middle binary power is well-ordered,
so \eqref{V:eq:simple} and Theorem~\ref{V:th:power} give
equivalence to $\ACA$. For the ordinal, write $q=\omega^{\omega^\omega}$.
The standard middle order has type $q$, since
$\omega\cdot\omega^\omega=\omega^\omega$ and $2^\omega=\omega$.
Its Hausdorff rank is at least $\omega^\omega$. Indeed every
well-ordered suborder of $\Z^{(\xi)}$ has type at most
$\omega^\xi$ at a successor by summing over the well-ordered
subset of integer values at its top coordinate. At a limit,
fix the first element in the well-ordered suborder, and
exhaust the suborder by its initial intervals on which the
elements agree with it from some coordinate onward. Each
such interval embeds into a lower power. This proves the
bound by induction, including zero. Consequently
Theorem~\ref{O:th:main} gives ordinal $q$ over $\RCA$.
The larger background has the same $\Pi^1_1$ consequences
by the proof of Theorem~\ref{V:th:arithmetic}, which applies
unchanged to \eqref{V:eq:simple}. Hence the value is again $q$.
\end{proof}

\section{Moving the base of a cone along a well-order}
\label{C:sec:long}

\begin{thm}[A sequence with prescribed parameters]\label{C:th:long}
Let $W$ be any nonempty computable well-order. There are
uniformly computable presentations $L_a$, $a\in W$, of a
single scattered type with a computable descent and an
increasing hierarchy of reals $(Y_a)_{a\in W}$, starting with
the empty set, such that for $a<_W b$,
\begin{enumerate}
\item $P_{L_a}$ implies $P_{L_b}$ over $\RCA$.
\item If $Y_a\le_T X'$ then $X\in\cA_{B_0}(L_a)$.
\item If $X$ is arithmetical in $Y_a$ then
$X\notin\cA_{B_1}(L_b)$.
\end{enumerate}
In particular the reverse of (i) fails even in
$\omega$-models of $B_1$. The hierarchy is specified by
\eqref{C:eq:join} below.
\end{thm}

We now require the Ramsey background, and use larger scattered
orders. The separation is obtained with an explicit Scott set
at each level. Write $a<b$ in this section for $a<_W b$.
Set
\begin{equation}\label{C:eq:join}
        Y_a=\bigoplus_{b<a,\,r\in\N}Y_b^{(r+1)} .
\end{equation}
Use numerical labels $b$ in the given computable domain,
putting zeros in the other columns. The empty join is empty.
Write $\zeta=\operatorname{otp}(W)$ and put
\[
 \lambda=\omega^2\cdot(\zeta+1),\qquad
 \lambda_d=\omega^2\cdot\zeta+\omega\cdot(d+1),
 \qquad\delta=\omega^\lambda.
\]
We have computable presentations from $W$ with $\lambda_d$
uniformly specified and cofinal in $\lambda$. All ordinal
calculations here are in ordinary set theory.

\begin{lem}\label{C:lem:trees}
For $a\in W$ and $n\ge1$ there is, uniformly, a computable
tree $T_{a,n}$ on $\N$ with unique path $P_{a,n}$ of Turing
degree $Y_a^{(n)}$. Every subtree rooted off this path has
rank below $\lambda$.
\end{lem}
\begin{proof}
Use rows $(b,r)$ for $b<a$, $r\in\N$, and rows $(a,r)$ for
$r<n$. Row $(b,r)$ records the jump of $Y_b^{(r)}$. Its
cell $k$ is zero for divergence of the $k$-th diagonal
computation and $t+1$ for first halting at step $t$.
Enumerate cells by filtering an effective enumeration of
triples. A query to $Y_b^{(r)}$ at $r>0$ reads positivity
in the preceding row. At $r=0$ decode \eqref{C:eq:join} to
use the indicated earlier row or answer zero on a dummy column.

On a finite string of length $s$ check the positive claims
by their specified simulations, and check the zero claims
for $s$ steps. Suspend a test if a queried cell is not yet
available. A detected error persists. The correct table
gives a path and induction along the rows shows it is unique.
Its last row computes $Y_a^{(n)}$. Conversely this jump
computes all the indicated answers uniformly, using the
explicit join for earlier rows, and can find the indicated
halting times when required.

Give row $(b,r)$ index $\theta=\omega\cdot\operatorname{otp}
(W_{<b})+r$. A wrong digit at that row is refuted by a finite
simulation if the earlier answers are true. Thus at a fixed
later depth every surviving extension has an error at a
strictly lower row. Induction on $\theta$ gives rank
$<\omega\cdot(\theta+1)$ for the original node. At zero
there are no extensions to the specified depth. Otherwise
the ranks there are below $\omega\cdot\theta$, and moving
back finitely many levels gives the stated bound. This is
below $\lambda$.
\end{proof}

\subsection{Keeping the order type fixed}

We describe a single auxiliary computable tree $V$. At a live
node of depth $d$ the digit $1$ continues live, digit $0$ enters
state $\lambda_d$, and digit $m+2$ enters state $\lambda_m$.
In a state $\xi$ the allowed next digits code pairs $(\eta,k)$
where $\eta<\xi$ and $k\in\N$. The new state is $\eta$. Use the
effective ordinal codes below $\lambda$. The only infinite
path is the sequence of ones. A subtree in state $\xi$ has rank
$\xi$ and Kleene--Brouwer type at least $\omega^\xi$. For the
latter assertion, each smaller state is available infinitely often.
At a successor use infinitely many copies of its predecessor's
subtree, and at a limit take the supremum of the lower bounds.

\begin{lem}[Common block]\label{C:lem:block}
Put $S_{a,n}=T_{a,n}\times V$, pairing digits at each level
by a computable pairing increasing in the second digit, and
let $B_{a,n}$ be its Kleene--Brouwer order including the root.
All $B_{a,n}$ have order type
\[
     B=\delta+\sum_{d\in\omega^*}(\delta+1).
\]
Each has a cut with no least point on its right whose left side
has degree $Y_a^{(n)}$. Every cut of $B_{a,n}$ is computable in
$Y_a^{(n)}$, nonuniformly in the cut.
\end{lem}
\begin{proof}
Write $P$ for the unique product path. At a node off $P$, at least
one projection is in a subtree of rank below $\lambda$. Projection
preserves strict extension, so the product subtree also has rank
below $\lambda$. A tree of rank $\rho$ has Kleene--Brouwer type
$<\omega^{\rho+1}$, by summing the child orders in natural order
and appending their root. This bound follows by induction, including
the case of infinitely many children. Hence all the off-path
subtrees here have type $<\delta$.

At depth $d$ on $P$ the children to the left of the true child are
finite in number. Their total type is below $\delta$ and at least
$\omega^{\lambda_d}$, by using the correct first-coordinate digit
and digit $0$ in $V$, then following the true first projection.
Over all depths these left groups occur in increasing order and
sum to $\delta$. To the right at any one depth, use the correct
first-coordinate digit and digits $m+2$. These subtrees give
lower bounds cofinal in $\delta$. The sum of the right siblings
at that depth is at most $\delta$, since every finite partial sum
is below $\delta$. It is therefore $\delta$. The path node itself
comes after these right siblings. The groups on the right, with
their respective path nodes, occur in reverse depth order. This
proves the displayed type formula.

Let $I$ be the nodes diverging to the left of $P$. It is an initial
segment decidable in $P$. Its complement consists of the path nodes
and the right subtrees, and has no least element. From $I$ we
compute $P$ by repeatedly taking the least child in the tree
outside $I$, starting at the root. This proves the claimed degree.
For any other cut, if its upper side meets $I$ then it has a least
element there since $I$ is well-ordered. A nonempty upper side
contained in the right part either meets groups of unbounded depth,
in which case it is the entire right part, or has a deepest group
that it meets. In the latter case it has a least point there. A
cut with a least point on the right is computable from that one
number. The empty upper side is computable as well.
\end{proof}

\subsection{The parameter comparison}

Fix an explicit standard block $B_{\rm st}$ of the type $B$
in Lemma~\ref{C:lem:block}, using the effective ordinal
presentations just specified and named reverse indices.
For $a\in W$ form an $\omega$-sum of standard blocks and
blocks $B_{b,n}$ with $b<a$ and $n\ge1$. Include a standard
block at each stage, followed by all eligible pairs of
codes at most the stage in numerical order. Each eligible
pair is repeated infinitely often. This is $L_a$.

\begin{proof}[Proof of Theorem~\ref{C:th:long}]
All orders have type $B\cdot\omega$ and a descent in the
first standard block. For $a<b$ we need a provable inclusion
of the eligible labels. We specify the effective conventions
to account for this even when the given index of $W$ is
not provably total. Replace it by the presentation with
time witnesses for the tests through each numerical label,
as in Lemma~\ref{O:lem:close}. Insert each valid label in the
indicated position if consistent with earlier comparisons
and at the end otherwise. This gives a provably linear
order with the same actual diagram under the effective
relabeling. Each fixed true comparison is provable.
For the auxiliary blocks use bounded computation records
in the tree codes, attaching to each digit the least time
for the required finite tests on the prefix through that
digit. At a given prefix a digit has at most one such
certificate, and children are ordered first by the original
digit. This preserves the actual tree, its rank and the
sibling order. The formal comparisons need only verify finite
certificates. For the standard ordinal parts use finite
polynomials on the provably linear presentation and the
indicated sums and products. They are provably linear and
the explicit descent remains available. These conventions
give the promised uniform indices by using the unbounded
standard padding to enumerate a domain of order codes.

Match each block of $L_a$ to a later identical block in
$L_b$. This embedding is available in $\RCA$ by recursive
search and $\Sigma^0_1$ induction. By the limit embedding
characterization Proposition~\ref{J:th:general} it gives (i).

In any ideal containing $Y_a$ all the distinguished cuts of
$L_a$ are uniformly available by \eqref{C:eq:join} and
Lemma~\ref{C:lem:block}. In a standard block use the boundary
of the two parts. List each such cut in its copy, adding
all earlier blocks, and adjoin the trivial and principal
cuts. This covers all cuts of $L_a$. In particular use any
jump ideal containing $X'$ when $Y_a\le_T X'$.
Proposition~\ref{C:prop:test} gives (ii), also at the last
index if there is one.

For $b>a$, take the ideal of all reals arithmetical in $Y_a$.
It is a countable Scott set, since the jump of an oracle
computing an infinite binary tree suffices to find a path.
It contains $X'$ for every $X$ arithmetical in $Y_a$.
It cannot list the cuts of $L_b$. A proposed table is
computable in some $Y_a^{(r)}$. A copy of $B_{a,r+1}$
then gives a distinguished cut in the ideal, whose restriction
to that copy has strictly higher degree. This proves (iii)
by Proposition~\ref{C:prop:test}. Taking $X=Y_a$ proves the
strict separation.
\end{proof}

\begin{ex}
On $W=\omega$ one can use $\lambda=\omega^3$ and
$\lambda_d=\omega^2\cdot(d+1)$ instead. The row indices
are below $\omega^2$, which suffices for the bound in
Lemma~\ref{C:lem:trees}. Each $Y_{a+1}$ is equivalent to
the join of all finite jumps of $Y_a$. The first copy has
a computable list and the later copies successively escape
all lists arithmetical in the preceding parameter. The
distinctions persist with Ramsey's theorem for pairs.
\end{ex}

\section{Long chains of equal ordinal}\label{X:appck}
We use the thresholds of Section~\ref{O:sec:relative} and
combine them with Theorem~\ref{V:th:high}.

\begin{cor}[Recursive lengths]\label{O:cor:recursive}
For any nonzero recursive ordinal $\lambda$ there is a strictly
decreasing family of length $\lambda$ of principles $P_L$
strictly between $\ST$ and $\ACA$ over $\RCA$, all with the
same ordinal $q_1$ there.
\end{cor}
\begin{proof}
Choose a recursive well-order of length $\lambda$ and form
a provably linear presentation by the finite-diagram convention
in Lemma~\ref{O:lem:double}. Prepend one point. For each original
point $a$ let $\rho_a$ be the type of the portion strictly
before it, including the new first point. Thus $\rho_a\ge1$.
Form $r_{\rho_a}$ from this initial segment by twice taking
finite Cantor polynomials, and take $L_a=\Z^{(r_{\rho_a})}$.
Use finite integer vectors for this last step. All constructions
are uniform on the presented points. For a fixed true comparison
$a<b$ the base verifies the numerical comparison and proves the
coordinate inclusions, and hence $P_{L_a}\to P_{L_b}$. All
orders have a displayed descent and rank at least $r_1$.

Add a constant well-order of type $q_{\rho_a}$. The threshold
becomes $r_{\rho_a+1}$ by Corollary~\ref{O:cor:kappa}.
The resulting ordinals for $L_a,L_b$ are respectively the
least epsilon number strictly above $q_{\rho_a}$ and
$q_{\rho_a+1}$. These values are distinct.
Indeed $q_{\rho_a+1}$ is not an epsilon number. If
$\omega^{\omega^{\omega^{\rho_a+1}}}$ were fixed by
$\xi\mapsto\omega^\xi$, strict increase would imply in turn
that $\rho_a+1$ was fixed, which is impossible for a successor.
Thus the first value is strictly larger. This rules out the
reverse implication. Adjoin a last point to the initial index
order if needed to get a strictly weaker principle above $\ST$
after each indexed member. Strictness below $\ACA$ and the
common ordinal are given by Theorem~\ref{O:th:main}.
\end{proof}

\begin{cor}[A single indexing order]\label{O:cor:ck}
One computable family has a subfamily of order type
$\omega_1^{\rm CK}$ strictly decreasing over $\RCA$ with the
same properties as in Corollary~\ref{O:cor:recursive}.
\end{cor}
\begin{proof}
Use a computable Harrison order \cite{H} of type
$\omega_1^{\rm CK}\cdot(1+\Q)$ as the index order in that
construction. Its well-founded initial part has type
$\omega_1^{\rm CK}$. For each index in this initial part
the segment needed for the construction is a recursive
well-order. For each pair of indices there the same coordinate
inclusion and ordinal separation apply. There is always a
later index in the initial part. The family on the full
index order is computable. The restriction to its well-founded
part is external.
\end{proof}

\subsection{Individual well-ordering theorems}

Equality of suprema alone does not give equality of the
provable well-ordering assertions. For the specific chain
of Corollaries~\ref{O:cor:recursive} and~\ref{O:cor:ck},
the stronger conclusion does hold over the original base.

For both constructions the relevant indices use orders obtained
by taking two successive Cantor powers of a segment with a given
point. This yields a provable embedding of $\omega^\omega$ in
each exponent. Theorem~\ref{V:th:high} therefore gives simultaneous
$\Pi^1_1$ conservation over $\Base$, also after adding $\RT$ and
$\WKL$. The strict comparisons over $\RCA$ in these chains are
invisible both to $\Pi^1_1$ consequences and to implication in
$\omega$-models.

\clearpage\phantomsection\addcontentsline{toc}{section}{\protect\numberline{}References}

\end{document}